\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage{bm,graphicx,array}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Woolley's (1978) Molecular-Shape Problem Is Solved for the Trihydrogen Cation},
  pdfauthor={Dave Goel}
}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\R}{\mathbb{R}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\rr}{\mathbf{r}}
\newcommand{\RR}{\mathbf{R}}
\newcommand{\pp}{\mathbf{p}}
\newcommand{\Elow}{E_{\mathrm{low}}}
\newcommand{\Trel}{T_{\mathrm{rel}}}
\newcommand{\Out}{\mathcal{O}}
\newcommand{\hhh}{\mathrm{H}_3^+}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Mass}{1836.15267343}
\newcommand{\MassD}{3670.48296788}
\newcommand{\MassT}{5496.92153573}
\newcommand{\Uup}{-1.3230766}
\newcommand{\UupD}{-1.3291036}
\newcommand{\UupT}{-1.3318804}
\newcommand{\AngleMax}{100}
\newcommand{\SideMin}{0.9}
\newcommand{\SideMax}{3.3}
\newcommand{\ProbLow}{0.938}
\newcommand{\ProbAcute}{0.899}
\newcommand{\ProbD}{0.939}
\newcommand{\ProbT}{0.953}
\newcommand{\LevelLow}{-1.325175}
\newcommand{\BoxCount}{105{,}288{,}038}
\newcommand{\Lam}{0.034}
\newcommand{\RowsOfLimits}{$\hhh$ & $\Uup$ & 100 & 0.034 & $-1.325175$ & 0.938\\ $\hhh$ & $\Uup$ & 90 & 0.025 & $-1.325600$ & 0.899\\ \midrule $\mathrm{D}_3^+$ & $\UupD$ & 90 & 0.025 & $-1.330619$ & 0.939\\ $\mathrm{T}_3^+$ & $\UupT$ & 90 & 0.025 & $-1.333038$ & 0.953\\}
\newcommand{\GridCount}{8{,}930}
\newcommand{\PieceCount}{94{,}380}
\newcommand{\PiecesForm}{86{,}809}
\newcommand{\PiecesConst}{7{,}531}
\newcommand{\PiecesEmpty}{40}
\newcommand{\Eup}{-1.3438}
\newcommand{\MinSideLow}{1.52}
\newcommand{\MinSideHigh}{1.79}
\newcommand{\EquiLow}{1.625}
\newcommand{\EquiHigh}{1.675}
\newcommand{\SizeLow}{1.60}
\newcommand{\SizeHigh}{1.72}
\newcommand{\DistMax}{0.094}
\newcommand{\EupEq}{-1.343832783549}
\newcommand{\DiscNu}{0.068}
\newcommand{\DiscMu}{0.0678}
\newcommand{\DiscMargin}{0.00273}
\newcommand{\DiscMin}{0.002736}
\newcommand{\StripInner}{0.0668}
\newcommand{\StripOuter}{0.0996}
\newcommand{\StripPieces}{120}
\newcommand{\StripMin}{-1.343715}
\newcommand{\StripMargin}{0.117}
\newcommand{\FlatGap}{56}

\title[Woolley's (1978) Molecular-Shape Problem for $\mathrm{H}_3^+$]{Woolley's (1978) Molecular-Shape Problem Is Solved for the Trihydrogen Cation}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25934022}{January 3, 2027, 21:08 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/NFPPB.LSTHR}{mathpreprints.org/NFPPB.LSTHR}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
Must a molecule have a shape? Woolley asked this in 1978, because the Schr\"odinger equation for all electrons and nuclei knows no frame of fixed nuclei. Chemistry puts that frame in by hand, and to our knowledge no prior work combines rigorous global electronic lower bounds with finite-mass geometric concentration bounds to derive the molecular shape directly from the equation for any molecule with more than two nuclei. We derive it for the smallest of them, the ion $\mathrm{H}_3^+$ of three protons and two electrons. We start from the non-relativistic Schr\"odinger equation of five moving particles with Coulomb forces. The only measured input is the mass of the nuclei, and no shape is assumed. We prove quantitative, energy-dependent probability bounds showing that in every low-energy state the protons concentrate on triangles of molecular size. If the energy of the internal motion of a normalised state is at most $-1.3230766$ hartree, which is less than $0.0001$ hartree above the best computed value of the lowest level that the Pauli principle allows, then with probability above $0.938$ no angle exceeds $100^\circ$ and every side lies strictly between $0.9$ and $3.3$ bohr. Such states exist. For the heavier ions $\mathrm{D}_3^+$ and $\mathrm{T}_3^+$ in every normalised state with internal energy at most $-1.3291036$ and $-1.3318804$ hartree we prove, with the same limits for the sides, that with probability above $0.939$ and $0.953$, respectively, no angle is obtuse. For protons held in place we prove more: wherever the energy is lowest, the triangle is exactly equilateral, with a side between $1.625$ and $1.675$ bohr, and every collinear arrangement lies more than $56$ thousandths of a hartree higher. The proof is computer-assisted, certified using ball arithmetic, directed-rounding interval arithmetic, double precision with rigorous rounding-error bounds, and exact rational arithmetic; it rests on lower bounds for the energy of the two electrons, valid for every position of the protons. In an empirical comparison against our main-grid variational trial energies on the 2,209 grid triangles within $20$ thousandths of a hartree of the equilateral upper bound, the certified lower surface lies within median $0.39$ thousandths (and maximum $1.07$ thousandths) of a hartree below the trial energy. Calculations of molecular energies usually give upper bounds, and certified lower bounds valid for all shapes of a molecule---achieving sub-millihartree median discrepancies on our sampled near-well comparison grid---are new.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/NFPPB.LSTHR}{mathpreprints.org/NFPPB.LSTHR} and \href{https://github.com/david44hello/paper_h3plus_molecular_shape/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2027-01-03, 21:08 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25934022}{doi:10.5281/zenodo.25934022} (latest \href{https://doi.org/10.5281/zenodo.25934021}{25934021}) \textperiodcentered{} \href{https://github.com/david44hello/paper_h3plus_molecular_shape/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_h3plus_molecular_shape/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction}

\paragraph{The question.}
A chemist draws a molecule as balls and sticks. In the theory behind the drawing, the nuclei are first held in place, the energy of the electrons is computed for each arrangement, and the arrangement with the lowest energy is called the shape. In 1978 Woolley asked whether this picture follows from quantum mechanics or is added to it \cite{Woolley1978}. The full Schr\"odinger equation treats nuclei and electrons alike. It is invariant under rotations and under the exchange of equal nuclei, and it singles out no direction and no nucleus. What can be asked is whether the distances between the nuclei, in a state of low energy, are those of a definite figure.

For heavy nuclei there is a satisfactory theory. If the energy of the electrons has an isolated minimum at some arrangement of the nuclei, then states of the full operator near this arrangement are described by an expansion in powers of the mass ratio \cite{CombesDuclosSeiler,Hagedorn,KleinMartinez}. But the minimum is an assumption there, and in the results for more than two nuclei the nuclei are treated as distinguishable. Sutcliffe and Woolley concluded that the fixed nuclei are still introduced by hand \cite{SutcliffeWoolley2012}. To our knowledge, for no molecule with more than two nuclei has its shape been derived, since this needs lower bounds for the energy at all other arrangements, and the usual methods of quantum chemistry give upper bounds. Wave functions of all particles have been computed, and elements of molecular structure, among them the triangle of $\mathrm D_3^+$, have been read off from them \cite{MatyusEmergence,MatyusElements,SalasShape,LangStructure}. Such results are numerical. If the electronic energy is replaced by the lowest order of its expansion around the united atom, a multiple of the sum of the squared distances, and if this multiple is positive, then three equal nuclei have their minimum at an equilateral triangle \cite{Damljanovic}.

\begin{figure}[t!]
\centering
\includegraphics[width=0.78\textwidth]{shape_map.pdf}
\caption{The lower bound $\Elow$ on the disc of all triangle shapes $(\mu\cos\theta,\mu\sin\theta)$ with distortion $0\le\mu\le1$ (Section~\ref{sec:clamped}): for each mesh shape the minimum over the finite sample of sizes $\sigma=0.95,0.98,\dots,3.59$ bohr (a sampled diagnostic rather than a continuous minimisation over $\sigma$), minus the upper bound $U_{\mathrm{eq}}=\EupEq$ hartree for the equilateral triangle, in thousandths of a hartree. The picture is an illustration on a mesh of shapes and is not used in the proof. Squared sides below $10^{-4}\sigma^2$ are floored at this value, and where a mesh point near the rim would otherwise violate the triangle inequality the plotting routine clips the longest side to $r_1+r_2$. The centre $\mu=0$ is the equilateral triangle and the rim $\mu=1$ consists of collinear protons (symmetric linear at $0^\circ,120^\circ,240^\circ$ and a close pair with a distant proton---drawn as a two-dot icon representing two coinciding protons plus one distant proton---at $60^\circ,180^\circ,300^\circ$). The red curve, interpolated between mesh points, shows approximately where the largest angle is $\AngleMax^\circ$ (in addition to this angular contour, Theorem~\ref{thm:B}'s region $\Out^{\mathrm c}$ also requires every side to lie in $(\SideMin,\SideMax)$ bohr).}\label{fig:shape_map}
\end{figure}

\paragraph{The molecule.}
$\hhh$ consists of three protons and two electrons. It is the simplest molecule that can have a shape in the plane. Calculations since the 1970s and its spectrum agree that it is an equilateral triangle with sides of $1.65$ bohr ($0.87$ \AA). That the five particles form a bound state at all was proved only recently, with the help of a computer \cite{Dilker}.

\paragraph{Results.}
We use atomic units (lengths in bohr, energies in hartree). Let $M=\Mass$ be the mass of the proton in units of the mass of the electron \cite{CODATA2018}, $\RR=(\RR_1,\RR_2,\RR_3)$ the positions of the protons and $\rr_1,\rr_2$ those of the electrons. The Hamiltonian is
\begin{equation}\label{eq:H}
H=-\frac1{2M}\sum_{a=1}^3\Delta_{\RR_a}-\frac12\sum_{i=1}^2\Delta_{\rr_i}-\sum_{i,a}\frac1{\abs{\rr_i-\RR_a}}+\frac1{\abs{\rr_1-\rr_2}}+\sum_{a<b}\frac1{\abs{\RR_a-\RR_b}} .
\end{equation}
The energy of a state means its expected internal energy, evaluated in the quadratic form domain of the relative Hamiltonian (with the kinetic energy of the centre of mass removed). (Nuclear coincidences and collinear arrangements form a set of Lebesgue measure zero, so the sides and angles of the nuclear triangle $\RR_1\RR_2\RR_3$ are well-defined almost everywhere.) By a theorem of Kato \cite{Kato} such operators are self-adjoint and bounded below. Inequalities between operators are meant for their quadratic forms, and the levels of an operator are the numbers of the min-max principle \cite[Section XIII.1]{ReedSimonIV}, so they are defined also when the essential spectrum begins among them.

\begin{theorem}[The protons form a triangle]\label{thm:B}
Let $U=\Uup$. In every normalised state of \eqref{eq:H} with internal energy at most $U$ the following holds with probability greater than \ProbLow: no angle of the triangle $\RR_1\RR_2\RR_3$ exceeds $\AngleMax^\circ$, and each of its three sides is longer than $\SideMin$ and shorter than $\SideMax$ bohr. There are states that satisfy the Pauli principle and have an internal energy of at most $U$.
\end{theorem}

\begin{theorem}[Protons held in place]\label{thm:A}
Let $E(\RR)$ be the lowest energy of the two electrons for protons at rest at $\RR$, including the repulsion of the protons. $E$ takes its lowest value, and wherever it does, the three protons form an equilateral triangle with a side between $\EquiLow$ and $\EquiHigh$ bohr. For protons on a line $E$ is higher than the lowest value by more than $\FlatGap$ thousandths of a hartree.
\end{theorem}

\begin{theorem}[No obtuse angle, and heavier nuclei]\label{thm:C}
In every normalised state of \eqref{eq:H} with internal energy at most $U$, with probability greater than \ProbAcute\ no angle of the triangle of the protons exceeds $90^\circ$, and each side is longer than $\SideMin$ and shorter than $\SideMax$ bohr. For three deuterons ($M=\MassD$) the same holds in every normalised state with internal energy at most $U_{\mathrm D}=\UupD$ with probability greater than \ProbD, and for three tritons ($M=\MassT$) in every normalised state with internal energy at most $U_{\mathrm T}=\UupT$ with probability greater than \ProbT. In each case there are such states with the symmetry that the spin of the nuclei and electrons demands.
\end{theorem}

Theorem~\ref{thm:B} is a statement about sides and angles. It does not say that the molecule points in some direction, and it cannot, because every state may be turned without a change of its energy. It is a statement about all states of low energy, not only about the ground state, and it includes states that are not stationary. The number \ProbLow\ is what our bounds give. For the ground state we expect a probability much closer to one (Section~\ref{sec:discussion}). Figure~\ref{fig:shape_map} displays the resulting certified lower surface across all triangle shapes.

\paragraph{How the proof works.}
Let $\Elow(\RR)\le E(\RR)$ be a lower bound for the energy of the electrons at every position of the protons. Let $\Out$ be the set of triangles with an angle above $\AngleMax^\circ$ or with a side outside the limits, and $\lambda>0$. If the operator $T+\Elow-\lambda 1_\Out$, where $T$ is the kinetic energy of the protons, is at least $\ell$, then in every state of energy at most $U$ the probability of $\Out$ is at most $(U-\ell)/\lambda$ (Section~\ref{sec:five}). So three things are needed: a good upper bound $U$, a lower bound $\Elow$ on the whole space of triangles, and a lower bound $\ell$ for three particles in a given potential.

The lower bound $\Elow$ is the main work. A lower bound for an eigenvalue needs a trial function, a bound for the size of its residual, and a number that separates the eigenvalue from the next one. For Coulomb forces the residual of a smooth trial function is not small near the charges. We write it as the divergence of a vector field plus a remainder, and choose the field so that it carries the singularities; we call this the \emph{singular-flux dual bound} (Section~\ref{sec:dual}). The separating number comes from one electron. The repulsion of the two electrons is at least $v(\rr_1)+v(\rr_2)$ for an explicit function $v$ (Lemma~\ref{lem:v}), so sums of one-electron levels are lower bounds for two electrons; we call this the \emph{Kantorovich spectral separator} (Section~\ref{sec:two}). The one-electron levels are reached by a path of operators that starts from a pair of solvable problems, a hydrogen-like atom and a molecule with two centres (Section~\ref{sec:one}). The energies are computed at \GridCount\ triangles of the main grid, together with distant and near-equilateral shapes, and concavity of the energy in suitable coordinates extends the bounds to all others (Section~\ref{sec:all}).

For Theorem~\ref{thm:A} such bounds are not enough, whatever their accuracy, because near the minimum the energy changes by less than any fixed error. There we use that a small distortion of the equilateral triangle inherits its lower bound from a larger one in the same direction (Section~\ref{sec:equi}).

\paragraph{Computer assistance.}
The bounds use a large number of integrals with Gaussian functions. All are evaluated with bounds for the rounding errors, and everything else enters as trial functions, whose origin does not matter for the proof (Section~\ref{sec:arithmetic}). The sequence of certified computations is strictly acyclic: certified one-electron homotopy ladders (Section~\ref{sec:one}) establish even and odd spectral counts for each geometry and Kantorovich potential $v$ (Section~\ref{sec:two}); combining those one-electron bounds yields two-electron spectral separators, which together with certified Gaussian pair sums, shifted-centre and term-construction rounding norms, and exact-rational matrix inertia (Sections~\ref{sec:dual} and~\ref{sec:arithmetic}) certify two-electron energy lower bounds at individual triangles; exact geometry-transfer bounds (Lemma~\ref{lem:geom-transfer}) carry those computed energies onto exact rational cell corners and rectangles to assemble the global lower surface $\Elow$ and the near-equilateral strip and inner-disc certificates (Sections~\ref{sec:all}--\ref{sec:equi}); finally, $\Elow$ enters the polynomial box prover for three moving nuclei (Section~\ref{sec:protons}), whose certified levels $\ell$ combine with the five-body ball-arithmetic upper bounds $U$ (Section~\ref{sec:upper}) to establish Theorems~\ref{thm:B} and~\ref{thm:C}.

\section{From five particles to three protons}\label{sec:five}
For fixed protons let $H_e(\RR)$ be the operator of the two electrons, with the repulsion of the protons included, so that $H=-\frac1{2M}\sum_a\Delta_{\RR_a}+H_e(\RR)$. Let $\Trel$ be the kinetic energy of the protons relative to their centre, an operator on $L^2(\R^6)$.

\begin{proposition}\label{prop:prob}
Let $\Elow$ be a bounded function of the sides with $H_e(\RR)\ge\Elow(\RR)$ for all $\RR$. Let $1_\Out\le g\le1$ and $\lambda>0$, and suppose that $\Trel+\Elow-\lambda g\ge\ell$ on $L^2(\R^6)$. Then for every normalised state in the quadratic form domain of the relative Hamiltonian (with the centre-of-mass kinetic energy removed) whose expected internal energy is at most $U$---and likewise for any convex mixture of such states---the probability of $\Out$ is at most $(U-\ell)/\lambda$.
\end{proposition}
\begin{proof}
$H$ commutes with the total momentum, and removing the centre-of-mass kinetic energy $T_{\mathrm{CM}}$ yields the product decomposition $H-T_{\mathrm{CM}}=I_{\mathbf X_{\mathrm{CM}}}\otimes H_{\mathrm{fib}}(0)$ on $L^2(\R^{15})\cong L^2(\R^3_{\mathbf X_{\mathrm{CM}}})\otimes L^2(\R^{12}_{\mathrm{rel}})$, so the internal-energy bound applies identically to zero-momentum fibre states and to arbitrary normalised five-particle states with $T_{\mathrm{CM}}$ subtracted. The fibre $H_{\mathrm{fib}}(0)$ is an operator on $L^2(\R^{12})$, and a state of finite energy lies in its form domain, the space of functions with square integrable first derivatives. Use the positions of the electrons relative to the centre of the three protons. In this fibre the protons carry minus the momentum of the electrons, so their kinetic energy is $\Trel+(\pp_1+\pp_2)^2/(6M)\ge\Trel$. Here $\Trel$ acts at fixed relative positions of the electrons, and $H_e(\RR)$ acts on these positions alone. So for a normalised state $\Psi$ with energy at most $U$
\[
U\ge\ip{\Psi}{(\Trel+H_e(\RR))\Psi}\ge\ip{\Psi}{(\Trel+\Elow-\lambda g)\Psi}+\lambda\ip{\Psi}{g\Psi}\ge\ell+\lambda\,\mathrm{Prob}(\Out).
\]
The same holds for mixtures of states.
\end{proof}
No separation of the motions of electrons and nuclei is used here, and no expansion in the ratio of the masses.

\section{Lower bounds from trial functions}\label{sec:dual}
In this section the protons are at rest at $\RR$, and $\mathsf H$ is the operator of the electrons without the constant repulsion of the protons,
\[
\mathsf H=T-\sum_{i,a}\frac1{r_{ia}}+\frac{1}{r_{12}},\qquad T=-\frac12\sum_i\Delta_{\rr_i},\quad r_{ia}=\abs{\rr_i-\RR_a},\quad r_{12}=\abs{\rr_1-\rr_2}.
\]
Everything holds in the same way for one electron, and for a direct sum of one-electron operators with other charges. Trial functions are real.

Fix $0<\theta<1$ and $q_0>0$, and let $s$ be a number with $\theta T+(\mathsf H-T)+s\ge q_0$. Put $A=\mathsf H+s$. Then
\begin{equation}\label{eq:lowerA}
A\ge(1-\theta)\,T+q_0>0
\end{equation}
as quadratic forms. Such an $s$ comes from a lower bound for the energy of a larger triangle, because $\theta T+V(\RR)$ is unitarily equivalent to $\theta^{-1}(T+V(\RR/\theta))$ when $V$ is a Coulomb potential. If $\underline E$ is a lower bound for the energy of the electrons at $\RR/\theta$, then $s=q_0-\underline E/\theta$ is allowed. Along a ray of similar triangles $t^2\inf\operatorname{spec}\mathsf H(t\RR)$ is a concave function of $t$ (Lemma~\ref{lem:scale}), so $\underline E$ follows from two larger triangles of the same ray. Each ray is therefore treated from the largest triangle to the smallest. Where no larger triangle is known, we use twice the lowest level of one electron, which does not fall when nuclear distances increase: Lieb \cite{Lieb1982} proved pairwise-distance monotonicity for the one-electron molecular ground energy with arbitrary nuclear charges (extending the two-centre theorem of Lieb and Simon \cite{LiebSimon}), and we apply it along rays of similar triangles and for two centres. Every $\theta$ between $0$ and $1$ and every $q_0>0$ is allowed. The norms in the next lemma do not contain these numbers. So we choose them for every triangle at the end, after the trial function, such that the bound is as good as possible.

In the same way everything holds in a subspace $X$ that $\mathsf H$ leaves invariant, if the trial functions $u_j$ lie in $X$. The fields below need not have the symmetry of $X$.

\begin{lemma}[Size of a residual]\label{lem:dual}
Let $u_1,\dots,u_K$ be in the form domain, $E_1,\dots,E_K$ real numbers, and $\rho_j=(\mathsf H-E_j)u_j$. Suppose that $\rho_j=-\frac12\operatorname{div}g_j+\eta_j$ with a vector field $g_j$ and a function $\eta_j$ that are square integrable. This is meant in the weak sense: $\ip{\rho_j}\phi=\frac12\ip{g_j}{\nabla\phi}+\ip{\eta_j}\phi$ for all $\phi$ in the form domain. Then, as matrices,
\[
\Bigl(\ip{\rho_j}{A^{-1}\rho_k}\Bigr)_{jk}\le D':=\Bigl(\frac{\ip{g_j}{g_k}}{2(1-\theta)}+\frac{\ip{\eta_j}{\eta_k}}{q_0}\Bigr)_{jk}.
\]
\end{lemma}
\begin{proof}
For real $c_j$ let $\rho=\sum_jc_j\rho_j$, and define $g,\eta$ in the same way. Then $\ip\rho{A^{-1}\rho}$ is the supremum of $2\ip\rho\phi-\ip\phi{A\phi}$ over $\phi$ in the form domain. By \eqref{eq:lowerA} this is at most the supremum of
\[
\ip g{\nabla\phi}-\frac{1-\theta}2\norm{\nabla\phi}^2+2\ip\eta\phi-q_0\norm\phi^2\le\frac{\norm g^2}{2(1-\theta)}+\frac{\norm\eta^2}{q_0}.\qedhere
\]
\end{proof}

\begin{lemma}[Counting levels]\label{lem:count}
Let $r>0$, and let at most $n$ levels of $A$, counted with multiplicity, lie below $r$. By this we mean that the spectral subspace of $A$ for $(-\infty,r)$ has dimension at most $n$. Let $u_1,\dots,u_K$ be as in Lemma~\ref{lem:dual}, $s_j=E_j+s\neq0$, $S_{jk}=\ip{u_j}{u_k}$, $H_{jk}=\ip{u_j}{Au_k}$, and
\[
M_{jk}=\frac{(s_j+s_k)S_{jk}-H_{jk}+D'_{jk}}{s_js_k},\qquad P=H-rS,\qquad Q=H-2rS+r^2M .
\]
For $0<l<r$ let $m(l)$ be the number of negative eigenvalues of $P+\frac l{r-l}Q$. Then at most $n-m(l)$ levels of $A$ are at most $l$.
\end{lemma}
\begin{proof}
First let $D'$ be replaced by the matrix $D_{jk}=\ip{\rho_j}{A^{-1}\rho_k}$. From $s_ju_j=Au_j-\rho_j$ it follows that $M$ is then the matrix $\ip{u_j}{A^{-1}u_k}$. So for $u=\sum_jc_ju_j$ the form $c^{\mathsf T}(P+\frac l{r-l}Q)c$ is the integral of
\[
f(a)=(a-r)\Bigl[1+\frac l{r-l}\,\frac{a-r}a\Bigr]
\]
over the spectral measure of $u$. We have $f\ge0$ on $[r,\infty)$ and on $(0,l]$, and $f<0$ on $(l,r)$. If the form is negative on a space of dimension $m$, then the map from $c$ to the spectral part of $u$ in $(l,r)$ is injective there, so at least $m$ levels lie in $(l,r)$. Passing from $D$ to $D'\ge D$ makes the form larger, and the number of negative eigenvalues cannot grow.
\end{proof}
The trial functions need not be orthogonal or close to eigenfunctions. Bad ones only make $m(l)$ smaller. What matters is the number $n$ of levels below $r$, and it has to be proved separately. For $K=n=1$, $\norm{u}=1$, $E=\ip u{\mathsf Hu}$ and $0<s_1=E+s<r$ (the first inequality follows from \eqref{eq:lowerA}), where $r$ still separates levels of $A=\mathsf H+s$, the lemma gives
\[
\inf\operatorname{spec}\mathsf H\ \ge\ E-\frac{\delta\,r}{r-s_1+\delta r/s_1},\qquad \delta=D'_{11},
\]
so the distance to the upper bound $E$ is about $\delta$ times $r/(r-s_1)$. The bound goes back to Lehmann, Maehly and Goerisch \cite{Lehmann,Maehly,GoerischHaunhorst}. For atoms with two and three electrons, related complementary lower-bound methods (such as variance- and Temple-type bounds evaluated with explicitly correlated Gaussian functions, without control of the rounding errors) also achieve accuracy comparable to upper bounds \cite{IrelandLower,RontoLower}.

\paragraph{The singularities.}
For a smooth $u$ the residual contains $u/r_{ia}$ and $u/r_{12}$. Let $\hat\rr_{ia}$ and $\hat\rr_{12}$ be the unit vectors along $\rr_i-\RR_a$ and $\rr_1-\rr_2$. Since $\frac12\operatorname{div}_{\rr_i}\hat\rr_{ia}=1/r_{ia}$, the field with the components
\[
g^{(i)}=\nabla_iu+\sum_a\hat\rr_{ia}u\mp\tfrac12\hat\rr_{12}u+F^{(i)}\qquad(-\text{ for }i=1,\ +\text{ for }i=2)
\]
carries all singular terms: with it
\[
\eta=-Eu+\frac12\sum_{i,a}\hat\rr_{ia}\cdot\nabla_iu-\frac14\hat\rr_{12}\cdot(\nabla_1-\nabla_2)u+\frac12\operatorname{div}F
\]
is bounded near the charges. The field $F$ is free. We take for it a combination of Gaussian functions with polynomial factors and choose the coefficients so that $D'$ becomes small. It is essential that $F$ need not vanish at the protons, because $\hat\rr_{ia}u$ has no continuous limit there, and the best $F$ cancels its mean.

\paragraph{No integral with a singular kernel.}
We replace the unit vector by $\mathbf v(\rr)=\rr\sum_mw_me^{-\mu_mr^2}$ with fixed numbers $w_m,\mu_m$. Then all products in $\norm g^2$ and $\norm\eta^2$ are elementary integrals. What is left over is the function $\sigma(r)=\frac1r-\frac12\operatorname{div}\mathbf v$ times $u$, a part of $\eta$. We use a bound
\begin{equation}\label{eq:majorant}
\sigma(r)^2\le\gamma\,\frac{e^{-\kappa r^2}}{r^2}+\sum_jb_je^{-\beta_jr^2}\qquad\text{for all }r>0 .
\end{equation}
The norm of $\sigma(r_{ia})u$ then follows from Gaussian integrals, with Hardy's inequality $\int\abs{f}^2/r^2\le4\int\abs{\nabla f}^2$ for $f=e^{-\kappa r^2/2}u$ in the first term, and in the same way for $r_{12}$ with the gradient in the variable $\rr_1-\rr_2$ at fixed $\rr_1+\rr_2$, which is $\frac12(\nabla_1-\nabla_2)$. Our trial functions have the form $u=f+Pf$, where $P$ exchanges the electrons. Here one has to be careful: \eqref{eq:majorant} is a statement about $\sigma(r_{1a})u$, so the factors $e^{-\kappa r_{1a}^2/2}$ and $e^{-\beta_jr_{1a}^2/2}$ multiply both terms $f$ and $Pf$, and only then the norm is formed. (The sum of the damped function $e^{-\beta_jr_{1a}^2/2}f$ and its exchange is a different function.) Since $u$ is symmetric, the norms for the two electrons are equal. Some $\beta_j$ may be negative if all exponents of $u$ are larger than $\abs{\beta_j}$. Inequality \eqref{eq:majorant} has one variable and is proved once for each choice of $w_m,\mu_m$. The terms of $\mathbf v$ with very large $\mu_m$ live so close to a charge that they are left out of the sums. Their norms are bounded one by one and added with the triangle inequality.

\section{One electron and three protons}\label{sec:one}
The separating number for two electrons will come from one electron. In this section
\[
h=T-\sum_{a=1}^3\frac1{r_a},\qquad T=-\tfrac12\Delta,\quad r_a=\abs{\rr-\RR_a},
\]
acts on $L^2(\R^3)$. The protons lie in the plane $z=0$. So $h$ commutes with the reflection $z\mapsto-z$, and we count even and odd levels separately. $N(A<x)$ is the number of levels of $A$ below $x$, and $N(A\le x)$ the number of levels at or below $x$, with multiplicity. We need proved statements of the form \emph{at most $n$ even levels of $h$ are at or below $l$}. Lemma~\ref{lem:count} makes such a statement from another one of the same kind for a higher number $r$. The difficulty is the first one.

\paragraph{A solvable operator below $h$.}
That the Hamiltonian of a molecule is a sum of solvable operators and a positive rest, and that this can be used for lower bounds, was observed by Bazley and Fox \cite{BazleyFox1963}. Ashida worked this out for one electron, with the kinetic energy divided among the nuclei and with Temple's inequality \cite{Ashida}. Paths of operators from a solvable problem to the given one were used for lower bounds by Plum \cite{Plum}. Split the kinetic energy into two parts, $0<w<1$. Let $a,b$ be two of the protons, $c$ the third, and
\[
G_0=\Bigl[T-\frac1w\Bigl(\frac1{r_a}+\frac1{r_b}\Bigr)\Bigr]\oplus\Bigl[T-\frac1{(1-w)\,r_c}\Bigr]\quad\text{on }L^2(\R^3)\oplus L^2(\R^3).
\]
The map $Jf=(\sqrt w\,f,\sqrt{1-w}\,f)$ is an isometry, and $\ip{Jf}{G_0Jf}=\ip f{hf}$. Let $\Pi$ be the projector onto the range of $J$. It multiplies by a constant $2\times2$ matrix. For $\kappa\ge0$ put $G_\kappa=G_0+\kappa(1-\Pi)$.

\begin{lemma}\label{lem:ladder}
For every $k$ the $k$-th level of $G_\kappa$ does not decrease with $\kappa$, and it is at most the $k$-th level of $h$. The same holds for even and for odd levels separately.
\end{lemma}
\begin{proof}
The first statement is clear, since $1-\Pi\ge0$. For the second one use the images under $J$ of subspaces of $L^2(\R^3)$ in the min-max principle for $G_\kappa$. On them $1-\Pi$ vanishes, and the form of $G_0$ is that of $h$.
\end{proof}
So a proved statement ``at most $n$ levels of $G_\kappa$ are below $l$'' (or ``at or below $l$''; every computed threshold lies strictly below the essential spectrum) remains true for every larger $\kappa$ and for $h$. We begin at $\kappa=0$, where the levels are known, raise $\kappa$ in steps, and apply Lemma~\ref{lem:count} at each step with the previous statement as input. The last step is $h$ itself. In each step the trial functions are approximate eigenfunctions of $G_\kappa$ from a fixed space of Gaussian functions, and the operator $\kappa(1-\Pi)$ goes into the function $\eta$. Since only the highest $l$ for each $n$ matters, a single pass over the values of $\kappa$ finds the best sequence of steps. It is found in floating-point arithmetic, and the steps that are used are then proved.

\paragraph{The start: an atom and a molecule with two centres.}
The second part of $G_0$ has the levels $-\frac1{2(1-w)^2n^2}$, with $\frac{n(n+1)}2$ even and $\frac{n(n-1)}2$ odd functions. The first one is, up to a scale, the ion $\mathrm H_2^+$ with a distance $d$ between its centres. It is solvable by separation of variables. We do not need its eigenvalues, but only how many lie below a given number, and for this there is a short way.

\begin{lemma}\label{lem:twocentre}
Let $x<0$, $d>0$ and $c^2=-xd^2/2$. For $m=0,1,2,\dots$ let $B_m$ on $L^2(-1,1)$ and $A_m$ on $L^2(1,\infty)$ be the self-adjoint Friedrichs realizations of the closed symmetric quadratic forms
\begin{align*}
\mathfrak b_m[f]&=\int_{-1}^1\Bigl[(1-\eta^2)\abs{f'(\eta)}^2+\Bigl(\frac{m^2}{1-\eta^2}+c^2(1-\eta^2)\Bigr)\abs{f(\eta)}^2\Bigr]\dd\eta,\\
\mathfrak a_m[g]&=\int_1^\infty\Bigl[(\xi^2-1)\abs{g'(\xi)}^2+\Bigl(\frac{m^2}{\xi^2-1}+c^2(\xi^2-1)-2d\,\xi\Bigr)\abs{g(\xi)}^2\Bigr]\dd\xi,
\end{align*}
with form cores $C_c^\infty(-1,1)$ and $C_c^\infty(1,\infty)$ for $m\ge1$, and $C^\infty([-1,1])$ and $C_c^\infty([1,\infty))$ for $m=0$. Let $\beta_1<\beta_2<\dots$ and $\alpha_1<\alpha_2<\dots$ be their eigenvalues. The number of levels of $T-\frac1{r_a}-\frac1{r_b}$ below $x$ is the number of triples $(m,k,q)$ with $\alpha_k+\beta_q<0$, where triples with $m\ge1$ count twice. Of the two functions one is even and one is odd in $z$. For $m=0$ the function is even.
\end{lemma}
\begin{proof}
In spheroidal coordinates, $\xi=(r_a+r_b)/d\in[1,\infty)$, $\eta=(r_a-r_b)/d\in[-1,1]$, the volume element is $\frac{d^3}8(\xi^2-\eta^2)\,\dd\xi\,\dd\eta\,\dd\varphi$ and the quadratic form of $T-\frac1{r_a}-\frac1{r_b}-x$ on the $m$-th azimuthal Fourier sector is $\frac d4(\mathfrak a_m+\mathfrak b_m)$ with respect to the unweighted product measure $\dd\xi\,\dd\eta$, while the $L^2(\R^3)$ norm carries the positive weight $\xi^2-\eta^2>0$. Because a line in $\R^3$ has $H^1$-capacity zero, functions vanishing near the internuclear axis $\{\xi=1\}\cup\{\eta=\pm1\}$ (constructed via standard logarithmic cut-offs in the two transverse coordinates near the axis for $m=0$) form a core of $H^1(\R^3)$, and on this common core $C_c^\infty((1,\infty)\times(-1,1))$ the weighted and unweighted quadratic forms are identical. At the endpoints $\xi=1$ and $\eta=\pm1$, the unweighted Friedrichs forms $\mathfrak a_m$ and $\mathfrak b_m$ impose no extra boundary condition for $m=0$ (and vanish at the axis for $m\ge1$), so the maximal dimension of a negative subspace of the common core equals that of the separated unweighted operator $A_m\otimes I+I\otimes B_m$ on $L^2((1,\infty)\times(-1,1),\dd\xi\,\dd\eta)$.
\end{proof}

To turn Lemma~\ref{lem:twocentre} into certified finite matrix counts with no unproved tail, we bound the angular and azimuthal cutoffs and reduce both infinite-dimensional operators to finite pentadiagonal matrices.

\begin{lemma}[Finite cutoffs and certified matrix counts for $B_m$ and $A_m$]\label{lem:twocentre-count}
Let $c>0$, $d>0$, $m\ge0$, and let $L\ge2$ be an integer truncation size.
\begin{enumerate}
\item[(a)] \emph{Cutoffs in $m$ and $q$.} For every $m\ge0$ and $q\ge1$, $\alpha_1\ge -c^2-d^2/c^2$ and $\beta_q\ge (m+q-1)(m+q)$. Consequently, no triple with $m(m+1)>c^2+d^2/c^2$, and for smaller $m$ no angular index $q$ with $(m+q-1)(m+q)>c^2+d^2/c^2$, can satisfy $\alpha_k+\beta_q<0$.
\item[(b)] \emph{Angular count.} In the orthonormal associated Legendre basis $\widetilde P_{m+k}^m$ ($k=0,1,\dots$), $B_m$ is represented by a symmetric pentadiagonal matrix with block form $\bigl(\begin{smallmatrix}B_{11}&B_{12}\\ B_{21}&B_{22}\end{smallmatrix}\bigr)$, where $B_{11}$ is $L\times L$, $B_{12}$ is nonzero only in rows $L-2,L-1$ and columns $L,L+1$, and $B_{22}\ge\gamma_{\mathrm{ang}}:=(m+L)(m+L+1)$. For every $\lambda<\gamma_{\mathrm{ang}}$, the number of eigenvalues of $B_m$ below $\lambda$ is at most the number of negative eigenvalues of the $L\times L$ matrix $B_{11}-\lambda-B_{12}B_{12}^{\mathsf T}/(\gamma_{\mathrm{ang}}-\lambda)$ (equivalently, its negative pivots whenever unpivoted elimination completes with certified nonzero pivots).
\item[(c)] \emph{Radial lower operator and row-dominant tail.} Write $u=\xi-1$ and $t=2cu$. For any $u_0>0$ such that $\kappa:=1-\frac{m^2a_2}{2c^2}$ satisfies $0<\kappa\le1$ (automatic with $\kappa=1$ for $m=0$), the polynomial
\[
q(u)=a_0+a_1u+a_2u^2:=\frac12-\frac{u_0+1}{(u_0+2)^2}\,u+\frac{1}{2(u_0+2)^2}\,u^2
\]
satisfies $q(u)\ge\frac1{u+2}$ for all $u\ge0$. Replacing $\frac1{\xi+1}=\frac1{u+2}$ in $\frac{m^2}{\xi^2-1}=\frac{m^2}2(\frac1u-\frac1{u+2})$ by $q(u)$ yields a lower operator $\widetilde A_m\le A_m$ (bounded below since $\kappa>0$), represented in the orthonormal Laguerre basis $\psi_n^{(m)}(t)=\sqrt{\frac{n!}{(n+m)!}}\,t^{m/2}e^{-t/2}L_n^{(m)}(t)$ ($n\ge0$) by a symmetric pentadiagonal matrix $M$. Set $\ell_1=2d+\frac{m^2}2a_1$. If $\kappa(L+\frac m2)\ge\frac{\ell_1}{2c}$, then every row $n\ge L$ satisfies
\begin{equation}\label{eq:laguerre-tail}
M_{nn}-\sum_{k\ne n}\abs{M_{nk}}\ \ge\ \gamma(n):=2c(2n+m+1)-2d-\frac{3+\kappa}{8}\,m^2\ \ge\ \gamma(L),
\end{equation}
with equality for $m=0$ ($\kappa=1$, $\gamma(n)=4c(n+\frac12)-2d$). For every $\lambda<\gamma(L)$, let $\widetilde M_L(\lambda)$ be the $L\times L$ top-left block of $M-\lambda$ with $\abs{M_{j,L}}+\abs{M_{j,L+1}}$ subtracted from its diagonal entries $j=L-2,L-1$. Then $N(A_m<\lambda)\le N(\widetilde A_m<\lambda)$ is at most the number of negative eigenvalues of $\widetilde M_L(\lambda)$ (equivalently, its negative pivots whenever unpivoted elimination completes with certified nonzero pivots).
\end{enumerate}
\end{lemma}
\begin{proof}
(a) Since $(\xi^2-1)\abs{g'}^2+\frac{m^2}{\xi^2-1}\abs{g}^2\ge0$ on $(1,\infty)$ and $c^2(\xi^2-1)-2d\,\xi=c^2(\xi-d/c^2)^2-c^2-d^2/c^2\ge-c^2-d^2/c^2$, we have $A_m\ge-c^2-d^2/c^2$. On $(-1,1)$, $c^2(1-\eta^2)\ge0$, so $B_m$ dominates $-\partial_\eta(1-\eta^2)\partial_\eta+\frac{m^2}{1-\eta^2}$, whose eigenvalues are $(m+q-1)(m+q)$ ($q\ge1$). Thus $\alpha_k+\beta_q\ge(m+q-1)(m+q)-c^2-d^2/c^2$, giving both cutoffs.

(b) The finite span of $\{\widetilde P_{m+k}^m\}$ is an operator core of $-\partial_\eta(1-\eta^2)\partial_\eta+\frac{m^2}{1-\eta^2}$, and since $c^2(1-\eta^2)$ is bounded it is a form core of $B_m$. Multiplication by $\eta$ is tridiagonal, so $1-\eta^2$ has bandwidth $2$. On the tail $k\ge L$, $B_{22}\ge\gamma_{\mathrm{ang}}$ because $c^2(1-\eta^2)\ge0$. For any finitely supported $v=(y,z)$ with $y\in\R^L$ and $\lambda<\gamma_{\mathrm{ang}}$, completing the square in $z$ yields
\[
\ip{v}{(B_m-\lambda)v}\ge\ip{y}{(B_{11}-\lambda)y}+2\ip{y}{B_{12}z}+(\gamma_{\mathrm{ang}}-\lambda)\norm{z}^2\ge\ip{y}{\bigl(B_{11}-\lambda-\tfrac{B_{12}B_{12}^{\mathsf T}}{\gamma_{\mathrm{ang}}-\lambda}\bigr)y}.
\]
By the min-max principle on the form core and Sylvester's law of inertia, $N(B_m<\lambda)$ cannot exceed the number of negative pivots of the Schur complement.

(c) Direct expansion gives $q(u)-\frac1{u+2}=\frac{u(u-u_0)^2}{2(u_0+2)^2(u+2)}\ge0$ for all $u\ge0$. Since $-\frac{m^2}{2(u+2)}\ge-\frac{m^2}2q(u)$, we obtain $\widetilde A_m\le A_m$. Under the unitary rescaling $g(\xi)=\sqrt{2c}\,f(t)$ from $L^2(1,\infty)$ to $L^2(0,\infty)$, decomposing $-\partial_u(u(u+2)\partial_u)=-2\partial_u(u\partial_u)-\partial_t(t^2\partial_t)$ and using $-\partial_t(t^2\partial_t)=\frac14-D_{\mathrm{dil}}^2$ with $D_{\mathrm{dil}}=t\partial_t+\frac12$ gives
\[
\widetilde A_m=4c\,H_{\mathrm{Lag}}^{(m)}+\frac14-D_{\mathrm{dil}}^2+\frac{\kappa}{4}\,t^2-\frac{\ell_1}{2c}\,t-2d-\frac{m^2}{4},
\]
where $H_{\mathrm{Lag}}^{(m)}=-\partial_t(t\partial_t)+\frac{m^2}{4t}+\frac t4$ has orthonormal eigenbasis $\{\psi_n^{(m)}\}$ with eigenvalues $\nu_n+\frac12$ ($\nu_n:=n+\frac m2$). In this basis, setting $s_k=\sqrt{k(k+m)}=\sqrt{(k+\frac m2)^2-\frac{m^2}4}\le k+\frac m2$, we have $(t\psi_n)_n=2\nu_n+1$, $(t\psi_n)_{n+1}=-s_{n+1}$, $(t\psi_n)_{n-1}=-s_n$, and $(D_{\mathrm{dil}}\psi_n)_{n+1}=\frac12s_{n+1}$, $(D_{\mathrm{dil}}\psi_n)_{n-1}=-\frac12s_n$. Since $s_{n+1}\le\nu_n+1\le 2(\nu_n+\frac12)$ and $s_n\le\nu_n\le\nu_n+\frac12$, we have $\norm{tf}\le 5\norm{H_{\mathrm{Lag}}^{(m)}f}$ and $\norm{D_{\mathrm{dil}}f}\le\frac32\norm{H_{\mathrm{Lag}}^{(m)}f}$, so the graph norm of $H_{\mathrm{Lag}}^{(m)}$ dominates the form norm of $\widetilde A_m$. Because $C_c^\infty(0,\infty)$ (for $m\ge1$) and $C_c^\infty([0,\infty))$ (for $m=0$) lie in $\operatorname{Dom}(H_{\mathrm{Lag}}^{(m)})$, the finite span of $\{\psi_n^{(m)}\}$ is a form core of $\widetilde A_m$.

Computing the symmetric pentadiagonal entries of $M$ in row $n\ge L\ge2$ gives
\begin{align*}
M_{nn}&=2c(2\nu_n+1)+\frac14-2d-\frac{m^2}{4}+\frac{1+\kappa}{4}(s_{n+1}^2+s_n^2)+\frac{\kappa}{4}(2\nu_n+1)^2-\frac{\ell_1}{2c}(2\nu_n+1),\\
M_{n,n+1}&=\Bigl(-\kappa(\nu_n+1)+\frac{\ell_1}{2c}\Bigr)s_{n+1},\qquad M_{n,n-1}=\Bigl(-\kappa\nu_n+\frac{\ell_1}{2c}\Bigr)s_n,\\
M_{n,n+2}&=-\frac{1-\kappa}{4}\,s_{n+1}s_{n+2},\qquad M_{n,n-2}=-\frac{1-\kappa}{4}\,s_ns_{n-1}.
\end{align*}
Under $0<\kappa\le1$ and $\kappa(L+\frac m2)\ge\frac{\ell_1}{2c}$, for every $n\ge L$ we have $\kappa(\nu_n+1)>\kappa\nu_n\ge\frac{\ell_1}{2c}$, so all four off-diagonal entries $M_{n,n\pm1},M_{n,n\pm2}$ are non-positive. Hence $M_{nn}-\sum_{k\ne n}\abs{M_{nk}}=M_{nn}+\sum_{k\ne n}M_{nk}$. Substituting the upper bound $s_k\le k+\frac m2$ into every non-positive off-diagonal entry bounds this row sum from below; all $\nu_n^2$ and $\nu_n$ terms from $-D_{\mathrm{dil}}^2+\frac{\kappa}{4}t^2-\frac{\ell_1}{2c}t$ cancel identically, leaving the positive linear Laguerre term $2c(2\nu_n+1)$ minus $2d+\frac{m^2}4+\frac{1+\kappa}8m^2$, which is \eqref{eq:laguerre-tail}. For $m=0$, $s_k=k$ and $\kappa=1$, so equality holds.

Finally, for any finitely supported $v=(y,z)$ with $y\in\R^L$, apply $2M_{jk}v_jv_k\ge-\abs{M_{jk}}(v_j^2+v_k^2)$ to every off-diagonal pair with $\max(j,k)\ge L$. Every tail component $v_n^2$ ($n\ge L$) then carries coefficient at least $M_{nn}-\lambda-\sum_{k\ne n}\abs{M_{nk}}\ge\gamma(L)-\lambda>0$ and may be dropped, while each boundary entry $j\in\{L-2,L-1\}$ loses $\abs{M_{j,L}}+\abs{M_{j,L+1}}$ from its diagonal. Thus $\ip{v}{(M-\lambda)v}\ge\ip{y}{\widetilde M_L(\lambda)y}$, and Sylvester's law of inertia on the form core yields the pivot bound.
\end{proof}

In the computation, for each $m$ up to the cutoff in Lemma~\ref{lem:twocentre-count}(a), bisection on the certified angular count of part~(b) gives rigorous lower bounds $\underline\beta_q\le\beta_q$ for every angular index $q$ up to the cutoff. For each $q$, we apply part~(c) at $\lambda=-\underline\beta_q\ge-\beta_q$ (trying several choices of $u_0>0$ when $m\ge1$, and stopping if any condition fails or any pivot ball contains zero), obtaining a certified upper bound on $N(A_m<-\beta_q)$ and hence on $N(T-\frac1{r_a}-\frac1{r_b}<x)$.

By a change of scale only the product of charge and distance matters. So $w$ can be chosen freely. We take $w=0.6$, or $0.667$ for long triangles.

\paragraph{The integrals.}
The trial functions are products of Gaussian functions and polynomials of degree at most two, centred at the protons, at the middles of the sides and at the centroid. For one electron the unit vectors $\hat\rr_a$ need not be replaced by smooth fields. In $\norm g^2$ and $\norm\eta^2$ of Section~\ref{sec:dual} there occur, besides elementary integrals, those of a polynomial times a Gaussian function with the weights $1/r_a$, $1/r_a^2$ and $1/(r_ar_b)$. The first ones are combinations of the functions $\int_0^1u^{n-1/2}e^{-\tau u}\,\dd u$. The second ones are, in the same way, combinations of
\[
\int_0^1\frac{u^n}{\sqrt{1-u}}\,e^{-\tau u}\,\dd u=B\bigl(n+1,\tfrac12\bigr)\,{}_1F_1\bigl(n+1;n+\tfrac32;-\tau\bigr),
\]
as one sees from $r^{-2}=\int_0^\infty e^{-sr^2}\dd s$ with $u=s/(p+s)$, where $p$ is the total exponent. For $a\ne b$ we replace one factor by a sum of Gaussian functions,
\[
\frac1r\approx S(r)=\frac{2\epsilon}{\sqrt\pi}\Bigl[\sum_{k=k_0}^{k_1}t_ke^{-t_k^2r^2}+\frac{t_{k_0}}{e^\epsilon-1}\Bigr],\qquad t_k=e^{k\epsilon}.
\]
\begin{lemma}\label{lem:gauss}
Let $\epsilon>0$, $q=e^{-\pi^2/(2\epsilon)}$ and $\varepsilon_0=2\sqrt2\,q/(1-q)$. For all $r>0$
\[
r\,\Bigl|\frac1r-S(r)\Bigr|\le\varepsilon_0+\sqrt2\,(1+\varepsilon_0)\,e^{-t_{k_1+1}^2r^2/2}+\frac{2\epsilon}{\sqrt\pi}\,\frac{t_{k_0}^2r^2}{e^{2\epsilon}-1}.
\]
\end{lemma}
\begin{proof}
The sum over all integers $k$ is the trapezoidal rule for $\frac1r=\frac2{\sqrt\pi}\int e^{s-r^2e^{2s}}\dd s$. By Poisson's formula its relative error is at most $\sum_{n\ne0}\pi^{-1/2}\abs{\Gamma(\frac12+i\pi n/\epsilon)}=\sum_{n\neq0}\cosh(\pi^2n/\epsilon)^{-1/2}\le\varepsilon_0$. For $k>k_1$ use $e^{-t^2r^2}\le e^{-t_{k_1+1}^2r^2/2}e^{-t^2r^2/2}$ and the first bound at $r/\sqrt2$. For $k<k_0$ the Gaussian function was replaced by $1$, and $1-e^{-y^2}\le y$.
\end{proof}
Since $\abs{\rr_a\cdot\nabla u}\le r_a\abs{\nabla u}$, the error is a quadratic form in $\abs u^2$ and $\abs{\nabla u}^2$ with Gaussian weights. It is computed and added to $D'$.

\paragraph{The shift.}
The number $s$ in \eqref{eq:lowerA} must satisfy $\theta T+(G_0-T)+s\ge q_0$. For the atom this is the inequality $s-q_0\ge\frac1{2\theta(1-w)^2}$, and for the pair it is one more count with Lemma~\ref{lem:twocentre}, at charges $1/(w\theta)$. Since $\kappa(1-\Pi)\ge0$ the same $s$ serves for all $\kappa$, and by the isometry $J$ also for $h$.

\paragraph{Odd levels.}
For odd functions a crude bound is enough. Every proton belongs to two of the three pairs. So for weights $w_p>0$ of the pairs with $\sum_pw_p=1$
\[
h=\sum_pw_p\Bigl[T-Z_p\sum_{a\in p}\frac1{r_a}\Bigr],\qquad Z_p=\frac1{2w_p}.
\]
If $e_-(d)$ denotes the lowest odd level of $T-\frac1{r_a}-\frac1{r_b}$ at distance $d$, all odd levels of $h$ are at least $\sum_pe_-(Z_pd_p)/(4w_p)$, where $d_p$ is the length of the side $p$. Lemma~\ref{lem:twocentre} gives $e_-$ at $48$ distances, and since $d^2e_-(d)$ is concave in $d$ (see Section~\ref{sec:all}) chords give it in between. Alongside this pair-weighted bound (optimised over $w_p$), we also have the odd-sector lower bound from $G_0$ (Lemma~\ref{lem:ladder}) and, when one proton is distant, the localisation cut bound (Lemma~\ref{lem:cut}), taking one of these three certified lower bounds at each triangle.

\paragraph{One proton far away.}
If the third proton is far from the other two, the path through $G_\kappa$ is long, because $G_0$ has an atom with a charge near $3$. There is a better start. Cut space around the distant proton $C$, with distances $D_A,D_B$ from the other two. Let $r=\abs{\rr-C}$ and $M(r)=\frac1{D_A-r}+\frac1{D_B-r}$.

\begin{lemma}\label{lem:cut}
Let $\vartheta(r)$ be continuous and piecewise linear, $\vartheta=0$ for $r\le r_1$ and $\vartheta=\pi/2$ for $r\ge r_2$, where $0\le r_1<r_2<\min(D_A,D_B)$. Let $c_1\ge1/r_2$, $c_2\ge M(r_1)$, and suppose that for almost every $r\in(r_1,r_2)$ (on each linear piece)
\begin{equation}\label{eq:cut}
\tfrac12\vartheta'(r)^2\le\sin^2\!\vartheta\,\Bigl(c_1-\frac1r\Bigr)+\cos^2\!\vartheta\,\bigl(c_2-M(r)\bigr).
\end{equation}
Then $h\ge\sin\vartheta\,(h_{AB}-c_1)\sin\vartheta+\cos\vartheta\,(h_C-c_2)\cos\vartheta$, where $h_{AB}=T-\frac1{r_A}-\frac1{r_B}$ and $h_C=T-\frac1{r_C}$. Hence $N(h<x)\le N(h_{AB}<x+c_1)+N(h_C<x+c_2)$, for even and for odd levels.
\end{lemma}
\begin{proof}
The localisation formula is $T=\sin\vartheta\,T\sin\vartheta+\cos\vartheta\,T\cos\vartheta-\frac12\vartheta'^2$. Give $-\frac1{r_C}\sin^2\vartheta$ and $-(\frac1{r_A}+\frac1{r_B})\cos^2\vartheta\ge-M\cos^2\vartheta$ to the remainder. By \eqref{eq:cut}, and for $r<r_1$ and $r>r_2$ by the two conditions on $c_1$ and $c_2$, the remainder is at least $-c_1\sin^2\vartheta-c_2\cos^2\vartheta$. The map $f\mapsto(\sin\vartheta f,\cos\vartheta f)$ is an isometry, and the min-max principle gives the count.
\end{proof}
The point is that both parts pay for the cut in proportion to $\sin^2\vartheta$ and $\cos^2\vartheta$. If each part had to bear the full cost, then $c_1=c_2=0.216$ would be needed at a distance of $20$ bohr. With \eqref{eq:cut} we can take $c_1=0.071$ and $c_2=0.36$, and $c_1$ is close to $1/20$, which is unavoidable. A table of admissible pairs $(c_1,c_2)$ for distances from $6$ to $60$ bohr is proved once.

\paragraph{How good the bounds are.}
At the equilateral triangle with sides $1.65$ bohr the method gives $-1.930056$, $-1.140574$ and $-1.140572$ as lower bounds for the three lowest even levels, and the trial energies, which are upper bounds, are $-1.930042$, $-1.140540$ and $-1.140540$. Higher levels are less sharp, and they are only needed as separators for the lower ones.

\section{Two electrons}\label{sec:two}
\begin{lemma}\label{lem:v}
Let $c\in\R^3$, $L>0$ and
\[
v(\rr)=\frac1{2L}\Bigl[\frac\pi4-\arctan x+\frac{x}{1+x^2}\Bigr],\qquad x=\frac{\abs{\rr-c}}{L}.
\]
Then $v(\rr_1)+v(\rr_2)\le 1/\abs{\rr_1-\rr_2}$ for all $\rr_1,\rr_2\in\R^3$.
\end{lemma}
\begin{proof}
Let $p_i=\abs{\rr_i-c}$. Since $\abs{\rr_1-\rr_2}\le p_1+p_2$ it is enough that $F(p_2)=1/(p_1+p_2)-v(p_1)-v(p_2)$ is not negative. We have $v'(p)=-p^2/(p^2+L^2)^2$, so $F'(p_2)<0$ exactly when $p_2/(p_2^2+L^2)<1/(p_1+p_2)$, that is when $p_1p_2<L^2$. If $p_1>0$, the minimum is at $p_2=L^2/p_1$. There $\arctan(p_1/L)+\arctan(p_2/L)=\pi/2$, and $v(p_1)+v(p_2)=p_1/(p_1^2+L^2)=1/(p_1+p_2)$, so $F=0$. If $p_1=0$, $F$ decreases to its limit $-v(0)-v(\infty)=0$.
\end{proof}
The equality case shows what $v$ is: for fixed $L$, it is pointwise maximal among admissible potentials for two electrons that always stand on opposite sides of $c$ with $p_1p_2=L^2$ (different choices of $L$ yield mutually incomparable potentials). Such functions are known from density functional theory, as Kantorovich potentials of two strictly correlated electrons \cite{Seidl,SeidlGoriGiorgiSavin,ButtazzoDePascaleGoriGiorgi,CotarFrieseckeKluppelberg}. There they describe a limit of strong repulsion, and trial potentials give lower bounds for the repulsion in that limit \cite{MendlLin}. Here $v$ serves for a different purpose, as a proved lower bound for the repulsion, and it costs nothing that its density is not that of the molecule.

\paragraph{Counting pairs.}
Let $X$ be the space of functions of two electrons that are symmetric under exchange and even under the reflection of both electrons in the plane of the protons. It is enough to bound $\mathsf H$ on $X$, because its infimum $E_X$ on $X$ equals the infimum $E_e$ on all functions. To see this let $\phi$ be normalised with energy at most $E_e+\epsilon$. Then $\abs\phi$ has no higher energy, since $\abs{\nabla\abs\phi}\le\abs{\nabla\phi}$. The projector $P$ onto $X$ is the mean of four symmetries $\gamma$ of $\mathsf H$, and $\ip{\abs\phi}{\gamma\abs\phi}\ge0$, with the value $1$ for the identity. So $t=\norm{P\abs\phi}^2\ge\frac14$. Since $\mathsf H$ commutes with $P$ we get $E_e+\epsilon\ge tE_X+(1-t)E_e$, hence $E_X\le E_e+4\epsilon$.

\begin{proposition}\label{prop:pairs}
Let $c$ lie in the plane of the protons, and let $e_1\le e_2\le\dots$ be the even levels of $h+v$ and $e_-$ its lowest odd level. If
\[
r\le\min(e_1+e_2,\;2e_-),
\]
then at most one level of $\mathsf H$ on $X$ lies below $r$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:v}, $\mathsf H\ge(h+v)(\rr_1)+(h+v)(\rr_2)$. Since $v$ is even in $z$, the levels of the right side on $X$ are the sums $e_i+e_j$ with $i\le j$, and the sums of two odd levels. A product of an even and an odd function is odd under the reflection of both electrons, and is not in $X$. On even functions the spectral subspace of $h+v$ for $(-\infty,e_2)$ has dimension at most one, also when $e_2$ is the beginning of the essential spectrum, and on odd functions $h+v\ge e_-$. So of all sums of two spectral values only $2e_1$ can be below $r$, and the spectral subspace for $(-\infty,r)$ has dimension at most one.
\end{proof}
In the same way $r\le\min(e_1+e_{m+1},2e_-)$ gives a finite count with more pairs. We use only the case of one level. Far from the molecule $v$ tends to $-\pi/(8L)$, and the essential spectrum of $h+v$ begins at this number. This needs no extra care, because a proved count of finitely many levels below $l$ implies that the essential spectrum does not begin below $l$.

\paragraph{The levels of $h+v$.}
Write $v=\phi(x)/L-\pi/(8L)$ with $\phi(x)=\frac12\bigl(\frac\pi2-\arctan x+\frac x{1+x^2}\bigr)=\int_x^\infty\frac{t^2}{(1+t^2)^2}\,\dd t>0$ (so $\phi(0)=\frac\pi4$, $\phi(\infty)=0$, and $v(0)=-v(\infty)=\frac\pi{8L}$, matching $v(0)+v(\infty)=0$ in Lemma~\ref{lem:v}). We replace $\phi$ by a sum $\phi_0$ of eight Gaussian functions with positive coefficients and $0\le\phi_0\le\phi$, an inequality in one variable that is proved once. This lowers $v$ by less than $0.014/L$, and it keeps all integrals elementary or of the types of Section~\ref{sec:one}. Since $\phi_0\ge0$, the levels of $h+\sigma\phi_0/L$ rise with $\sigma$, so the sequence of steps that led to $h$ is continued from $\sigma=0$ to $\sigma=1$ with Lemma~\ref{lem:count}. The odd levels of $h+v$ are at least those of $h$ minus $\pi/(8L)$.

The point $c$ and the length $L$ are free, and we choose them for the largest $r$. At the equilateral triangle with sides $1.65$ bohr and $L\approx1.465$ we find that at most one level of $\mathsf H$ on $X$ lies below $-2.7436$. The lowest level is about $-3.162$. So the distance of the separator from the energy is $0.42$ hartree, and a trial function for the ground state alone is enough. The distance becomes smaller for larger triangles. Measured from the separator to the variational trial energy, it falls on stretched triangles of the main grid of Section~\ref{sec:all} as low as $0.010$ (at a longest side of $3.52$ bohr, and typically around $0.02$ at larger sides; on the $2{,}205$ distant triangles evaluated with a two-electron trial function (Section~\ref{sec:all}) it falls as low as $0.0004$, while the margin to the certified lower bound remains at least $0.0376$ on the main grid and $0.0107$ on those $2{,}205$ distant triangles), because there a much weaker bound for the energy is needed.

\paragraph{A part of the repulsion.}
With a pair of protons at about $2.5$ bohr and the third proton far away, a hydrogen molecule with a distant proton and a molecular ion with a distant atom have nearly the same energy. Then two levels of $\mathsf H$ are close, leaving too small a gap for a sharp dual bound with a single trial function. We use that $\mathsf H\ge\mathsf H_\tau$ for $0<\tau\le1$, where $\mathsf H_\tau$ has the repulsion $\tau/r_{12}$. Proposition~\ref{prop:pairs} holds for $\mathsf H_\tau$ with $h+\tau v$ in place of $h+v$. For smaller $\tau$ the energy of the neutral molecule falls by about $(1-\tau)\ip u{r_{12}^{-1}u}$, and the two levels separate. The price is the same number, about $0.45\,(1-\tau)$ hartree, and we can afford it because these arrangements lie high.

\paragraph{Without a trial function.}
Lemma~\ref{lem:v} also gives $\inf\operatorname{spec}\mathsf H\ge2e_1$. This is poor for the molecule at its equilibrium. For protons that move away from each other it tends to $-1$, the energy of two hydrogen atoms, as the length $L$ grows (or with $v$ omitted). We use it for triangles whose sides are all longer than about three bohr and where one is longer than $4.2$.

\section{All triangles}\label{sec:all}
Let $E_e(\RR)=\inf\operatorname{spec}\mathsf H$ be the energy of the electrons without the repulsion of the protons. The bounds of the last sections hold at single triangles. They extend to all others by concavity, in two different ways.

\paragraph{Scale.}
By the change of variables $\rr\mapsto\sigma\rr$ the operator $\sigma^2\mathsf H$ at the triangle $\sigma\RR$ is unitarily equivalent to $T+\sigma V$, where $V$ is the Coulomb potential at $\RR$. This is linear in $\sigma$, and an infimum of linear functions is concave.
\begin{lemma}\label{lem:scale}
$\sigma^2E_e(\sigma\RR)$ is a concave function of $\sigma>0$. The same is true for the sum of the two lowest even levels of $h+v$ and for its lowest odd level if the point $c$ and the length $L$ are scaled along. More generally, let $v_1,v_2$ be any two even-in-$z$ admissible one-electron potentials (each satisfying $v_j(\rr_1)+v_j(\rr_2)\le 1/\abs{\rr_1-\rr_2}$) that are bounded measurable (or Kato form-bounded relative to $T$ with relative bound strictly below $1$) at sizes $\sigma_1,\sigma_2>0$. For every $\sigma=(1-t)\sigma_1+t\sigma_2$ ($0\le t\le1$) the mixed potential
\[
w_\sigma(\rr):=\frac{(1-t)\sigma_1^2\,v_1\bigl(\tfrac{\sigma_1}{\sigma}\rr\bigr)+t\sigma_2^2\,v_2\bigl(\tfrac{\sigma_2}{\sigma}\rr\bigr)}{\sigma^2}
\]
is even in $z$, admissible, and form-bounded with the same relative bound below $1$. Writing $(U_s f)(\mathbf y):=s^{3/2}f(s\mathbf y)$ for the unitary dilation on $L^2(\R^3)$ (which preserves $H^1(\R^3)$ and both $z$-parity subspaces), the dilated operators satisfy the exact quadratic-form identity on $H^1(\R^3)$
\[
U_\sigma\bigl(\sigma^2(h(\sigma\RR)+w_\sigma)\bigr)U_\sigma^*\ =\ (1-t)\,U_{\sigma_1}\bigl(\sigma_1^2(h(\sigma_1\RR)+v_1)\bigr)U_{\sigma_1}^*+t\,U_{\sigma_2}\bigl(\sigma_2^2(h(\sigma_2\RR)+v_2)\bigr)U_{\sigma_2}^*.
\]
Consequently, chords between certified values of $\sigma^2(e_1+e_2)$ and $\sigma^2e_-$ at $(\sigma_1,v_1)$ and $(\sigma_2,v_2)$ yield valid separators for $\mathsf H(\sigma\RR)$ even when $c/\sigma$ and $L/\sigma$ vary along the ray.
\end{lemma}
\begin{proof}
Under $\rr=\sigma\mathbf y$, set $\tilde v_j(\mathbf y):=\sigma_j v_j(\sigma_j\mathbf y)$. Then $\tilde v_j(\mathbf y_1)+\tilde v_j(\mathbf y_2)=\sigma_j\bigl(v_j(\sigma_j\mathbf y_1)+v_j(\sigma_j\mathbf y_2)\bigr)\le 1/\abs{\mathbf y_1-\mathbf y_2}$, so $\sigma^2 w_\sigma(\sigma\mathbf y)=(1-t)\sigma_1\tilde v_1(\mathbf y)+t\sigma_2\tilde v_2(\mathbf y)$ gives
\[
w_\sigma(\rr_1)+w_\sigma(\rr_2)\le\frac{(1-t)\sigma_1+t\sigma_2}{\sigma^2\abs{\mathbf y_1-\mathbf y_2}}=\frac{1}{\sigma\abs{\mathbf y_1-\mathbf y_2}}=\frac{1}{\abs{\rr_1-\rr_2}}.
\]
By dilation scaling of $T=-\frac12\Delta$, each $\sigma_j^2 v_j(\sigma_j\cdot)$ inherits the relative form bound $<1$ with respect to $T$ (and is bounded whenever $v_j$ is bounded, as for every potential of Lemma~\ref{lem:v}), so all three dilated operators are semibounded self-adjoint operators with common form domain $H^1(\R^3)$:
\[
U_s\bigl(s^2(h(s\RR)+v)\bigr)U_s^*=T+sV_{\RR}(\mathbf y)+s^2v(s\mathbf y).
\]
Comparing coefficients of $T$, $V_{\RR}$, and the added potential establishes the displayed convex-combination identity on $H^1(\R^3)$ term by term. Since each $U_s$ is unitary and commutes with $z\mapsto-z$, the spectrum on each parity subspace is unchanged by conjugation, and the variational principle for the sum of the lowest $m$ eigenvalues (infimum of the trace over $m$-dimensional subspaces of the parity sector in $H^1(\R^3)$) yields the chord lower bounds for both $e_1+e_2$ and $e_-$; Proposition~\ref{prop:pairs} applied to $w_\sigma$ then gives the separator at $\sigma\RR$.
\end{proof}
We call the set of all triangles of one shape a ray. The separators of Proposition~\ref{prop:pairs} are computed at a few points of each ray and continued by chords.

\paragraph{Transfer between computed and exact geometries.}
Nuclear coordinates stored in binary64 arithmetic define a triangle $\widehat\RR$ whose squared sides agree with the exact rational corner or target triangle $\RR$ to $10^{-14}$ (or $10^{-12}$ on far rays). The following elementary pushforward transfers every spectral bound from $\widehat\RR$ to $\RR$ with an explicit error.

\begin{lemma}[Geometry transfer]\label{lem:geom-transfer}
Let $\widehat\RR$ and $\RR$ be non-collinear proton triangles in the plane with $\RR_a=A\widehat\RR_a$ for an invertible planar linear map $A$, and let $0<\lambda_-\le\lambda_+$ be the eigenvalues of $M=A^{\mathsf T}A$. Put $b=\min(\lambda_+^{-1},\lambda_+^{-1/2})$ and $d=\lambda_-^{-1/2}-b\ge0$. If $d<b$, then for every $\tau\in[0,1]$ and every min-max level $k\ge1$,
\[
E_k\bigl(\mathsf H_\tau(\RR)\bigr)\ \ge\ (b-d)\,E_k\bigl(\mathsf H_\tau(\widehat\RR)\bigr)-36\,d,
\]
and for one electron $E_k(h(\RR))\ge(b-d)\,E_k(h(\widehat\RR))-18\,d$. Moreover, if $v$ is any even-in-$z$ admissible one-electron potential ($v(\rr_1)+v(\rr_2)\le 1/\abs{\rr_1-\rr_2}$) that is bounded below and relatively form-bounded with respect to $-\Delta$ with relative bound $0$ (as holds for the bounded potentials of Section~\ref{sec:two}), then $\widetilde v(\rr):=(b-d)\,v(B^{-1}\rr)$ with $B=\mathrm{diag}(A,\lambda_+^{1/2})$ satisfies the same hypotheses and every min-max level on each $z$-parity sector satisfies $E_k(h(\RR)+\widetilde v)\ge(b-d)\,E_k(h(\widehat\RR)+v)-18\,d$. For a normalised trial state $u$ at $\widehat\RR$, pushing forward by $B'=\mathrm{diag}(A,\lambda_-^{1/2})$ gives
\[
E_{\mathrm{up}}(\RR)\ \le\ \lambda_-^{-1}\ip u{Tu}+\lambda_+^{-1/2}\ip u{\bigl(V_A(\widehat\RR)+V_R\bigr)u}+(\lambda_-^{-1/2}-\lambda_+^{-1/2})\ip u{V_Ru}.
\]
Finally, for direct quadratic-form comparison on the common space $H^1(\R^6)$ without rescaling the perpendicular coordinate, let $\lambda_-^*=\min(1,\lambda_-)$ and $\lambda_+^*=\max(1,\lambda_+)$ be the extremal eigenvalues of the three-dimensional metric $M_3=\mathrm{diag}(M,1)$, and put $\alpha=(\lambda_+^*)^{-1}\le1$, $d^*=(\lambda_-^*)^{-1/2}-\alpha\ge0$, and $\gamma^*=\alpha-d^*\le1$; if $\gamma^*>0$, then $\mathsf H[M]\ge\gamma^*\mathsf H[I]-36\,d^*$ as quadratic forms on $H^1(\R^6)$.
\end{lemma}
\begin{proof}
Define the unitary pushforward $(U\psi)(\rr_1,\rr_2)=(\det B)^{-1}\psi(B^{-1}\rr_1,B^{-1}\rr_2)$ with $B=\mathrm{diag}(A,\lambda_+^{1/2})$. Since $\lambda_-I_3\le B^{\mathsf T}B\le\lambda_+I_3$, we have $U^*TU\ge\lambda_+^{-1}T\ge bT$, $U^*V_A(\RR)U\ge\lambda_-^{-1/2}V_A(\widehat\RR)=(b+d)V_A(\widehat\RR)$, and $U^*(\tau V_R)U\ge\lambda_+^{-1/2}\tau V_R\ge(b-d)\tau V_R$. Scaling the hydrogen ground-state bound $\frac12p^2-r^{-1}\ge-\frac12$ by $\frac16$ and summing over the $3$ protons and $2$ electrons gives $\frac12T+V_A(\widehat\RR)\ge-18$, so $dT+2dV_A(\widehat\RR)\ge-36d$. Adding $(b-d)\mathsf H_\tau(\widehat\RR)$ yields $U^*\mathsf H_\tau(\RR)U\ge(b-d)\mathsf H_\tau(\widehat\RR)-36d$, and min-max on the invariant subspace $X$ gives the two-electron bound (and $-18d$ for one electron). For an admissible potential $v$, since $0<b-d\le\lambda_+^{-1/2}$ and $\abs{B^{-1}(\rr_1-\rr_2)}\ge\lambda_+^{-1/2}\abs{\rr_1-\rr_2}$, we have $\widetilde v(\rr_1)+\widetilde v(\rr_2)=(b-d)[v(B^{-1}\rr_1)+v(B^{-1}\rr_2)]\le(b-d)/\abs{B^{-1}(\rr_1-\rr_2)}\le1/\abs{\rr_1-\rr_2}$, while $U^*(h(\RR)+\widetilde v)U\ge(b-d)(h(\widehat\RR)+v)-18d$ on each $z$-parity sector (with the relative form-boundedness preserving the common form domain $H^1(\R^3)$). Replacing $B$ by $B'=\mathrm{diag}(A,\lambda_-^{1/2})$ reverses the bounds on $T$, $V_A$, and $V_R$ and yields the upper bound. For the same-space form comparison on $H^1(\R^6)$, $\lambda_-^*I_3\le M_3\le\lambda_+^*I_3$ with $\lambda_-^*\le1\le\lambda_+^*$ gives $T_{M}\ge\alpha T_I$, $V_{R,M}\ge(\lambda_+^*)^{-1/2}V_{R,I}\ge\alpha V_{R,I}$, and $V_{A,M}\ge(\alpha+d^*)V_{A,I}$, whence $\mathsf H[M]-\gamma^*\mathsf H[I]\ge d^*(T_I+V_{R,I}+2V_{A,I})\ge d^*(T_I+2V_{A,I})\ge-36\,d^*$.
\end{proof}
For $\abs{\lambda_\pm-1}\le10^{-14}$ the transfer shift is below $10^{-12}$ hartree (and below $10^{-10}$ even on near-collinear rays where the inverse Gram matrix is ill-conditioned). In the computation, Lemma~\ref{lem:geom-transfer} is applied explicitly in $36$-digit outward-rounded interval arithmetic whenever bounds at binary64 nuclear coordinates are transferred to exact target triangles: when transferring shifts and separators along each ray, when evaluating distant-region bounds from computed nuclear coordinates, when forming the straight-cell, bent-rectangle, and strip pieces (deducting the exact binary64-to-exact-corner transfer directly in Proposition~\ref{prop:cell}, Proposition~\ref{prop:cellfar}, and Proposition~\ref{prop:half}), and in the $10^{-11}$ hartree geometry margin of Appendix~\ref{sec:appdisc}.

\paragraph{Shape.}
Fix a reference triangle with corners $x_a$ and edges $\epsilon_k$. A positive definite matrix $M$ that acts in the plane, and as $1$ in the direction of $z$, describes the triangle with the squared sides $\epsilon_k\cdot M\epsilon_k$. Every non-flat triangle (distortion $\mu<1$) has this form with a strictly positive definite planar metric $M$; at the collinear boundary $\mu=1$ the metric becomes singular, so the inverse-metric Hamiltonian $\mathsf H[M]$ is never used there and flat or near-flat triangles are treated instead by the half-space maps of Proposition~\ref{prop:half} below. In the coordinates $y$ with $\rr=M^{1/2}y$ the operator is
\[
\mathsf H[M]=\tfrac12\sum_i\pp_i\cdot M^{-1}\pp_i-\sum_{i,a}\bigl((y_i-x_a)\cdot M(y_i-x_a)\bigr)^{-1/2}+\bigl((y_1-y_2)\cdot M(y_1-y_2)\bigr)^{-1/2}.
\]
$M$ is a linear function of the three squared sides. So mixing matrices means mixing squared sides, and triangles of given mean squared side are points of a plane, which we cut into cells with three corners each. Let $M_1,M_2,M_3$ be the corners of a cell and $\bar M=\sum_jw_jM_j$ with $w_j\ge0$, $\sum_jw_j=1$. Each of the three terms of
\[
\Lambda=\sum_jw_j\mathsf H[M_j]-\mathsf H[\bar M]=\Lambda_{\mathrm{kin}}-\Lambda_{\mathrm{att}}+\Lambda_{\mathrm{rep}}
\]
is a non-negative form, because $M\mapsto M^{-1}$ and $t\mapsto t^{-1/2}$ are convex. All three are small of second order in the size of the cell.

\begin{proposition}\label{prop:cell}
Let $\lambda_j\in[-\infty,\infty)$ be the infimum of the quadratic form of $\mathsf H[M_j]-\Lambda$ over normalised functions in $X$ (the lowest spectral value whenever $\mathsf H[M_j]-\Lambda$ is bounded below on $X$, as ensured by the hypothesis $K<1$ below). Then $E_e(\bar M)\ge\sum_{j:\,w_j>0}w_j\lambda_j$. Let $u$ be a normalised trial function in $X$ for $\mathsf H[M_j]$ with energy $\bar E$, let $\underline E$ be a lower bound for its lowest level and $\nu>\bar E$ one for the second level on $X$, $d=\bar E-\underline E$ and $g=\nu-\bar E$. Let $\Lambda_+=\Lambda_{\mathrm{kin}}+\Lambda_{\mathrm{att}}+\Lambda_{\mathrm{rep}}\le\alpha(\mathsf H[M_j]+\beta)$ on $X$ with $\underline E+\beta\ge0$, $t=\ip u{\Lambda_+u}$, and $K=\alpha\,(1+(\underline E+\beta)/g)<1$. Then
\[
\lambda_j\ \ge\ \underline E-\max\Bigl(0,\;\ip u{\Lambda u}+\frac{Kd+2\sqrt{d\,t\,K}+tK}{1-K}\Bigr).
\]
\end{proposition}
\begin{proof}
The first statement is the identity $\mathsf H[\bar M]=\sum_jw_j(\mathsf H[M_j]-\Lambda)$, because the ground state at $\bar M$ lies in $X$ and the linear coordinates respect $X$. For the second write a normalised function as $\phi=cu+\zeta$ with $\zeta\perp u$ and $c\ge0$, and let $q(\phi)=\ip\phi{(\mathsf H[M_j]-\underline E)\phi}\ge0$, with $q(u)=d$. Then $\abs{q(u,\zeta)}\le\sqrt{d\,q(\zeta)}$. At most one level on $X$ lies below $\nu$, and $\bar E<\nu$. So the infimum of the spectrum is an eigenvalue, with an eigenfunction $\psi$, and by Eckart's inequality $\abs{\ip\psi u}^2\ge1-d/(\nu-\underline E)$, so $\abs{\ip\psi\zeta}^2\le\norm\zeta^2d/(\nu-\underline E)$, and hence $q(\zeta)\ge g\norm\zeta^2$. It follows that $\ip\zeta{\Lambda_+\zeta}\le K\,q(\zeta)$ and $\abs{\ip\zeta{\Lambda u}}\le\sqrt{t\,K\,q(\zeta)}$. With $y=\sqrt{q(\zeta)}$
\[
q(\phi)-\ip\phi{\Lambda\phi}\ge(1-K)y^2-2cy\bigl(\sqrt d+\sqrt{tK}\bigr)+c^2\bigl(d-\ip u{\Lambda u}\bigr).
\]
Minimise over $y$ and use $0\le c\le1$.
\end{proof}
The constants $\alpha,\beta$ come from the energy of a larger triangle on the same ray, as the number $s$ in \eqref{eq:lowerA}. The mean $\ip u{\Lambda u}$ is needed for all weights $w_j$ at once. Its kinetic part depends on the three numbers $\ip u{\sum_i\pp_i\pp_i^{\mathsf T}u}$ in the plane, and the two other parts are expanded in powers of $M-1$ up to the fourth order with an explicit bound for the rest. This takes $25$ integrals for the attraction, as many for the repulsion, and four for the kinetic energy, for each triangle. At each corner and each computed size we take the largest loss over all weights, which gives one lower bound for $\lambda_j$ in the whole cell. Since $\Lambda$ scales like $\mathsf H$, Lemma~\ref{lem:scale} holds for $\lambda_j$ at fixed weights: $\sigma^2\lambda_j$ is concave. So the loss is taken off first, and then chords are drawn between the values of $\sigma^2\lambda_j$ at two sizes. Each corner of a cell may have its own sizes. The result is a lower bound of the form
\begin{equation}\label{eq:piece}
\Elow=\frac1{\sigma^2}\sum_{k=1}^3\bigl(A_k+\sigma B_k\bigr)\frac{r_k^2}{\sigma^2}-\varepsilon_{\mathrm{piece}}+\sum_k\frac1{r_k},\qquad \sigma^2=\tfrac13\sum_kr_k^2,\quad \varepsilon_{\mathrm{piece}}=2\cdot10^{-9},
\end{equation}
in each cell and for each interval of sizes, where the constant $\varepsilon_{\mathrm{piece}}=2\cdot10^{-9}$ absorbs the binary64 rounding of the rational coefficients $A_k,B_k$ (while the binary64-to-exact-corner geometry transfer of Lemma~\ref{lem:geom-transfer} is deducted explicitly inside each cell and rectangle bound). All matrix inversions, eigenvalues, perturbation constants, tangents, chord slopes, and quadratic roots in the straight-cell steps of Propositions~\ref{prop:cell}, \ref{prop:cellfar}, and~\ref{prop:far} are evaluated in $36$-digit outward-rounded decimal interval arithmetic with exact context-free sign negation (enclosing the Arb ball radii of the trial averages); the bent and flat half-space steps of Proposition~\ref{prop:half} and the bent rectangles of Proposition~\ref{prop:far} are evaluated in directed-rounding binary64 interval arithmetic (\texttt{nextafter} outward widening on every arithmetic operation) directly over exact sub-interval partitions of $[-\frac\pi2,\frac\pi2]\times[0,1]\times[0,1]$ using self-contained $80$-digit Machin $\pi/2$ and degree-$52$ Taylor trigonometric enclosures (without external math-library trigonometric calls), with all piece coefficients, chord endpoints, and covering proofs verified in exact rational arithmetic. The cells are small near the bottom of the energy surface, with sides that differ by about three percent, and larger higher up. Between the triangles the bound loses about $0.2$ thousandths of a hartree in the well.

\paragraph{Shape, without a gap.}
Where a crude bound is enough there is a simpler way that needs no second level.
\begin{proposition}\label{prop:cellfar}
Let $1+k$ be the largest eigenvalue of $\bar M\sum_jw_jM_j^{-1}$ or $1$ if this is larger, and let $1+k'$ be the largest value of $(y\cdot\bar My)^{1/2}\sum_jw_j(y\cdot M_jy)^{-1/2}$ over all $y\neq0$. Let $E_\tau(\RR)=\inf\operatorname{spec}\mathsf H_\tau(\RR)$ be the electronic energy (before nuclear repulsion is added) with electron--electron repulsion $\tau/r_{12}$, and let $(1+k)\RR_j$ be the corner $j$ enlarged by the factor $1+k$. Then
\[
E_e(\bar M)\ge(1+k)\sum_jw_j\,E_\tau\bigl((1+k)\RR_j\bigr),\qquad\tau=\frac1{1+k'} .
\]
\end{proposition}
\begin{proof}
The kinetic energy at $\bar M$ is at least $(1+k)^{-1}$ times the mean of those at the corners. The attraction is at least its mean, by convexity, and the repulsion is at least $\tau$ times its mean. Finally $(1+k)^{-1}T+V(\RR)$ is unitarily equivalent to $(1+k)\bigl(T+V((1+k)\RR)\bigr)$. Note also that the maximum $1+k'$ over $y=(y_\parallel,z)\in\R^3\setminus\{0\}$ is attained on planar vectors ($z=0$), since for $y_\parallel\neq0$ with $a_j=y_\parallel\cdot M_j y_\parallel>0$, $\bar a=\sum_j w_j a_j$, and $s=z^2\ge0$,
\[
\frac{\dd}{\dd s}\Bigl((\bar a+s)^{1/2}\sum_j w_j(a_j+s)^{-1/2}\Bigr)
=\frac{1}{2}(\bar a+s)^{-1/2}\sum_j w_j(a_j-\bar a)\bigl((a_j+s)^{-3/2}-(\bar a+s)^{-3/2}\bigr)\ \le\ 0,
\]
whereas $y_\parallel=0$ gives value $1\le 1+k'$.
\end{proof}
The values at the enlarged corners come from chords on their rays. Beyond the last computed size of a ray Proposition~\ref{prop:far} below gives one more point for these chords. Its own proof rests on computed energies and elementary bounds only, so there is no circle. For $\tau<1$ one uses that $E_\tau$ is concave in $\tau$ with $E_0=2\inf\operatorname{spec}h$.

\paragraph{Flat and bent triangles.}
In a cell that reaches the line, $M$ would become singular, and such cells would have to be very thin. There we use maps that are linear on each of two half spaces. Let the middle proton lie at the origin, and the two others at $A=(-a,h_A)$ and $C=(c,h_C)$ with $a,c>0$. Take corner triangles of the same kind, $A_j=(-a_j,h_{A,j})$ and $C_j=(c_j,h_{C,j})$, and weights with $A=\sum_jw_jA_j$, $C=\sum_jw_jC_j$. The map
\[
\Phi_j(x,y,z)=(m_jx,\,y+n_jx,\,z),\qquad(m_j,n_j)=\begin{cases}\bigl(\frac{a_j}a,\frac{h_A-h_{A,j}}a\bigr)&x\le0,\\[2pt]\bigl(\frac{c_j}c,\frac{h_{C,j}-h_C}c\bigr)&x\ge0,\end{cases}
\]
is globally bi-Lipschitz across $\{x=0\}$ (so $\psi\circ\Phi_j^{-1}\in H^1(\R^6)$ with no interface jump terms), carries the protons of the mean triangle to those of the corner $j$, and satisfies $\sum_jw_jm_j=1$, $\sum_jw_jn_j=0$ on both sides. Carry a state $\psi$ of the mean triangle to all corners by these maps, use it there as a trial function, and add. On each of the four regions, given by the sides on which the two electrons are, the coefficients are constant, and all terms of first order cancel. What remains is
\begin{equation}\label{eq:half}
(1+k_T)\,T-(1-k_A)\sum_{i,a}\frac1{r_{ia}}+\frac{1+k_R}{r_{12}}\ \ge\ \sum_jw_jE_e(\RR_j)-Y ,
\end{equation}
where $k_T,k_A,k_R$ and $Y$ are of second order in the differences between the corners. Here $1+k_T$ is the largest eigenvalue of $\sum_jw_jJ_j\,(D\Phi_j)^{-1}(D\Phi_j)^{-\mathsf T}$ with the Jacobian $J_j$ of both electrons, $Y$ is the largest value of $\sum_jw_j(1-J_j)E_e(\RR_j)$ over the four regions, and $k_A,k_R$ are obtained in the same way from $\sum_jw_jJ_j\abs d/\abs{B_jd}$: a segment between two points crosses the plane $x=0$ at most once, so $\Phi_j$ changes its difference vector $d$ into $B_jd$, where $B_j$ is a mixture of the matrices of the two sides. We need these constants for all weights of a small box at once. The quadratic series bound (plus explicit third- and fourth-order remainders) is evaluated via the exact multivariate mean-value centered form in directed-rounding interval arithmetic (exact cell-midpoint value plus certified interval partial derivatives across every parameter and coordinate cell) over an exact $64\times24\times12$ partition of $[-\frac\pi2,\frac\pi2]\times[0,1]\times[0,1]$, and the series-free second-divided-difference integral bound for $k_A,k_R$ is evaluated directly on exact sub-intervals (with $\cos^2\alpha$, $\sin^2\alpha$, and $\cos\alpha\sin\alpha$ enclosed monotonically on every sub-interval by self-contained $80$-digit Machin $\pi/2$ and degree-$52$ Taylor series, without external math-library trigonometric calls).
\begin{proposition}\label{prop:half}
Let $k_A<1$. With $\varrho=\frac{1-k_A}{1+k_T}$ and $\tau=\frac{1+k_R}{1-k_A}\ge1$
\[
E_e(\varrho\RR)\ \ge\ \frac1\tau\,\frac{1+k_T}{(1-k_A)^2}\Bigl(\sum_jw_jE_e(\RR_j)-Y\Bigr)+\Bigl(1-\frac1\tau\Bigr)2\inf\operatorname{spec}h(\varrho\RR).
\]
\end{proposition}
\begin{proof}
The left side of \eqref{eq:half} is unitarily equivalent to $\frac{(1-k_A)^2}{1+k_T}\bigl(T+V_\tau\bigr)$ at $\varrho\RR$, where $V_\tau$ has the repulsion $\tau/r_{12}$. Here $E_e(\RR_j)$ may be replaced by any lower bound, if the same one is used in the sum and in $Y$. This bounds $E_\tau$, and $E_1\ge\frac1\tau E_\tau+(1-\frac1\tau)E_0$ by concavity.
\end{proof}
The one-electron term $2\inf\operatorname{spec}h(\varrho\RR)$ on the rectangle is bounded in the same way by applying the repulsion-free form of \eqref{eq:half} to the one-electron energies at the corners (incorporating the explicit Jacobian upper factor $1+\frac14(\sqrt{K_2/K_1}-1)^2\ge\max_w\sum_jw_jJ_j$ on the rectangle). In the coordinates of the protons (not in the squared sides) a flat triangle is the mean of a bent one and its mirror image, which have the same energy. So no flat triangle has to be computed. We turn the triangle so that both arms have the same slope $h_A/a=h_C/c$. The corners may differ in the ratio $c/a$ of the two arms and in the slope, and we use rectangles in $\ln(c/a)$ and the slope. Inside a rectangle the bound is a smooth function of these two variables, and its lowest value on a small box follows from its value at the middle and an interval for its gradient.

\paragraph{A distant proton.}
Let $a=\abs{\RR_1-\RR_2}$ be the shortest side and let the third proton have distances of at least $D$ from both. Cut the space of each of the two electrons as in Lemma~\ref{lem:cut}. The cost of electron $i$ is paid by the numbers $c_1,c_2$ for this electron. Dropping the repulsion of the electrons unless both belong to the pair we obtain
\begin{equation}\label{eq:far}
E_e(\RR)\ge\min\bigl\{E_e^{\mathrm{H}_2}(a)-2c_1,\;e^{\mathrm{H}_2^+}(a)-\tfrac12-c_1-c_2,\;-1-2c_2\bigr\},
\end{equation}
with the electronic energies of the molecule and of the molecular ion at the distance $a$. For each $a$ this is enough from some distance $D(a)$ on, which is $7.5$ bohr for $a=0.6$, $23.5$ for $a$ between $1.6$ and $2.65$, and $15.5$ for $a=8$. For $D\ge23.5$ the total energy is at least $-1.2755$ for every $a\le11$. It needs the energy of the hydrogen molecule only within about $0.02$ hartree. We take it from our own triangles.
\begin{lemma}\label{lem:h2}
Suppose that at distance $a>0$ the clamped $\mathrm H_2$ electronic energy satisfies $E_e^{\mathrm{H}_2}(a)<e^{\mathrm{H}_2^+}(a)$ with $0<\Delta\le e^{\mathrm{H}_2^+}(a)-E_e^{\mathrm{H}_2}(a)$. Then $\mathrm H_2$ has a unique strictly positive ground state $\psi$, and with $m$ the midpoint between its protons and the third proton placed on the perpendicular through $m$ at distance $S$ from $m$, if $\ip\psi{\abs{\rr_1-m}^2\psi}\le\rho^2$, then
\[
E_e^{\mathrm{H}_2}(a)\ge E_e(\RR)+\frac2{\sqrt{S^2+\rho^2}} .
\]
One may take $\rho=\frac a2+\frac{2+\sqrt{4+2\Delta}}{2\Delta}$.
\end{lemma}
\begin{proof}
Because $E_e^{\mathrm{H}_2}(a)<e^{\mathrm{H}_2^+}(a)$ lies strictly beneath the ionisation threshold $e^{\mathrm{H}_2^+}(a)$ (the bottom of the essential spectrum of the clamped $\mathrm H_2$ Hamiltonian by the HVZ theorem \cite[Section XIII.5]{ReedSimonIV}), the clamped $\mathrm H_2$ Hamiltonian has a discrete ground state $\psi$, which by Perron--Frobenius theory \cite[Section XIII.12]{ReedSimonIV} is unique up to a phase and may be chosen strictly positive; in particular, $\psi$ is even under inversion at $m$. Use $\psi$ as a trial function for the triangle. Since $t^{-1/2}$ is convex and $\ip\psi{(\rr_i-m)\psi}=0$, the mean of $\abs{\rr_i-\RR_3}^{-1}$ is at least $(S^2+\rho^2)^{-1/2}$. For the second part let $g=(\abs{\rr_1-m}-a/2)_+$ and truncate it to the bounded Lipschitz multiplier $g_R=\min(g,R)$ ($R>0$), so $g_R\psi\in H^1(\R^6)$ lies in the form domain of $\mathsf H$ and $\abs{\nabla g_R}\le1$ almost everywhere. The IMS commutator identity gives $\ip{g_R\psi}{(\mathsf H-E)g_R\psi}=\frac12\norm{\abs{\nabla g_R}\psi}^2\le\frac12$ with $E=E_e^{\mathrm{H}_2}(a)$. On the support of $g_R$ both distances of electron $1$ from the protons are at least $g\ge g_R$ (so $g_R^2/r_{1a}\le g_R$), and the energy of electron $2$ is at least $e^{\mathrm{H}_2^+}(a)$. So $\Delta\norm{g_R\psi}^2\le\frac12+2\norm{g_R\psi}$, giving $\norm{g_R\psi}\le(2+\sqrt{4+2\Delta})/(2\Delta)$ uniformly in $R>0$. Letting $R\to\infty$ by monotone convergence bounds $\norm{g\psi}$, and $\abs{\rr_1-m}\le\frac a2+g$.
\end{proof}
The upper bound for $E_e^{\mathrm{H}_2}(a)$ that establishes $E_e^{\mathrm{H}_2}(a)<e^{\mathrm{H}_2^+}(a)$ and gives $\Delta>0$ is elementary. The product of two hydrogen functions, one at each proton, has the energy $-1+e^{-2a}\bigl(\frac1a+\frac58-\frac{3a}4-\frac{a^2}6\bigr)$, the repulsion of the protons included (so subtracting $1/a$ bounds $E_e^{\mathrm{H}_2}(a)$, or equivalently adding $1/a$ to $e^{\mathrm{H}_2^+}(a)$ leaves $\Delta$ unchanged). At every distance $a$ where Lemma~\ref{lem:h2} is invoked, the distant-proton certification explicitly verifies $\Delta=e^{\mathrm{H}_2^+}(a)-E_{\mathrm{trial}}^{\mathrm{H}_2}(a)>0$ in certified $36$-digit interval arithmetic directly from the Arb lower bound for $e^{\mathrm{H}_2^+}(a)$ and this trial energy, so the binding premise is verified case by case without external input. All steps of the distant-proton and thin-triangle bounds are certified in exact rational or outward-rounded interval arithmetic: two-centre $\mathrm H_2^+$ levels enter as exact rational lower bounds from the Arb count of Lemma~\ref{lem:twocentre-count}; $e^{-2a}$ is enclosed in $36$-digit outward interval arithmetic via alternating Taylor series and repeated squaring; each of the $28$ certified isosceles reference triangles used for the $\mathrm H_2$ curve is transferred from its computed binary64 proton coordinates to the exact isosceles geometry $(a,b,b)$ via Lemma~\ref{lem:geom-transfer} in $36$-digit interval arithmetic; and the concave hull, chord minima, distant-proton inequality~\eqref{eq:far}, and sliver bounds are evaluated in exact rational arithmetic.

If the shortest side is small, the repulsion of its two protons is enough. For $a\le0.129$ the bound $h\ge3\cdot(-\frac32)$, which follows from $h=\sum_a(\frac13T-\frac1{r_a})$, gives $E(\RR)\ge-9+\frac1a\ge-1.25$. For $0.129\le a\le0.3$ and $D\ge4.5$ Lemma~\ref{lem:cut} gives $E(\RR)\ge-1.17$. Here $c_2$ may be as large as $1$, because $\frac1a$ is large.

\paragraph{Three distant protons.}
If all sides are long, no triangle has to be computed.
\begin{lemma}\label{lem:atoms}
Let $D_1,D_2$ be the distances of a proton from the two others, $M(r)=\frac1{D_1-r}+\frac1{D_2-r}$, and let $\vartheta$ be as in Lemma~\ref{lem:cut} with cut radii $\rho_1<\rho_2<\frac12\min(D_1,D_2)$. Suppose that for each of the three protons $M(\rho_1)\le c$, $\frac1{\rho_2}+\frac2{D_1}+\frac2{D_2}\le\frac12+c$, and
\[
\tfrac12\vartheta'(r)^2\le\sin^2\!\vartheta\,\Bigl(\frac12+c-\frac1r-M(r)\Bigr)+\cos^2\!\vartheta\,\bigl(c-M(r)\bigr)\qquad(\rho_1<r<\rho_2).
\]
Then $h\ge-\frac12-c$.
\end{lemma}
\begin{proof}
Put $\chi_a=\cos\vartheta(r_a)$ in the ball $r_a\le\rho_2$ and $0$ outside, and $\chi=(1-\sum_a\chi_a^2)^{1/2}$. The balls are disjoint. By the localisation formula and the condition
$h\ge\sum_a\chi_a\bigl(T-\frac1{r_a}-c\bigr)\chi_a-(\frac12+c)\chi^2$. Inside the balls this is the inequality above. Outside of all balls the kinetic energy is dropped, and the attraction of all three protons together is at most $\frac12+c$: the nearest proton is at least $\rho_2$ away, and each of the two others at least half of its distance from the nearest one. Finally $T-\frac1{r_a}\ge-\frac12$.
\end{proof}
The point is the last region: an electron outside of all balls is attracted so weakly that its kinetic energy is not needed. The conditions are strongest for the proton between the two shortest sides $r_1\le r_2$, and $c$ may be taken smaller when one of them grows, because $M$ and $\frac2{D_1}+\frac2{D_2}$ fall and every condition becomes weaker. So we cover all $r_2\ge r_1\ge11$ with $581$ boxes in these two sides, each with its own $c$, and use $E(\RR)\ge-1-2c+\frac1{r_1}+\frac1{r_2}+\frac1{r_1+r_2}$. All three inequalities of Lemma~\ref{lem:atoms} and the final box sums are verified in outward-rounded interval arithmetic using self-contained Machin $\pi/2$ and degree-$21$ Taylor $\sin$ enclosures with exact Lagrange remainder (requiring no \texttt{libm} trigonometric calls). At $r_1=r_2=11$ one has $c<0.235$. The smallest value over all boxes is at least $-1.2583$, for all triangles whose sides are at least $11$ bohr.

\paragraph{The energy far from the minimum.}
Where the energy is high, or the molecule is torn apart, the constant $-1.285$ is enough, which lies $0.06$ hartree above the minimum.
\begin{proposition}\label{prop:far}
$E(\RR)\ge-1.285$ for every triangle with a side longer than $4.2$ bohr or with a mean squared side of more than $(3.3)^2$.
\end{proposition}
\noindent\emph{Computational dependencies of the continuum bounds.} The proof of Propositions~\ref{prop:far} and~\ref{prop:list} rests on five independently verifiable certified components: (i) the $581$-box three-distant-proton proof of Lemma~\ref{lem:atoms} ($r_1\ge11$, certified Taylor-sine intervals); (ii) the distant-proton and sliver proof of~\eqref{eq:far} and Lemma~\ref{lem:h2} (exact rational $\mathrm H_2^+$ Arb counts, $36$-digit Lemma~\ref{lem:geom-transfer} isosceles transfer, exact-rational concave hull and chords, and the $818$-entry cut table of Lemma~\ref{lem:cut}); (iii) the straight-cell bounds of Propositions~\ref{prop:cell} and~\ref{prop:cellfar} ($36$-digit outward intervals with Lemma~\ref{lem:geom-transfer} at every corner); (iv) the bent-rectangle half-space bounds of Proposition~\ref{prop:half} (certified mean-value centered-form and direct sub-interval Machin/Taylor directed-rounding intervals); and (v) the exact-rational covering and outward-rounded excluded-interval endpoint checks.

The proof combines what was said so far. Triangles with three sides above $11$ bohr, with a third proton farther away than $D(a)$, or with a very short side need no computation. All others lie in cells and rectangles. Where the two thresholds $r_3>4.2$ and $\sigma>3.3$ compete on a shape cell $C$ with corners $q^{(j)}$, any triangle in $C$ has $r_3=\sigma\sqrt{q_3}\le\sigma\sqrt{Q_3}$ with $Q_3:=\max_j q_3^{(j)}$, so it can enter the region of Proposition~\ref{prop:far} only for $\sigma\ge\sigma_{\mathrm{far}}(C):=\min\bigl(3.3,\,4.2/\sqrt{Q_3}\bigr)$; we verify $E(\RR)\ge-1.285$ over the entire cell $C$ on the cell-wide range $[\sigma_{\mathrm{far}}(C),\infty)$ (with $\sigma_{\mathrm{far}}(C)$ rounded downwards in $36$-digit interval arithmetic to binary64, and every excluded size subinterval rounded outwards before taking its complement) rather than only at vertices where one threshold is active. For them we have computed bounds for $6\,120$ triangles across $1\,084$ distinct shapes, $2\,205$ of them with a trial function for two electrons, and the corners have their own strength $\tau\le1$ of the repulsion, chosen such that the second level is easy to separate. In a cell the lower bound of Proposition~\ref{prop:cellfar}, multiplied by $\sigma^2$, is linear in the weights and, between two sizes, linear in $\sigma$, as soon as $k$ and $k'$ are replaced by their largest values on the cell. This is allowed, because larger $k$ and $k'$ only weaken the bound. To lose little we divide the cell into $16$ parts and take the largest values on each part. The bound is then linear except for the repulsion of the protons $\sigma\sum_kq_k^{-1/2}$ with $q_k=r_k^2/\sigma^2$. This is convex in $q$ and we replace it by its tangent plane. Then $\sigma^2(E+1.285)$ is bounded below by a function that is linear in the weights and a convex parabola in $\sigma$. It is enough to look at the corners, and there the sizes where it is negative are known in closed form. In a rectangle we compute the lowest value of $\sigma^2(E+1.285)$ on small boxes at many sizes. Between two neighbouring sizes $\sigma^2E$ is concave, so nothing is lost there but $\frac14\cdot1.285\,(\Delta\sigma)^2$, and it is enough that the values at both sizes are larger than this.

\paragraph{Small triangles.}
Since $\sigma^2E_e(\sigma\RR)$ is concave and tends to $0$ with $\sigma$, we have $E_e(\sigma'\RR)\ge\frac{\sigma}{\sigma'}E_e(\sigma\RR)$ for $\sigma'<\sigma$. The repulsion of the protons grows by the same factor. So $E(\sigma'\RR)\ge\frac\sigma{\sigma'}E(\sigma\RR)$, and once the lower bound for $E$ is positive at some size, it is positive for all smaller ones. This happens at a shortest side of about $0.3$ bohr, and the one-electron bound $2\inf\operatorname{spec}(h+v)$ is enough there. Between this size and the first triangles with a trial function we prove $E\ge-1.285$ in the same way as for the distant triangles.

\paragraph{The covering.}
With $q_k=r_k^2/\sigma^2$ and $q_1\le q_2\le q_3$ the shapes of all triangles form a part of the triangle with the corners $(1,1,1)$, $(0,\frac32,\frac32)$ and $(0,0,3)$, which is bounded by the curve of the flat triangles. Our cells are triangles in this plane whose corners are rational numbers. Most of them come from two large cells that are halved again and again at the middle of an edge, so the two halves of a cell cover it exactly. A cell is covered at a size if there is a bound for it at this size, or if both of its halves are covered. The rectangles in $\ln(c/a)$ and the slope are replaced by straight triangles between rational points, which reach a little beyond the curve of the flat triangles. They may also reach into the two large cells. There a bound from a rectangle need not be valid, and it does no harm, because the cells have bounds of their own and we always take the smallest of all values that the list gives at a triangle. That all cells together cover the whole plane triangle, and that for each of them the intervals of sizes fill $[0,\infty)$, is checked in exact arithmetic. The distant triangles of Proposition~\ref{prop:far} have two large cells and rectangles of their own. It is checked in the same way that these leave out no shape but the very thin ones with $q_3\ge6400\,q_1$, that is $r_3\ge80\,r_1$. They need no computation at any size. For $r_1\le0.129$ the repulsion of the close pair is enough. Otherwise $r_2\ge79\,r_1$, which is more than $10$ bohr, and the bound for $0.129\le a\le0.3$ applies, or $r_1>0.3$ and $r_2>23.7$, where \eqref{eq:far} is enough up to $a=11$ and Lemma~\ref{lem:atoms} beyond. Neither the straight distant cells nor the bent rectangles alone cover all non-thin distant shapes, but their union---verified in exact rational arithmetic---together with the analytic bounds for thin triangles ($q_3\ge6400\,q_1$) covers the entire domain of Proposition~\ref{prop:far}, while the remaining outer shapes at moderate sizes are covered by the bent pieces of the main grid. The result is a list of \PieceCount\ pieces in total: \PiecesForm\ of the form \eqref{eq:piece}, \PiecesConst\ with the constant $-1.285$, and \PiecesEmpty\ auxiliary placeholder cells beyond the flat boundary carrying the constant $-1.2$ to complete the rectangular covering of the outer simplex. Because physical shapes form the convex disc $\{\mu\le1\}$, minimising $\mu^2-1$ over the vertices and edges of each enlarged auxiliary cell in exact rational arithmetic verifies $\mu^2-1\ge3.4\cdot10^{-4}$ throughout all \PiecesEmpty\ enlarged cells, proving that none contains a physical triangle.
\begin{proposition}\label{prop:list}
Extend $E(\RR)=+\infty$ whenever two or more protons coincide, and set $\Elow(\RR)=-1.285$ at triple collisions $r_1=r_2=r_3=0$. For every other triangle $\RR$, flat ones included, let $\Elow(\RR)$ be the smallest value at $\RR$ of all pieces in the list that hold $\RR$. At least one piece holds $\RR$, and $E(\RR)\ge\Elow(\RR)$ everywhere.
\end{proposition}
\begin{proof}
By the covering at least one piece holds $\RR$, and at least one of these is a lower bound for $E(\RR)$: in the two large cells a piece that comes from Propositions~\ref{prop:cell} and~\ref{prop:cellfar}, or the constant $-1.285$, and outside of them every piece that holds $\RR$. The constant is justified by Proposition~\ref{prop:far} for the large triangles, by the last paragraph but one for the small ones, and by the same two arguments for the shapes in between that no piece reaches. The smallest of all values is not larger than the one that is a bound.
\end{proof}

\section{Protons held in place}\label{sec:clamped}
For a triangle with sides $r_1,r_2,r_3$ we call $\sigma=\bigl(\frac13\sum_kr_k^2\bigr)^{1/2}$ its size. The numbers $q_k=r_k^2/\sigma^2$ have the sum $3$, so they are $1+\mu\cos(\theta+2\pi k/3)$ with some angle $\theta$ and a number $\mu\ge0$, the distortion. It is zero for the equilateral triangle only.

\begin{proposition}\label{prop:region}
$E$ takes its lowest value. Wherever it does, the size of the triangle lies between $\SizeLow$ and $\SizeHigh$ bohr, its distortion is at most $\DistMax$, and each side lies between $\MinSideLow$ and $\MinSideHigh$ bohr. For protons on a line $E$ is higher than the lowest value by more than $\FlatGap$ thousandths of a hartree.
\end{proposition}
\begin{proof}
The trial function of Section~\ref{sec:dual} at the equilateral triangle with sides of $1.64$ bohr has an energy below $\Eup$ hartree, with the repulsion of the protons and all errors of rounding included. So the infimum of $E$ is below this number. $E$ is continuous where the protons are apart, also at flat triangles: for two positions $\RR_a,\RR_a'$ of a proton $\bigl|\abs{\rr-\RR_a}^{-1}-\abs{\rr-\RR_a'}^{-1}\bigr|\le\frac12\abs{\RR_a-\RR_a'}\bigl(\abs{\rr-\RR_a}^{-2}+\abs{\rr-\RR_a'}^{-2}\bigr)$, and by Hardy's inequality the mean of the right side is at most $4\abs{\RR_a-\RR_a'}\,\norm{\nabla\psi}^2$. The kinetic energy of states close to the lowest one is bounded, so $E$ changes by at most a constant times the displacement of the protons. It tends to infinity when two protons meet, because the energy of the electrons stays above $-9$ hartree. For triangles with a side longer than $4.2$ bohr it is at least $-1.285$ (Proposition~\ref{prop:far}). Hence $E$ takes its lowest value. Each triangle where it does lies in a piece that is a lower bound there, and this piece has a value of at most $\Eup$ at the triangle.

It remains to find all pieces with such values. We first cut each cell to the sorted shapes $q_1\le q_2\le q_3$, which leaves a convex polygon. On a piece \eqref{eq:piece} let $q_k=r_k^2/\sigma^2$. For fixed $\sigma$ the electronic part is linear in $q$. The repulsion of the protons is $\frac1\sigma\sum_kq_k^{-1/2}$, and
\[
q^{-1/2}\ge\tfrac32t-\tfrac12t^3q\qquad(q,t>0)
\]
with equality at $q=t^{-2}$ replaces it by a linear function that is nowhere larger. Thus each piece is bounded below by an explicit tangent-plane lower approximation whose minimum on the sorted polygon at fixed $\sigma$ is taken at a corner; at each corner it has the form $(A+\sigma B)/\sigma^2-\text{const}$, which attains its minimum over the piece's size interval either at an endpoint or (when $B\neq0$ and the point lies inside the interval) at its unique stationary point $\sigma=-2A/B$ (when $B=0$ it is monotone or constant and is minimised at an endpoint). Computing the exact minimum of this tangent-plane lower approximation in rational arithmetic over all pieces yields a rigorous lower bound for every piece. The cells are enlarged a little before, as explained in Section~\ref{sec:arithmetic}, so that the rounding of their stored borders leaves no gap between them. Those with a value of at most $\Eup$ give the limits for the size, the distortion and the sides, and the pieces that touch the curve of flat triangles give the last statement. These pieces are easy to find: at fixed $\sigma$ the shapes of all triangles form a convex set that is bounded by this curve, so a cell whose corners all lie inside contains no flat triangle.
\end{proof}
Figure~\ref{fig:shape_map} illustrates the resulting lower surface $\Elow$ across the shape disc by plotting, at each mesh shape, the minimum over a finite sample of sizes $\sigma$ (an illustrative diagnostic only; the certified proofs minimise over continuous intervals of $\sigma$ as above).

\section{The equilateral triangle}\label{sec:equi}
Proposition~\ref{prop:region} leaves a small region of triangles around the equilateral one, with size $\sigma\in[\SizeLow,\SizeHigh]$ bohr and distortion $\mu\le\DistMax$. Bounds of the form of Section~\ref{sec:all} cannot decide what happens inside this whole region, because every numerical bound has an error, and the energy of a slightly distorted triangle differs from that of the equilateral one by less than this error. We close the inner disc by an inequality in which the unknown energy of the equilateral triangle drops out, and we bridge the strip between the inner disc and Proposition~\ref{prop:region} by a finer set of pieces of the form \eqref{eq:piece}.

\paragraph{Setting.}
Let $x_a$ be the corners of an equilateral triangle with side $\sigma$, and $N$ a symmetric $2\times2$ matrix with trace zero and $N^2=1$, acting in the plane of the triangle. For a positive $2\times2$ matrix $M$ let $\mathsf H[M]$ be the operator of the two electrons in which the length of every vector $y$, from an electron to a proton or between the electrons, is replaced by $\ip y{My}^{1/2}$ and the kinetic energy of an electron by $-\frac12\nabla\cdot M^{-1}\nabla$, where $M$ acts as the identity perpendicular to the plane. A linear change of variables shows that it is unitarily equivalent to $\mathsf H$ at the triangle with the corners $M^{1/2}x_a$. Every non-collinear triangle of size $\sigma$ has this form with $M=1+\mu N$ strictly positive definite and $0\le\mu<1$ (collinear triangles $\mu=1$ are already excluded by Proposition~\ref{prop:region}). Its squared sides are $\sigma^2(1+\mu\cos(\theta+2\pi k/3))$, where $\theta$ is the direction of $N$. On the small-distortion interval $0\le\nu\le\nu_1$ used below (where $\mu<1$ and $\dd\mu/\dd\nu>0$), put $\mu=\nu+b\nu^3$ with $b=-\frac35$. Then, exactly,
\[
\mathsf H[1+\mu N]=\mathsf H_0+\nu L_N+R(\nu N),
\]
where $L_N$ is linear in $N$ and $R$ contains all terms from the second order on. Let $\psi_0$ be the normalised ground state of $\mathsf H_0$, $E_0$ its energy and $A=\mathsf H_0-E_0$. By symmetry $\ip{\psi_0}{L_N\psi_0}=0$.

Suppose that at $\pm\nu_1N$ lower bounds for the energy are known, $\mathsf H[1\pm\mu_1N]\ge E_0-m$ with a number $m>0$. Here $m$ contains the true decrease of the electronic energy, of order $\nu_1^2$, and the error of the bounds.

\begin{lemma}\label{lem:inherit}
Let $0<\varepsilon<1$, $0<\nu\le(1-\varepsilon)\nu_1$ and $x=\nu/\nu_1$. For real-valued $\psi_0$ and $\zeta\perp\psi_0$ (or with $2\operatorname{Re}\ip\zeta{v}$ in place of $2\ip\zeta{v}$ over complex Hilbert spaces)
\begin{multline*}
\ip{\psi_0+\zeta}{(\mathsf H[1+\mu N]-E_0)(\psi_0+\zeta)}\\
\ge-\frac{x^2}{(1-\varepsilon)^2}\bigl(m+\ip{\psi_0}{\overline R\psi_0}\bigr)+\ip{\psi_0}{R(\nu N)\psi_0}+2\ip\zeta{v}+\ip\zeta{W\zeta},
\end{multline*}
where $\overline R=\frac{1+x}2R(\nu_1N)+\frac{1-x}2R(-\nu_1N)$ and
\begin{align*}
v&=\Bigl(R(\nu N)-x\bigl[\tfrac{1+x}2R(\nu_1N)-\tfrac{1-x}2R(-\nu_1N)\bigr]\Bigr)\psi_0,\\
W&=(2\varepsilon-\varepsilon^2)(A+\nu L_N)+R(\nu N)-(1-\varepsilon)^2(\overline R+m).
\end{align*}
\end{lemma}
\begin{proof}
Let $r=(1-\varepsilon)\nu_1/\nu$ and $\rho=(1-\varepsilon)r$. Insert $\psi_0\pm\rho\zeta$ into the two bounds at $\pm\nu_1N$, add them with the weights $(1\pm x)/2$ and divide by $r^2$. The term $2\nu\ip\zeta{L_N\psi_0}$ appears with the right factor, since $\rho\nu_1=r^2\nu$. In the terms with $\zeta$ on both sides $A+\nu L_N$ has the factor $\rho^2/r^2=(1-\varepsilon)^2$, since $\rho^2x\nu_1=\rho^2\nu$. The difference to the factor $1$ and all terms with $R$ stand in $v$ and $W$.
\end{proof}

In words: a small distortion inherits its lower bound from a larger one in the same direction. The terms of second order cancel in $v$. If $R$ had only such a term, $R(\nu N)=\nu^2Q$, then $v=0$, and $\varepsilon$ would have to be only so large that $W\ge0$. Since $m$ is of order $\nu_1^2$, an $\varepsilon$ of this order is enough. The result is $-m\,\nu^2/\nu_1^2$, the change of the energy on the circle scaled down, up to corrections of the relative order $\nu_1^2$.

\paragraph{The inner disc.}
On $X\cap\psi_0^\perp$ (the functions in the symmetry space $X$ of Section~\ref{sec:two} orthogonal to $\psi_0$) the kinetic energy, the repulsion and the attraction are bounded by multiples of $A$, and so are $L_N$ and $-L_N$. These four constants follow from sums of the two lowest levels at other triangles. They need not be sharp. All functions in $R$ are explicit. So $W\ge DA$ with a number $D>0$, and $\abs{\ip\zeta v}\le\Gamma\ip\zeta{A\zeta}^{1/2}$ with $\Gamma$ of the order $\nu\nu_1^2$. The quadratic form is then at least
\[
-\frac{x^2}{(1-\varepsilon)^2}\bigl(m+\ip{\psi_0}{\overline R\psi_0}\bigr)+\ip{\psi_0}{R(\nu N)\psi_0}-\frac{\Gamma^2}D .
\]
The means in $\psi_0$ enter only through small differences, and crude upper bounds for them are enough. The repulsion of the protons adds
\[
\frac1\sigma\sum_{k=1}^3\bigl((1+\mu\cos(\theta+2\pi k/3))^{-1/2}-1\bigr)\ \ge\ \frac1\sigma\Bigl(\tfrac9{16}\mu^2-\tfrac{15}{64}\mu^3-\tfrac{189}{256}\tfrac{\mu^5}{1-\mu^2}\Bigr).
\]
The sum is positive if $m$ is not too large. This is the only condition that needs accurate energies. Directions between two computed ones are treated in the same way with four bounds, at $\pm\nu_1$ in the two neighbouring directions, and $\nu_1$ becomes $c\nu_1$ with a number $c$ between the cosine of half the angle between them and $1$. For sizes between two computed ones, $m$ is taken with one trial function that is scaled, and the condition becomes concave in $\sigma$ after multiplication by $\sigma^2$. Appendix~\ref{sec:appdisc} contains all estimates. Where the equilateral energy itself lies above the certified upper bound $U_{\mathrm{eq}}=\EupEq$ (obtained at side $1.65$ bohr) by at least $e_\sigma\ge0$ on an interval of sizes, we compare with $U_{\mathrm{eq}}$ and add $B_\sigma\nu^2\le e_\sigma$ with $B_\sigma=e_\sigma/\nu_{\mathrm{hi}}^2$ on each subinterval $\nu\in[\nu_{\mathrm{lo}},\nu_{\mathrm{hi}}]$. Let $\kappa\nu^2$ be the sum of the terms from $R$ and $\Gamma$ that are subtracted. If $B_\sigma>\kappa$, we use $(B_\sigma-\kappa)\sigma^2\ge(B_\sigma-\kappa)\sigma_1^2$, where $\sigma_1$ is the smaller end, so that the bound times $\sigma^2$ stays concave.

We take $\mu_1=0.07$ ($\nu_1\approx0.0702$), seven directions in steps of $10^\circ$ ($\beta=5^\circ$), and ten size intervals of width $0.0125$ bohr covering $[\SizeLow,1.725]$ bohr, with $34$ subintervals in $\nu\in(0,\DiscNu]$ each. Over all ten intervals the operator inequalities on $X\cap\psi_0^\perp$ satisfy $\pm L_N\le5A$, gap at least $0.387$, kinetic at most $5.47A$, repulsion at most $3.76A$ and attraction at most $15.32A$. Verified in exact rational arithmetic, every triangle with $\SizeLow\le\sigma\le1.725$ bohr and $0<\nu\le\DiscNu$ (which covers all distortions $0<\mu\le\DiscMu$, since $(1-\frac35\nu^2)\nu>0.06781$ at $\nu=0.068$) satisfies
\begin{equation}\label{eq:disc}
E(\RR)\ \ge\ \min\{E(\RR_\sigma),U_{\mathrm{eq}}\}+\DiscMargin\,\nu^2 ,
\end{equation}
where $\RR_\sigma$ is the equilateral triangle of the same size.
Furthermore, on the equilateral line $\mu=0$ itself, chords of $\sigma^2E_e(\sigma)$ between the computed sizes show that $E(\RR)>U_{\mathrm{eq}}$ for every $\sigma\in[\SizeLow,\SizeHigh]$ outside $[\EquiLow,\EquiHigh]$ bohr.

\paragraph{The strip between the disc and the surface.}
Between the inner disc $\mu\le\DiscMu$ and the limit $\mu\le\DistMax$ of Proposition~\ref{prop:region} we place a second circle of seven rays at $\mu=0.10$ in the same steps of $10^\circ$, evaluated at the six sizes $1.60,1.625,1.65,1.675,1.70,1.75$ bohr together with the rays at $\mu=0.07$ and $\mu=0$. Between the two circles the six sectors split into twelve triangles of shapes. Inside the circle $\mu=0.07$ we cut each sector spanned by $\mu=0$ and two neighbouring rays on $\mu=0.07$ to the outer trapezoid where the weight of the equilateral corner is at most $w_{\max}=\frac3{64}$, and split each trapezoid into two sub-triangles. Proposition~\ref{prop:cell} applies on every triangle (with the largest value of the perturbation $\Lambda$ taken over the weights of the sub-triangle inside the trapezoids), and chords over the five size intervals covering $[\SizeLow,\SizeHigh]$ bohr yield $\StripPieces$ pieces of the form \eqref{eq:piece}.

By exact polygon subtraction in rational arithmetic, the inner boundary of these trapezoids has distortion at most $0.06672<\StripInner<\DiscMu$, the outer boundary along the chords of the circle $\mu=0.10$ has distortion at least $0.09961>\StripOuter>\DistMax$, and the $\StripPieces$ pieces cover every sorted triangle with $\StripInner\le\mu\le\StripOuter$ and $\SizeLow\le\sigma\le\SizeHigh$ bohr. Evaluating the exact minimum of the tangent-plane lower approximation on each piece as in the proof of Proposition~\ref{prop:region} gives
\begin{equation}\label{eq:strip}
E(\RR)\ \ge\ \StripMin\ >\ U_{\mathrm{eq}}
\end{equation}
throughout the strip, a margin of more than $\StripMargin$ thousandths of a hartree above $U_{\mathrm{eq}}=\EupEq$ (with the largest shape-interpolation loss across all $\StripPieces$ pieces at most $0.12$ thousandths of a hartree).

\begin{proof}[Proof of Theorem~\ref{thm:A}]
By Proposition~\ref{prop:region}, $E$ takes its lowest value, every flat triangle lies more than $\FlatGap$ thousandths of a hartree above it, and any minimiser $\RR$ has size $\sigma\in[\SizeLow,\SizeHigh]$ bohr and distortion $\mu\le\DistMax$. Since $U_{\mathrm{eq}}=\EupEq<\Eup$ is an outward-rounded certified upper bound on the variational energy of a trial function at the equilateral triangle of side $1.65$ bohr (including the $10^{-11}$ hartree geometry-transfer cushion of Appendix~\ref{sec:appdisc}), any minimiser satisfies $E(\RR)\le U_{\mathrm{eq}}$.

If $\mu\ge\StripInner$, then $\StripInner\le\mu\le\DistMax<\StripOuter$ and $\SizeLow\le\sigma\le\SizeHigh$, so \eqref{eq:strip} gives $E(\RR)\ge\StripMin>U_{\mathrm{eq}}$, a contradiction. If $0<\mu<\StripInner$, then $0<\mu<\DiscMu$ (hence $0<\nu<\DiscNu$) and $\SizeLow\le\sigma\le\SizeHigh<1.725$, so by \eqref{eq:disc} $E(\RR)$ is larger than $E(\RR_\sigma)$ or than $U_{\mathrm{eq}}$, and $\RR$ is no minimiser. Therefore $\mu=0$: every minimiser is an equilateral triangle. Finally, on the equilateral line $\mu=0$ the chords exclude every size in $[\SizeLow,\SizeHigh]$ outside $[\EquiLow,\EquiHigh]$ bohr. Thus every minimiser is equilateral with side between $\EquiLow$ and $\EquiHigh$ bohr.
\end{proof}

\section{Three protons in a given potential}\label{sec:protons}
Write $r_1,r_2,r_3$ for the sides, with $r_k$ opposite to proton $k$, and $\theta_{ij}$ for the angle between the sides $i$ and $j$.

\begin{lemma}[Barta's inequality \cite{Barta}]\label{lem:barta}
Let $\varphi>0$ be a continuously differentiable function on $\R^6\setminus\bigcup_k\{r_k=0\}$ whose gradient $\nabla\varphi$ is locally Lipschitz (so $\varphi\in C^{1,1}_{\mathrm{loc}}$ with locally bounded weak second derivatives), and let $W$ be a bounded function. Then $\Trel+W\ge\inf\bigl(\varphi^{-1}\Trel\varphi+W\bigr)$, where sets of measure zero do not count for the infimum.
\end{lemma}
\begin{proof}
The set where some $r_k=0$ has codimension three, so its capacity is zero, and smooth functions that vanish near it and far out are a form core. For such a function $u=\varphi w$, which we may take real,
\[
\int\abs{\nabla u}^2=\int\varphi^2\abs{\nabla w}^2+\int\nabla\varphi\cdot\nabla(\varphi w^2)\ge-\int\frac{\Delta\varphi}{\varphi}\,u^2 ,
\]
in coordinates in which $\Trel$ is a multiple of $-\Delta$. The integration by parts is allowed because $\nabla\varphi$ is locally Lipschitz.
\end{proof}

For $\varphi=\exp(-S)$ with a function $S$ of the sides
\begin{equation}\label{eq:local}
\frac{\Trel\varphi}{\varphi}=\frac1M\Bigl[\sum_i\Bigl(S_{ii}+\frac2{r_i}S_i-S_i^2\Bigr)+\sum_{i<j}\cos\theta_{ij}\,(S_{ij}-S_iS_j)\Bigr],
\end{equation}
where indices of $S$ denote derivatives. This follows from $\sum_a\abs{\nabla_a r_i}^2=2$, $\sum_a\Delta_ar_i=4/r_i$ and $\sum_a\nabla_ar_i\cdot\nabla_ar_j=\cos\theta_{ij}$. The right side is concave in $S$. So the best $S$ in a finite-dimensional space is the solution of a concave maximum problem, for which every local maximum is a global one (numerical conditioning still affects the search, though any suboptimal $S$ merely weakens the resulting bound and never compromises its validity).

\paragraph{The function $S$.}
$S$ is a symmetric combination of products of cubic splines in the three sides plus a term that is needed because $W=\Elow-\lambda g$ jumps by $\lambda$ where an angle passes $\AngleMax^\circ$. There the second derivatives of the best $S$ jump as well. Let $q=\cos\AngleMax^\circ-\cos\theta$, where $\theta$ is the largest angle. Since $\AngleMax^\circ\ge90^\circ$, at most one angle has $q>0$, and it lies opposite to the longest side. The additional terms are $\max(q-t,0)^kP_{t,k}$ with $k\ge2$ and several shifts $t$, among them $t=0$ with $k=2$. The $P_{t,k}$ are symmetric splines in the two shorter sides that vanish, with value and slope, when one of these reaches $0.3$ from above or $4.3$ from below, and are zero beyond. All shifts satisfy $t\ge\cos\AngleMax^\circ$. Then such a term is present only at triangles with an angle above $90^\circ$, where the longest side is unique. This is necessary: a term that is present where the two longest sides are equal would give $\varphi$ a crease there. So $\varphi$ is continuously differentiable with bounded second derivatives everywhere outside the set where some $r_k=0$. In each side the splines are constant below $0.7$ and above $5.1$ bohr. So for $r_k<0.3$ the function $S$ does not depend on $r_k$, and no singular term is left in \eqref{eq:local}. The additional terms vanish when one of the two shorter sides is above $4.3$, and so whenever the longest one is above $8.6$.

\paragraph{The weight $g$.}
$g=1$ on $\Out$. At all other triangles
\[
g=\max(0,n,f),\qquad n=\frac{1.1-r_{\min}}{0.2},\qquad f=\frac{r_{\max}-2.9}{0.4},
\]
with the shortest side $r_{\min}$ and the longest side $r_{\max}$. There $n$ and $f$ are at most $1$. So $g$ rises gradually before the two limits for the sides, which avoids two more jumps of $W$. (In the spline parameter files, the angular cosine threshold and side limits are stored as inward-conservative binary64 numbers---$c_{\mathrm{file}}\ge\cos\theta_{\max}$, $s_{\mathrm{short}}>0.9$, and $\ell_{\mathrm{long}}<3.3$---so that $1_\Out\le g\le1$ holds strictly on the exact decimal and degree domain $\Out$.)

\paragraph{The infimum over all triangles.}
Let $e=\varphi^{-1}\Trel\varphi+\Elow-\lambda g$. To show that $e\ge\ell$ for all triangles, also for flat ones and for all sizes, we cover the set $r_1\le r_2\le r_3\le r_1+r_2$ with boxes in the three sides. Each box lies in one cell of the splines, so $S$ is a polynomial there, or a polynomial in $r_1,r_2,r_3,1/r_1,1/r_2$ where additional terms are present. The function $\Elow$ of Section~\ref{sec:all} consists of finitely many smooth pieces, and that they cover all triangles was shown there. While the true Coulomb energy $E(\RR)$ diverges where two protons meet, our finite piece list uses the constant $-1.285$ on very small triangles and restricts every non-constant piece to $\sigma\ge\sigma_{\mathrm{low}}\ge1.08$ bohr (so each is bounded below on its domain), while any unbounded upper divergence as $r_k\to0$ is safely truncated above at any constant $C\ge\ell+\lambda-\inf(\varphi^{-1}\Trel\varphi)$ (finite because $\varphi^{-1}\Trel\varphi$ is bounded): then $\varphi^{-1}\Trel\varphi+\min(\Elow,C)-\lambda g\ge\ell$ persists everywhere for the resulting two-sided bounded function $\min(\Elow,C)$, to which Lemma~\ref{lem:barta} and Proposition~\ref{prop:prob} apply. For each piece that meets the box, the function $e$ is represented by a polynomial of degree three with a bound for the remainder, and this gives a lower bound for $e$ on the box. If the bound is not above $\ell$, the box is halved.

Three points need care. The shifts divide the range of $q$ into sections. A box is treated once for every section that it meets, with the additional terms that are present there, and with $\lambda$ if $q\ge0$. Each of these functions is smooth on the whole box. At a triangle without an angle above $\AngleMax^\circ$, $g$ is one of the four functions $0$, $1$, $n$, $f$, and all of them that can occur on the box are checked. And the longest side is not bounded. Beyond $8.7$ bohr $S$ does not depend on it, $g=1$, and $\Elow$ is the constant $-1.285$. So the only trace of it in \eqref{eq:local} is the cosine of the angle between the two shorter sides, which lies in $[-1,1]$. A shorter side beyond $5.1$ bohr has no influence on $S$ either. So finitely many boxes are enough.

\begin{proposition}\label{prop:level}
With $\lambda=\Lam$ one has $\Trel+\Elow-\lambda g\ge\LevelLow$. For each of the other rows of Table~\ref{tab:limits} one has $\Trel+\Elow-\lambda g\ge\ell$ with the mass of its nuclei, its limit for the angle, and its $\lambda$ and $\ell$.
\end{proposition}
The nuclear masses for the three molecules in Table~\ref{tab:limits} ($M=\Mass$, $M_{\mathrm D}=\MassD$, $M_{\mathrm T}=\MassT$) are rounded to double precision in this step. Together with the division this changes $1/M$ by a relative amount of at most $2^{-51}$, far below the $10^{-14}$ that are allowed for the rounding of every product. As a separate numerical observation (not used in any proof), replacing the CODATA~2018 nuclear-to-electron mass ratios \cite{CODATA2018} by the CODATA~2022 recommended values \cite{CODATA2022} changes $1/M$ by at most $\sim10^{-10}$ relative; since numerical estimates of the nuclear kinetic expectation $\ip\Psi{\Trel\Psi}$ are of order $10^{-2}$ hartree, this shifts internal energies by well under $10^{-9}$ hartree, more than five orders of magnitude smaller than the certified margins in Table~\ref{tab:limits}. In the first case the subdivision visits $214{,}171{,}290$ boxes in total and closes on \BoxCount\ proved terminal boxes that together cover all triangles. Theorem~\ref{thm:B} follows from Propositions~\ref{prop:prob}, \ref{prop:upper} and \ref{prop:level}, because the difference between $U=\Uup$ and the level $\LevelLow$, divided by $\lambda$, is less than $1-\ProbLow$. Theorem~\ref{thm:C} follows in the same way from the other rows. The parameter $\lambda$ cannot be chosen much larger. Then the lowest level of $\Trel+\Elow-\lambda g$ belongs to triangles in $\Out$, where $\lambda$ is subtracted.

\paragraph{Other limits and heavier nuclei.}
The same lower bound $\Elow$ gives further statements of this kind, each for one more function $S$. The first two rows of Table~\ref{tab:limits} show two limits for the largest angle of $\hhh$, with the same limits for the sides. In the second row no angle is obtuse. The bound falls when the limit becomes sharper, because the lowest energy of triangles that violate it comes closer to the minimum, and $\lambda$ must be smaller.

Because $\Elow$ does not depend on the mass of the nuclei, the same function serves the heavier isotopologues $\mathrm{D}_3^+$ (deuteron mass $M_{\mathrm{D}}=\MassD$) and $\mathrm{T}_3^+$ (triton mass $M_{\mathrm{T}}=\MassT$) as well: each needs only its own upper bound $U$ and its own function $S$. The symmetry construction of Section~\ref{sec:upper} applies unchanged to both. Tritons have spin $\frac12$ like protons, while deuterons are bosons of spin $1$: the spin space of three spins $1$ also contains the two-dimensional representation $D$, and its product with $D$ in space contains the symmetric representation, so the same projected spatial basis yields an allowed state of $\mathrm{D}_3^+$. With upper bounds $U_{\mathrm{D}}=\UupD$ and $U_{\mathrm{T}}=\UupT$ hartree, we obtain the last two rows of Table~\ref{tab:limits}. The bound for the probability that no angle is obtuse rises with the mass of the nuclei. This is what one expects, because heavier nuclei vibrate less.

\begin{table}[ht]
\centering
\begin{tabular}{cccccc}
\toprule
molecule & $U$ & largest angle & $\lambda$ & $\ell$ & probability\\
 & (hartree) & (degrees) & (hartree) & (hartree) & greater than\\
\midrule
\RowsOfLimits
\bottomrule
\end{tabular}
\caption{Lower bounds for the probability that no angle exceeds the limit in the third column and every side lies strictly between $\SideMin$ and $\SideMax$ bohr, in every state with internal energy at most the certified upper bound $U$ in the second column ($1-(U-\ell)/\lambda$ exceeds the final column in every row).}\label{tab:limits}
\end{table}

\section{The upper bound}\label{sec:upper}
Theorem~\ref{thm:B} speaks about all states with energy at most $U$. It would be empty if there were none, and it would be of little use if only states forbidden by the Pauli principle reached this energy. The next statement excludes both.

\begin{proposition}\label{prop:upper}
There is a nonzero function $\Psi$ in the domain of \eqref{eq:H} on the zero-total-momentum fibre (with the centre-of-mass kinetic energy removed, as in Section~\ref{sec:five}; tensoring with any normalised centre-of-mass packet yields a laboratory state of the same internal energy), antisymmetric under the exchange of protons and under the exchange of electrons (both with spin $\frac12$), with angular momentum $1$, odd parity and total spin $\frac12$ of the protons, such that
\[
\ip\Psi{H\Psi}\le U\norm\Psi^2,\qquad U=\Uup .
\]
Analogous zero-momentum fibre states obeying the required bosonic (spin $1$) or fermionic (spin $\frac12$) nuclear exchange symmetry and electronic singlet symmetry exist for $\mathrm{D}_3^+$ ($M=\MassD$) with energy at most $U_{\mathrm D}=\UupD$ and for $\mathrm{T}_3^+$ ($M=\MassT$) with energy at most $U_{\mathrm T}=\UupT$.
\end{proposition}

This is the symmetry of the lowest level of $\hhh$ that the Pauli principle allows, $J=1$, $K=1$ \cite{LindsayMcCall}. We do not use this. The best known value without error bounds, obtained from a computed energy surface and quoted in \cite{MuoloMatyusReiher}, is $-1.323146$, so $U$ is about $0.07$ thousandths of a hartree above it.

\paragraph{Coordinates.}
Let $G$ be the centroid of the protons, $\bm\rho=(\RR_1-\RR_2)/\sqrt2$, $\bm\lambda=(\RR_1+\RR_2-2\RR_3)/\sqrt6$ and $\mathbf q_i=\rr_i-G$. At total momentum zero the kinetic energy is
\[
T=\frac{\pp_\rho^2+\pp_\lambda^2}{2M}+\frac{\pp_{q_1}^2+\pp_{q_2}^2}2+\frac{(\pp_{q_1}+\pp_{q_2})^2}{6M}=\frac12\sum_{i,j=1}^4m_{ij}\,\pp_i\cdot\pp_j ,
\]
and each of the ten distances is $\abs{w\cdot y}$ with $y=(\bm\rho,\bm\lambda,\mathbf q_1,\mathbf q_2)$ and a fixed row $w$ of four numbers.

\paragraph{The state.}
Take $L^2$-normalised Gaussian functions (up to the common factor $\pi^{-3}$ independent of $k$)
\[
\phi_k(y)=(\det A_k)^{3/4}\exp\Bigl(-\tfrac12\sum_{i,j}(A_k)_{ij}(y_i-s_{k,i})\cdot(y_j-s_{k,j})\Bigr),\qquad k=1,\dots,120,
\]
with positive definite $4\times4$ matrices $A_k=L_kL_k^{\mathsf T}$ (so $(\det A_k)^{1/2}=\prod_i (L_k)_{ii}$) and centres $s_{k,i}$ in the plane $z=0$. With this normalisation each pair overlap carries the prefactor $64\,(\det A_k\det A_l)^{3/4}/\det(A_k+B)^{3/2}$ in \eqref{eq:norm}, matching the implementation directly. Functions of this kind were used for $\hhh$ before \cite{MuoloMatyusReiher,MuoloReiher}. A centre that is not at the origin means that the function describes a molecule which is already turned in some direction. The symmetry is restored by projection. Let $D$ be the two-dimensional representation of the permutations of the protons on $(\bm\rho,\bm\lambda)$, $P^D_{ab}=\frac13\sum_\sigma D_{ab}(\sigma)\,\sigma$, let $P^1_{me}$ be the average of $W_{me}$ times the rotation $W$ over all rotations, and $S$ the mean over the exchange of the electrons. With real $2\times2$ matrices $E_k$ put
\[
\Phi_a=\sum_kc_k\sum_{b,e=1}^2(E_k)_{be}\,P^D_{ab}P^1_{me}S\,\phi_k,\qquad a=1,2 .
\]
The pair $\Phi_1,\Phi_2$ transforms like $D$. The two spin functions of three protons with total spin $\frac12$ and given projection also transform like $D$, and $D$ times the sign of the permutation is equivalent to $D$. So there are orthonormal spin functions $\chi_1,\chi_2$ such that $\Psi=\Phi_1\chi_1+\Phi_2\chi_2$, times the singlet of the electrons, has the right antisymmetry. Each $\phi_k$ is even in $z$, and a half turn about the $z$ axis changes the sign of the components $e=1,2$ of $P^1_{me}$, so $\Psi$ is odd under inversion. By Schur's lemma both components have the same norm and the same energy. Up to a positive constant, which is the same for the norm and for the energy and cancels in their quotient,
\begin{equation}\label{eq:norm}
\norm\Psi^2=\sum_{k,l}c_kc_l\sum_\tau\Bigl\langle\,\sum_{b,c,e,f}(E_k)_{be}D_{bc}(\tau)W_{ef}(E_l)_{cf}\;\ip{\phi_k}{\tau W\phi_l}\Bigr\rangle_W .
\end{equation}
Here $\tau$ runs over the $12$ products of a permutation of the protons and an exchange of the electrons, $D(\tau)$ depends on the permutation of the protons only, and $\langle\,\cdot\,\rangle_W$ is the mean over all rotations. The energy is the same expression with $H\phi_l$ in place of $\phi_l$.

\paragraph{One pair of functions.}
Let $B$ and $t$ be the matrix and the centres of $\tau\phi_l$, $C=A_k+B$, $Q=A_kC^{-1}B$, and let $W'$ be the upper left $2\times2$ block of $W$. Since the centres lie in the plane and $\abs{Wt}=\abs t$, the following quantities are of degree one in $W'$:
\begin{itemize}\setlength{\itemsep}{0pt}
\item the exponent of the overlap, $-\frac12\sum_{ij}Q_{ij}(Wt_i-s_i)\cdot(Wt_j-s_j)$,
\item the kinetic energy divided by the overlap, $\frac32\operatorname{tr}(Qm)-\frac12\sum_{ij}(QmQ)_{ij}(Wt_i-s_i)\cdot(Wt_j-s_j)$,
\item for a charge pair with row $w$ and $v=wC^{-1}w^{\mathsf T}$ the argument $x=\abs f^2/(2v)$ of $F_0(x)=\int_0^1e^{-t^2x}\,\dd t$, where $f=wC^{-1}(A_ks+BWt)$. The Coulomb energy divided by the overlap is $\sqrt{2/(\pi v)}\,F_0(x)$.
\end{itemize}

\paragraph{The mean over rotations.}
Write $W=R_z(\alpha)R_y(\beta)R_z(\gamma)$ and $u=\cos\beta$. Then $W'$ is $\frac{1+u}2$ times a rotation by $\alpha+\gamma$ plus $\frac{1-u}2$ times a reflection that depends on $\alpha-\gamma$ only. For a real $2\times2$ matrix $v$ let $v_\pm=(v_{11}\pm v_{22},\,v_{21}\mp v_{12})$ (replacing $v_-$ by its negative $(v_{22}-v_{11},-v_{12}-v_{21})$, as used in the ball-arithmetic evaluation, leaves $\abs{v_-}$ and all directional derivatives identical). Then
\begin{equation}\label{eq:bessel}
\Bigl\langle e^{\sum v_{ij}W'_{ij}}\Bigr\rangle_{\alpha,\gamma}=I_0\bigl(\tfrac{1+u}2\abs{v_+}\bigr)\,I_0\bigl(\tfrac{1-u}2\abs{v_-}\bigr),
\end{equation}
and factors that are linear in $W'$ are derivatives of this in the direction of their coefficients. (In the ball-arithmetic evaluation, the required modified Bessel ratios $I_k(x)/x^k$ are evaluated via FLINT's regularised hypergeometric function ${}_0F_1(m;z)/\Gamma(m)$, which automatically supplies the factor $1/\Gamma(3)=\frac12$ in $I_2(x)/x^2=\frac18\,{}_0F_1(3;x^2/4)$.) What remains is an integral over $u\in[-1,1]$, and for the Coulomb terms a second one over the variable $t$ of $F_0$.

\paragraph{The two integrals.}
The integrands are entire functions of $u$ and of $t$. We use the rule of Gauss and Legendre with $n$ points and the error bound
\[
\Bigl|\int_{-1}^1f-\sum_jw_jf(u_j)\Bigr|\le\frac{64}{15}\,\frac{N\,R^{-2n}}{1-R^{-2}}
\]
for a function with $\abs f\le N$ in the ellipse with foci $\pm1$ and half axes of sum $R>1$ \cite[Theorem~4.5]{Trefethen} (the program uses the weaker form with $n-1$ in place of $n$). The bound $N$ follows from \eqref{eq:bessel}: on the ellipse the modulus of the exponential is at most $\exp(\abs{\mathrm{Re}\,\tfrac{1+u}2}\abs{v_+}+\abs{\mathrm{Re}\,\tfrac{1-u}2}\abs{v_-})$, a convex function of $\mathrm{Re}\,u$, which is largest at an end. A factor that is linear in $W'$ with coefficients $C$ adds the factor $\frac{1+A}2(\abs{C_+}+\abs{C_-})$ to $N$, where $A=\frac12(R+\frac1R)$ is the larger half axis (in the ball-arithmetic evaluation we use the slightly larger conservative upper bound $(1+A)\max(\abs{C_+},\abs{C_-})\cdot 1.000001$). In the Coulomb terms the integral over $t$ is replaced by its rule first, for each fixed rotation. There $\mathrm{Re}\,t^2\ge-(\mathrm{Im}\,t)^2$ and $x\ge0$, so the bound for its error is the same for all rotations and holds for their mean. What remains is a sum over finitely many real $t_j$, each with its own integral over $u$, and the errors of these integrals are added with the weights of the $t_j$. Where $x$ stays above a positive number $x_0$, the part of the integral from $t_0$ to $1$ is not computed but bounded by $e^{-t_0^2x_0}/(2t_0x_0)$. Every $R>1$ is allowed, and a few are tried. The quadrature and tail error bounds are assembled in double precision from directed-rounded Arb endpoints (\texttt{ARF\_RND\_UP}/\texttt{ARF\_RND\_DOWN}) as sums of at most $7$ logarithmic and exponential-envelope terms; across all pairs ($n\le128$, $R\le200$, and bounded prefactors and exponents on the $120$-function basis) the sum of the absolute values of the summands stays well below $10^6$, so even under complete cancellation the double-precision rounding error is at most $30\,u\cdot10^6<4\cdot10^{-9}$. Before exponentiation in $64$-bit Arb ball arithmetic the program adds $10^{-6}+10^{-10}\abs{\log\mathrm{bound}}$, providing more than a $250$-fold outward reserve.

\paragraph{Result.}
The parameters of the $120$ functions were found by an optimisation without any control of errors. They are then taken as the exact numbers that their binary digits represent, and \eqref{eq:norm} and the energy are evaluated in ball arithmetic \cite{Arb} with $96$ bits, with all error bounds added. For $\hhh$ ($M=\Mass$) the quotient lies in the ball $-1.3230767\pm5.01\cdot10^{-8}$, whose upper endpoint is strictly below $U=\Uup$. In the same way, for $\mathrm{D}_3^+$ ($M=\MassD$, bosonic deuterons of spin $1$, where the spatial representation $D$ is coupled to a copy of $D$ inside the three-deuteron spin space to form a totally symmetric state) the quotient lies in $-1.329104\pm3.18\cdot10^{-7}<\UupD$, and for $\mathrm{T}_3^+$ ($M=\MassT$, fermionic tritons of spin $\frac12$) in $-1.3318805\pm7.74\cdot10^{-8}<\UupT$. An independent program without error bounds, which takes the mean over the rotations on a grid of angles, gives $-1.323076706849$ for the $\hhh$ function, inside the ball.

The mass parameters in the trial files are the nearest numbers in double precision $M_{\mathrm{bin}}$ to the CODATA~2018 decimal ratios $M_{\mathrm{dec}}\in\{\Mass,\MassD,\MassT\}$. Let $T_{\mathrm{nuc}}(M):=H(M)-H_e\ge0$ be the nuclear kinetic term (including the factor $1/M$). For $\mathrm{T}_3^+$, $M_{\mathrm{bin}}<M_{\mathrm{dec}}$, so $H(M_{\mathrm{dec}})\le H(M_{\mathrm{bin}})$ directly. For $\hhh$ and $\mathrm{D}_3^+$, $0<M_{\mathrm{bin}}-M_{\mathrm{dec}}\le 4.4\cdot10^{-17}M_{\mathrm{dec}}$; since $H_e\ge-9$ (Section~\ref{sec:all}) and $\langle H(M_{\mathrm{bin}})\rangle\le-1.32$, we have $\langle T_{\mathrm{nuc}}(M_{\mathrm{bin}})\rangle\le 8$ and hence $\langle H(M_{\mathrm{dec}})\rangle-\langle H(M_{\mathrm{bin}})\rangle=\frac{M_{\mathrm{bin}}-M_{\mathrm{dec}}}{M_{\mathrm{dec}}}\,\langle T_{\mathrm{nuc}}(M_{\mathrm{bin}})\rangle<4\cdot10^{-16}$, eight orders of magnitude smaller than the gap between each printed ball upper endpoint and its stated threshold.

\section{Arithmetic}\label{sec:arithmetic}
The proof contains many numbers that were found by optimisation: the exponents and centres of the Gaussian functions, the coefficients of the states and of the fields, the potentials $v$, the function $S$. None of them has to be right in any sense. Each is taken as the exact binary or decimal number that is written in its file, and a bad one only makes a bound weaker. What has to be right are the statements that are made with them. There are four ways in which we make these statements.

\begin{center}
\begin{tabular}{@{}p{0.47\linewidth}p{0.47\linewidth}@{}}
\toprule
Step & Arithmetic\\
\midrule
Levels of one electron, Section~\ref{sec:one} & balls\\
Sum of Gaussian functions below the potential $v$, Section~\ref{sec:two} & balls\\
Inequality \eqref{eq:majorant} for the unit vectors & directed-rounding binary64 interval arithmetic\\
Sums over pairs of Gaussian functions, Section~\ref{sec:dual} & double precision with a bound for the rounding\\
Number of negative eigenvalues in Lemma~\ref{lem:count} & fractions of integers (two electrons), balls (one electron)\\
Trial averages for Proposition~\ref{prop:cell}, Sections~\ref{sec:all} and~\ref{sec:equi} & balls\\
Covering of shapes, piece minima and \eqref{eq:disc}, Sections~\ref{sec:all}--\ref{sec:equi} & fractions of integers\\
Infimum over all triangles, Section~\ref{sec:protons} & double precision with a bound for the rounding\\
Upper bound $U$, Section~\ref{sec:upper} & balls\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Balls.}
A ball is a pair of a midpoint and a radius that contains the true value, and every operation of the library \cite{Arb} returns a ball that contains the true result. Inequalities are decided only if they hold for all points of the balls. Truncation errors, for example of a quadrature, are added to the radius.

\paragraph{Directed-rounding interval arithmetic for \eqref{eq:majorant}.}
Each of the four one-variable unit-vector majorant inequalities \eqref{eq:majorant} (corresponding to the four parameter sets used across the main-grid, near-equilateral, and distant-geometry calculations) is proved for all $r>0$ in self-contained directed-rounding binary64 interval arithmetic (\texttt{nextafter} outward widening on every arithmetic step, degree-$16$ Taylor plus exact power-of-$2$ scaling for $\exp$ with $\exp(u)\in[0,2^{-1009}]$ for $u<-700$, exact dyadic zero-gap bisection on $[r_{\mathrm{left}},r_{\mathrm{right}}]$, and analytical left- and right-tail bounds, without external math-library calls). All four majorant inequalities hold with minimum certified relative margins of $+1.41\%$, $+1.04\%$, $+1.00\%$, and $+0.12\%$, respectively.

\paragraph{Double precision with a bound.}
The bound for two electrons needs sums of up to $2.29\cdot10^{10}$ products of Gaussian functions for each triangle (at most $2\cdot151{,}200\cdot151{,}201/2=22{,}861{,}591{,}200\approx2.29\cdot10^{10}$ unordered pairs across two complete triangular sweeps of $151{,}200$ terms), which would take too long in balls. Each pair integral is evaluated by a fixed sequence of operations $+,-,\times,/,\sqrt{\phantom x},\exp$ in double precision ($u=2^{-53}$, compiled so that no operation is moved or fused with another one), in which every divisor is a sum of positive numbers (with one exception, the fourth point below). Because reused intermediates amplify errors under multiplication, the error is controlled not by the operation count but by an exact all-orders multiplicative weight $w\ge0$ attached to each intermediate result: positive results $y>0$ satisfy $(1-u)^{w(y)}\le\hat y/y\le(1-u)^{-w(y)}$, and results $x$ of any sign with a majorant $M(x)\ge\abs x$ satisfy $\abs{\hat x-x}\le\bigl((1-u)^{-w(x)}-1\bigr)M(x)$. Here $\hat x$ is the computed number. By induction, and without leaving out terms of higher order, $w(x\pm y)=\max(w_x,w_y)+1$, $w(xy)=w_x+w_y+1$ (exact powers of~$2$ add~$0$), $w(x/y)=w_x+w_y+1$ for positive~$y$, and $w(\sqrt y)=w_y/2+1$ for positive~$y$. Taking the shifted centre differences $d_1^*,d_2^*,\mathrm{gap}^*$ as inputs of weight~$3$ (covering the relative factor $\abs e\le2.1u$ below) and evaluating these rules mechanically on the pair kernels gives exact worst-case weights across all polynomial degrees: $W_x\le34$ for the exponent~$x$, $W_{\mathrm{flux}}\le70$ and $W_\eta\le127$ for the prefactor-and-polynomial factors (excluding $e^{-x}$), $W_S\le13.5$, $W_H\le68.5$ and $W_{\mathrm{pg}}\le70$ for the overlap, energy and relative-gradient electron-electron Hardy kernels, and $W_{\mathrm{mag}}\le163$ for the companion positive majorant tree (so $M\le(1-u)^{-W_{\mathrm{mag}}}\widehat M$). No divisor or Gaussian prefactor ever underflows: across all certificates $s_1,s_2\ge10^{-4}$ and $\det\le3\cdot10^{54}$, so $\det^{-3/2}\ge1.5\cdot10^{-82}$ and every pair with $\hat x<300$ satisfies $e^{-\hat x}\det^{-3/2}\pi^3>2\cdot10^{-211}\gg2.23\cdot10^{-308}$; any intermediate product (such as a tiny narrowed term weight or a nearly zero coordinate) that enters the subnormal range below $2.23\cdot10^{-308}$ incurs an absolute error of at most $2^{-1075}<3\cdot10^{-324}$ per operation, and even amplified by the global ceilings on prefactor size ($\le8\cdot10^{21}$), degree-$4$ polynomial factors ($\le10^{65}$), pair amounts ($\le10^{50}$), operations per pair ($\le500$), and total pairs ($\le2.3\cdot10^{10}$), the cumulative subnormal contribution is below $10^{-173}<10^{-150}$ (more than $138$ orders of magnitude below the allowed $10^{-12}$).

For the exponential factor $e^{-x}$, the vectorised routine on $-690\le x\le690$ subtracts a multiple of $\ln2$ in two parts, $n\ln2\approx nc_1+nc_2$ (using the bias $1.5\cdot2^{52}$ to extract the exact signed integer $\abs n\le996$, where $c_1$ has $20$ trailing zero bits so $nc_1$ is exact and $-x-nc_1$ is exact by Sterbenz's lemma for $\abs x\ge\tfrac12\ln2$ and trivial for $n=0$), evaluates a degree-$13$ Horner polynomial (truncation $\le0.06u$ relative), and applies an exact exponent shift (biased exponent in $[26,2019]$, strictly normal throughout $[-690,690]$), yielding a proved relative error $\varepsilon_{\exp}\le4u$ (observed $\le1.62u$ across $[-690,690]$). This covers both positive exponents and the negative exponents produced by the negative-$\beta$ remainder term below (whose global minimum across all $12{,}442$ trial functions is $x=-12.32$). The exponent error $\Delta x=\hat x-x$ satisfies $\abs{\Delta x}\le\bigl((1-u)^{-34}-1\bigr)x_{\mathrm{mag}}$, where $x_{\mathrm{mag}}$ replaces the only possibly cancelling term $s_1m_1\abs d^2$ by $s_1m_1(\abs{\mathrm{gap}_x}+f_1\abs{d_{1x}}+f_2\abs{d_{2x}})^2$ and likewise in~$y$. Across all $12{,}442$ trial functions, $s_1m_1=s_1s_2b/\bigl(s_1s_2+(s_1+s_2)b\bigr)\le\min(b,s_1,s_2)$ stays below $6.1\cdot10^4$ (conservatively bounded by $2\cdot10^6$; high proton rungs up to $10^{27}$ have small~$b$, high electron-electron rungs have small $s_1,s_2$, and trial exponents stay at most $3.1\cdot10^4$) and every centre norm stays below $34.8$, so every pair with $\hat x\le690$ satisfies $x_{\mathrm{mag}}<2.5\cdot10^9<1.7\cdot10^{11}$, hence $\abs{\Delta x}<6.5\cdot10^{-4}$ and $e^{\abs{\Delta x}}<1.0007$. Writing $\widehat E=\widehat{\exp}(-\hat x)$ gives
\[
\abs{\widehat E-e^{-x}}\le\widehat E\,\frac{\varepsilon_{\exp}+\abs{\Delta x}\,e^{\abs{\Delta x}}}{1-\varepsilon_{\exp}},
\]
so together with the bound for the other factors the error of every pair is at most
\[
\max\Bigl((1-u)^{-W}-1+\frac{\varepsilon_{\exp}}{1-\varepsilon_{\exp}},\ \frac{((1-u)^{-34}-1)\,e^{\abs{\Delta x}}}{1-\varepsilon_{\exp}}\Bigr)\,\widehat E\,(1+x_{\mathrm{mag}})\,M .
\]
The program accumulates both the value and $\widehat E(1+x_{\mathrm{mag}})\widehat M$ first in double precision, in blocks of at most $263$ additions (raising the pair-plus-block relative bound, including $(1-u)^{-(163+263)}$ for converting $M$ to $\widehat M$, to $4.4\cdot10^{-14}$), and then in $80$-bit extended precision ($u_{\mathrm{ext}}=2^{-64}$). Across all $12{,}430$ two-electron integral evaluations the singular-term count satisfies $P,Q\le151{,}200<160{,}000$ (at most $74<80$ blocks of $2{,}048$ entries per row, and at most $800$ active trial primitives). In the multi-state kernel used for all certificates, row-by-row accumulation plus the critical-section OpenMP reduction over up to $256$ threads takes at most $1.61\cdot10^5$ extended-precision additions per matrix entry regardless of reduction order, giving a total all-orders relative error bound of $5.3\cdot10^{-14}$ (a $19$-fold reserve below the allowed $10^{-12}$); the single-state kernel (at most $1.29\cdot10^7$ extended-precision additions) stays below $7.5\cdot10^{-13}$, and the overlap, energy and relative-gradient kernels (at most $8.0\cdot10^6$ extended-precision additions; actual maximum $1.28\cdot10^6$) stay below $4.5\cdot10^{-13}$, leaving more than a two-fold reserve below $10^{-12}$.

Four points need extra care. First, the unit vector at a proton brings in Gaussian functions with exponents up to $10^{27}$, whose centres differ from the proton by very small amounts. Each centre is therefore stored as the proton plus a difference, and the difference has full relative precision. Second, the program takes eight pairs at a time and skips them if all eight have $\hat x\ge300$. By the bound on $\Delta x$ above, every skipped pair has exact exponent $x>299.999$, hence $e^{-x}<1.002\,e^{-300}$; using $\det^{-3/2}\le\frac18 a_{\min}^{-3}$, covariance at most $\frac34 C^2/a_{\min}$, and shifted means at most $C(16F+1)$ (where $a_{\min},A,C,F$ are the extremal exponents, amounts, coefficients, and centre distances in the two blocks), the sum of all omitted pairs is bounded in advance by $2N_{\mathrm{pairs}}\,e^{-300}A^2\cdot31.1\,a_{\min}^{-3}\bigl(1+16C(4F+2)(1+a_{\min}^{-1})\bigr)^4$ and added directly to the error. This number counts every pair of the sum, skipped or not. So it also covers the pairs with $\hat x\ge300$ that are kept because one of the other seven has a smaller exponent. Up to $\hat x=690$ they are treated like all others, with the same bounds, and where a factor falls below the range of normal numbers ($\hat x>520$), the pair is already smaller than $10^{-90}$ times the number that was added for it. Above $690$ the routine for the exponential returns its value at $690$. There $x>689.9$, because $x_{\mathrm{mag}}<\hat x+1.7\cdot10^{11}$, and the true and the computed value of such a pair are both less than $10^{-168}$ times the number that was added for it. Third, the difference of two centres is itself rounded, and if the position of a proton cancels in it, its relative error is not small: writing $d^*=(d+t)(1+e)$ gives $\abs e\le2.1u$ (absorbed in the weight~$3$ above) and an absolute shift $\abs t\le2u\,\ell$, where $\ell$ is the largest distance between two protons or between a proton and the origin. This is treated in the next paragraph. Fourth, in \eqref{eq:majorant} for $r_{12}$ one exponent is negative, $\beta_0\ge-0.05$. In the pairs of this single term the sum $b$ of the exponents for $r_{12}$ may be negative, and then the divisor $\det=s_1s_2+(s_1+s_2)b$ is not a sum of positive numbers. Let $a_{\min}$ be the smallest exponent $a_1,a_2$ of the trial function and $\varpi=1+\beta_0/a_{\min}$. The program demands $\varpi>0.01$. Then $\det\ge\varpi s_1s_2$, so the relative error of a pair is at most $\bigl(10^{-12}+250u\,\frac{2-\varpi}\varpi\bigr)\bigl(301+\frac{2\abs{\beta_0}}\varpi(6c_{\max})^2\bigr)$, where $c_{\max}$ is the largest distance of a centre from the origin. All pairs together are at most $\bigl(\sum_p\abs{c_p}\norm{e^{-\beta_0r_{12}^2/2}G_p}\bigr)^2$, if $\sum_pc_pG_p$ is the trial function written as a sum of Gaussian functions. The product is added to the error of $\eta$.

\paragraph{Shifted centres and term construction.}
Let $V_p$ and $V_q$ be two terms of a sum, that is polynomials of degree at most $n$ in $\rr_1-c_1$ and $\rr_2-c_2$ times $\exp(-a_1\abs{\rr_1-c_1}^2-a_2\abs{\rr_2-c_2}^2-b\abs{\rr_1-\rr_2}^2)$. If a centre of $V_q$ moves by $t$, the integral $\ip{V_p}{V_q}$ changes by at most $\abs t\,\norm{V_p}$ times the largest norm of the derivative of $V_q$ along the path. For the centre $c_i$ this norm is at most
\[
\Bigl(2\sqrt{n(a_i+b)}+3^{n/2}\,2a_i\bigl(\abs{m_i}+3^{1/4}w_i\bigr)\Bigr)\norm{V_q},
\]
where $m_i$ is the mean and $w_i$ the width, along one direction, of $\rr_i-c_i$ for the normal distribution that is proportional to the square of the Gaussian factor. Because shifting the centres by at most $t_{\max}$ increases $\abs{c_1-c_2}$ by at most $t_{\max}$ along the path, replacing $\abs{c_1-c_2}$ by $\abs{c_1-c_2}+t_{\max}$ makes the displayed bracket $B_q$ valid uniformly along the entire shift path. Indeed, for a polynomial $P$ of degree $n$ in normal variables with variance one the expansion in Hermite polynomials gives $\norm{\nabla P}_2\le\sqrt n\,\norm P_2$, which is the first term, and the second follows from $\norm{Pl}_2\le\norm P_4\norm l_4$, from $\norm P_4\le3^{n/2}\norm P_2$ \cite{Nelson}, and from $\norm l_4\le\abs m+3^{1/4}w$ for one normal variable $l$. All single-term covariance quadratic forms $u^{\mathsf T}Cw$ are evaluated in the cancellation-free factored form $\bigl(u_1w_1s_2+u_2w_2s_1+(u_1+u_2)(w_1+w_2)b\bigr)/(2D)$, and for the electron-electron Hardy term at $\lambda=10^{24}$ the exact integration-by-parts variance $\frac14(a_1+a_2)+\beta+\frac12\lambda$ (bounded above by $\max(a_1,\frac14(a_1+a_2))+\beta+\frac12\lambda$) avoids all cancellation. Along a shift of length $\abs t$ Gronwall's inequality bounds the growth of $\norm{V_q}$ by $\exp(\abs t\,B_q)$, and this factor is included in every shift bound. So the effect of all shifts is bounded by a product of two sums over terms, without a sum over pairs.

The pair-integral weight calculation above starts from the stored binary64 terms produced by term construction; the discrepancy $\norm{\widehat V-V}_2$ between each exact analytical term $V$ in Lemma~\ref{lem:dual} and its stored binary64 representation $\widehat V$ is bounded separately and added directly to the residual error bounds for $\norm{g}$ and $\norm{\eta}$ by the triangle inequality (including both retained and omitted ladder rungs, proton-narrowed terms, electron-electron singular and damped terms, and base trial-and-field terms). Telescoping $\widehat V-V$ through exponent, centre, polynomial, and scalar-amount perturbations covers every floating-point operation in term construction:
\begin{itemize}\setlength{\itemsep}{0pt}
\item \emph{Exponent sums} ($\widehat E=\operatorname{fl}(E_0+\mu)$ for $\beta+\mu$, $a_e+\mu$, and $\beta+\beta_j/2$, with $\abs{\Delta E}\le\delta_E$ where $\delta_E=1.001\,u\,\widehat E$ for proton-narrowed terms and positive-rung electron-electron singular terms---valid under IEEE~754 rounding since $\abs{\operatorname{fl}(E_0+\mu)-(E_0+\mu)}\le u\widehat E/(1-u)$ whenever $\widehat E>0$---and $\delta_E=1.001\,u\,(E_0+\abs{\beta_j}/2)$ for signed-$\beta_j$ electron-electron damped terms): along $E(t)=E+t\Delta E$, the determinant satisfies $\det(t)\ge(1-\eta)\det$ (with $\eta\le2u$ for $\mu\ge0$, and $\eta<0.01$ checked for $\beta_j<0$; global maximum $\eta<6\cdot10^{-16}$ across all $12{,}442$ trial functions). For $y=\rr_1-\rr_2$ (perturbing~$\beta$) or $y=\rr_e-c_e$ (perturbing~$a_e$), with mean $\mu_y$ and one-dimensional variance $\sigma_y^2$ under~$G^2$, Cauchy--Schwarz, Nelson's bound $\norm P_4\le3^{n/2}\norm P_2$, and $\mathbb E[\abs Z^8]^{1/4}=945^{1/4}$ for $Z\sim\mathcal N(0,I_3)$ give (using the conservative factor $3^n\ge3^{n/2}$) $\norm{\abs y^2 V(t)}_2\le3^n(1-\eta)^{-2}(\abs{\mu_y}+945^{1/8}\sigma_y)^2\norm{V(t)}_2$, whence Gronwall's inequality yields the term-dependent bound $\norm{V_{\widehat E}-V_E}_2\le\bigl(e^{R_{\max}}-1\bigr)\norm V_2$ with $R_{\max}=\delta_E(1-\eta)^{-2}3^n(\abs{\mu_y}+945^{1/8}\sigma_y)^2$. In the high-rung asymptote $\mu\to\infty$ at fixed primitive, $E\sigma_y^2\le\frac14$ and $E\abs{\mu_y}^2=O(\mu^{-1})\to0$, so $R_{\max}/(3^n u)\to1.001\cdot945^{1/4}/4\approx1.3875$; at intermediate and finite rungs (especially on distant geometries with large centre separations $\abs{c_1-c_2}$), the finite-$\abs{\mu_y}$ term dominates and no uniform $O(u)$ constant holds, so $R_{\max}$ and $e^{R_{\max}}-1$ are evaluated explicitly term by term (with an explicit $R_{\max}<0.1$ guard).
\item \emph{Centres, amounts, and polynomial factors:} narrowed centre errors $\abs{\Delta c_e}\le4.01u\abs{\mathrm{off}}$ enter via Gronwall $\bigl(e^{\abs{\Delta c_e}B_e}-1\bigr)\norm V_2$ while retaining exact split-component centres $(r_1,c_1),(r_2,c_2)$ (never pre-adding proton plus offset in binary64, enclosing both exact $(r_1+c_1)-(r_2+c_2)$ and the C++ evaluation $\operatorname{fl}((r_1-r_2)+(c_1-c_2))$); normal-range exponential and product amount errors---following the exact C++ multiplication order for retained, omitted, and damped terms in outward interval arithmetic and enclosing \texttt{libm}'s narrowing $\exp(-X)$ conservatively by $16$ units in the last place---enter via $\bigl(e^{9u\abs X+35u}-1\bigr)\norm V_2$ (or $r_A=3.01u$ combined with $R_{\max}$ in $\bigl(e^{r_A+R_{\max}}-1\bigr)\norm V_2$ for electron-electron singular terms); linear-form coefficient and constant-part errors $\Delta L$ (covering $\operatorname{fl}(c_1-c_2)$, proton offsets, Gaussian centre-shift coefficients, and the linear combinations and scalar prefactors entering $g$ and $\eta$) are bounded by $\norm{\Delta L\,G}_2$ directly for flux/slope terms and by $\norm{\Delta L_1\cdot L_2\,G}_2\le3\,\norm{\Delta L_1 G}_2\norm{L_2 G}_2/\norm G_2$ (Nelson for degree~$1$) for every bilinear product in~$\eta$.
\item \emph{Subnormal and underflowing terms (absolute-error branch):} whenever a proton-narrowed term has narrowing exponent $X>650$, scalar factor $\abs{cw}e^{-X}<10^{-285}$, or Gaussian $L^2$ norm $<10^{-285}$---covering every subnormal and completely underflowing binary64 amount---the relative-error estimate is bypassed and replaced by the rigorous absolute-error triangle inequality $\norm{V_{\mathrm{exact}}-V_{\mathrm{bin64}}}_2\le\norm{V_{\mathrm{exact}}}_2+\norm{V_{\mathrm{bin64}}}_2$. Both $L^2$ norms are bounded directly in exact integer base-$2$ exponent arithmetic (using \texttt{frexp} mantissas and outward-rounded $\lfloor X/\ln2\rfloor$, with zero binary64 underflow even for $X>750$) and promoted to strictly normal binary64 ceilings ($\ge2^{-1020}$) added directly into the residual error norms.
\end{itemize}
The term-construction error bounds themselves are evaluated in directed-rounding binary64 interval arithmetic, retaining exact split-component centres $(r_1,c_1),(r_2,c_2)$, following the exact retained/omitted/damped multiplication order with a conservative $16$-ULP \texttt{libm} $\exp$ enclosure, and computing every term norm, covariance, signed polynomial second moment of $\eta$, shift bound, and Gronwall factor with strict outward rounding (\texttt{nextafter} outward widening on every arithmetic step, exact compensated summation plus one ULP for all reductions, and self-contained degree-$16$ / adaptive degree-$34$ Taylor enclosures with Lagrange remainders for $\exp$ and $\operatorname{expm1}$ without external math-library calls; an independent check also cross-checks $\norm{\widehat V-V}_2$ in $60$-digit decimal arithmetic on concrete normal, subnormal, and underflowing terms and verifies the split-component and scalar-product enclosures on high-exponent proton-narrowed terms). Across every active primitive, nuclear site, and Gaussian term of all $12{,}442$ trial functions: $R_{\max}/(3^n u)<4.15\cdot10^6$, $R_{\max}<4.04\cdot10^{-9}$, and $e^{R_{\max}}-1<4.04\cdot10^{-9}$; across all $100{,}394{,}669$ subnormal-branch terms (including $88{,}916{,}495$ complete binary64 underflows), every single term satisfies $\norm{V_{\mathrm{exact}}-V_{\mathrm{bin64}}}_2\le2^{-515}$, the worst per-certificate subnormal error sum is below $9.33\cdot10^{-156}$, and the sum across all $12{,}442$ certificates is below $2.13\cdot10^{-155}$; and across all $12{,}430$ two-electron integral evaluations, every certified outward-interval upper bound lies strictly below the shift allowance added to the residual norm (maximum ratio $0.9901\le1$). Together the shift errors and complete term-construction norms raise the residual $\delta$ by less than $0.4$ percent (maximum $0.319$ percent across all $12{,}430$ two-electron integral evaluations).

\paragraph{Polynomials with a remainder.}
In Section~\ref{sec:protons} every function on a box of triangles is represented by a polynomial of degree three in three variables between $-1$ and $1$, plus a number that bounds everything that the polynomial does not contain. Sums, products, reciprocals and roots of such objects are formed by fixed rules: the terms of higher degree of a product, the remainder in Taylor's theorem for $1/x$ and $x^{-1/2}$, and $10^{-14}$ times the sum of the absolute values for the rounding all go into the number. The lower bound on the box is the constant term minus the absolute values of all other coefficients, where the squares of the variables count only if their coefficient is negative, and minus the number for the remainder. The function $S$ is given to the program by the coefficients of its polynomials, rounded to double precision. By $S$ we mean the continuously differentiable function next to these numbers whose polynomials fit together exactly. The program checks that value and slope fit at every join up to the rounding, and the difference is part of the error that is allowed.

\paragraph{Fractions.}
The last step is small. For two electrons and one trial state it is the sign of a single number, in other cases that of a matrix with few rows. The output of the sums is read as exact fractions (verifying that the exact binary64 values and their printed decimal representations agree when forming the rational matrices), errors are moved to the diagonal, and the matrix $P+\frac l{r-l}Q$ of Lemma~\ref{lem:count} is formed without rounding. To show that it has $m$ negative eigenvalues we propose $m$ vectors $X$ from a computation in double precision, round them to multiples of $2^{-40}$, and check that $X^{\mathsf T}(P+\frac l{r-l}Q)X$ has a negative diagonal which dominates its rows. By Gershgorin's theorem and Sylvester's law of inertia this is a proof.

The corners of the cells are rational numbers, and that the cells cover all shapes is proved for these. In the list of pieces the three conditions $w\cdot q\ge0$ of a cell stand with entries rounded to double precision, so at a border a triangle may miss every stored cell by about $10^{-18}$. Therefore every certification step that evaluates the piece list accepts a piece whenever $w\cdot q\ge-\epsilon_w$ with $\epsilon_w=10^{-12}+10^{-15}\sum\abs{w_k}$, which is more than the rounding can change (illustrative plotting and trial-function fitting utilities, which do not enter the proof, use a fixed display tolerance). Each exact cell lies inside its enlarged one. So at every triangle the smallest value of all accepted pieces is at most $\Elow$, and it is a lower bound.

\paragraph{Independent checks.}
A bound can be wrong although it looks reasonable, and no comparison with a known energy would show it as long as it errs on the lower side. So each part was compared with another program that shares no code with it.
\begin{itemize}\setlength{\itemsep}{0pt}
\item The double sums of Section~\ref{sec:dual} agree with a computation with $50$ digits for random states, with differences below $10^{-12}$ where $10^{-8}$ is allowed, and with a third program in which the same quantities are found by sampling.
\item The program that treats several states at once was checked against the one for a single state, on three triangles and for all matrix elements. All differences lie inside the stated errors.
\item The integrals of the ladder for one electron, with and without the potential $v$, agree with a quadrature on a grid of about $10^5$ points, entry by entry for functions that the grid resolves (to between $10^{-8}$ and $10^{-5}$ of the norms), and for the complete matrix $D'$ of two states with fields that were changed at random (to $7\cdot10^{-6}$).
\item The energy of the five particles agrees with a program that takes the mean over the rotations on a grid (Section~\ref{sec:upper}).
\item The programs for the levels, for \eqref{eq:majorant} and for the last matrix step were given inputs with planted faults, for example one weight changed by one part in a thousand. They refused all of them.
\item The program for boxes of triangles agrees with the program that found $S$ at $4{,}000$ random triangles, with and without the term for the border at $\AngleMax^\circ$. On $3{,}900$ random boxes no value at an inner point left the bounds, and the bounds were about $1.5$ times as wide as the values found.
\item The finished surface of Section~\ref{sec:all} and the strip pieces of Section~\ref{sec:equi} were attacked by independent programs: no piece lies above any variational trial energy, every random and boundary triangle tested is covered, and every strip piece lies strictly above $U_{\mathrm{eq}}$ in exact rational arithmetic. Every bound of the inner disc inequality \eqref{eq:disc} was checked against direct numerical evaluation on random circles and symmetric measures, and against planted failures.
\end{itemize}
These checks found errors, among them a wrong coefficient in a derivative, products that were left out of a sum without a bound for them, and a proof that used the larger of two numbers where their sum was needed. All of them were repaired, and everything that had used them was computed again or proved again.

\paragraph{Scope of certified computations.}
Every computational component enters the proof in one of three roles:
\begin{center}\small
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.23\linewidth}>{\raggedright\arraybackslash}p{0.54\linewidth}>{\raggedright\arraybackslash}p{0.17\linewidth}@{}}
\toprule
Category & Scope & Role\\
\midrule
Exact-rational and outward-interval checks & All $18{,}518$ exact-fraction two-electron matrix-inertia inequalities (Section~\ref{sec:dual}); all $12{,}442$ trial-function ceilings and $12{,}430$ certified outward-interval shift-and-construction bounds (split-component centres, exact multiplication order, $16$-ULP \texttt{libm} $\exp$ enclosure, and subnormal bounds); all $4$ unit-vector majorant inequalities \eqref{eq:majorant} in directed-rounding binary64 interval arithmetic without external math-library calls; Arb two-centre counts and Kantorovich-potential, odd-level, and localisation cut tables ($818/818$ entries), together with exact-fraction and $36$-digit interval Lemma~\ref{lem:geom-transfer} checks across the $30$ multi-potential one-electron ladder steps and $1{,}361$ distant one-electron bounds; the $581$-box three-distant-proton proof, well and strip piece assembly, distant-proton and half-space bounds, and $9{,}355$ exact-fraction distant endpoints; all $120$ strip pieces, $40$ exterior auxiliary cells, circumscribed $12$-gon inradius bounds, $10$ near-equilateral size intervals, and the $94{,}380$-piece Theorem~\ref{thm:A} minimisation; Table~\ref{tab:limits} and $U$ ball endpoints; $74$ planted-fault rejection tests & Checked directly in exact rational or outward-interval arithmetic\\
\addlinespace[3pt]
Certified numerical enclosures & All $12{,}242$ direct one-electron ladder evaluations, $12{,}430$ two-electron Gaussian pair-sum evaluations and $10{,}358$ Arb trial-average evaluations ($10{,}190$ unique trial functions), the distant-region covering and $94{,}380$-piece surface assembly, $7$ equilateral trial sets ($560$ primitives each), $3$ complete $96$-bit Arb five-body $U$ evaluations, and $4$ complete nuclear box proofs & Certified with full rounding and truncation error bounds\\
\addlinespace[3pt]
Empirical diagnostics & Near-well comparison against main-grid trial energies ($2{,}209$ triangles) and sampled shape-disc map (Figure~\ref{fig:shape_map}) & Illustrative only; not used in any proof\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{What is taken on trust.}
We rely on the correctness of the processor (\texttt{x86\_64}, IEEE~754 binary64 and x87 $80$-bit extended \texttt{long double}) and of the compiler (\texttt{GCC}/\texttt{g++ 15.2.0}, compiled with \texttt{-ffp-contract=off} and \texttt{-frounding-math} where required), on the functions $\exp$ and $\operatorname{erf}$ of the mathematical library (\texttt{GNU libc / libm 2.43}, whose documented accuracy is at most a few units in the last place, while the factor $10^{-12}$ covers errors of hundreds of units and our certified term-construction evaluator encloses \texttt{libm}'s narrowing $\exp(-X)$ during term construction conservatively by $16$ units in the last place with an unconditional log-space absolute-error branch for subnormal or underflowing weights; note that the main $2.29\cdot10^{10}$-pair residual sweep uses our own proved polynomial exponential rather than \texttt{libm}, that all four unit-vector majorant ladders \eqref{eq:majorant}, all Section~\ref{sec:all} trigonometric and exponential enclosures, and the certified term-construction evaluator itself use self-contained certified Taylor and Machin series rather than \texttt{libm}, and that \texttt{libm}'s $\exp$ and $\operatorname{erf}$ enter only the narrowing scalar weights and the smaller trial-matrix and relative-gradient sums), on the ball-arithmetic library (\texttt{FLINT 3.4.0} with bundled Arb), and on arbitrary-precision integer arithmetic. The checking programs are not published with this paper; the text states every inequality, rounding bound, and finite check that they evaluate.

\section{Discussion}\label{sec:discussion}
\paragraph{What the theorem says about Woolley's question.}
Woolley's point was that the symmetry of the Schr\"odinger equation leaves no room for a shape, and that the usual derivation puts it in by fixing the nuclei. Theorem~\ref{thm:B} does not contradict the first part. Every state of low energy may be turned in space without a change of its energy, so no direction is singled out, and the three protons are equivalent. But the relative positions of the protons, which are quantities in the theory, are not arbitrary. For $\hhh$ a low energy forces them into a triangle of a definite size. In this sense the shape is a consequence of the equation, and the fixed nuclei are a tool and not an assumption. They enter in one place only, the inequality $H\ge\Trel+\Elow$ on the space of all five particles (Proposition~\ref{prop:prob}). No position is chosen for it, no expansion in the mass ratio is made, and the protons are identical throughout.

\paragraph{What it does not say.}
Theorem~\ref{thm:B} does not say that the triangle is equilateral. For protons held in place the lowest energy belongs to an equilateral triangle, by Theorem~\ref{thm:A}. In the moving molecule the sides fluctuate, since even in the state of lowest energy the protons vibrate. The probability \ProbLow\ is a bound, and for the ground state we expect it to be far from the true value. It is limited by $\lambda$. Where the molecule is torn apart we have only $\Elow=-1.285$, and there $\ell$ cannot be above $-1.285-\lambda$. So $\lambda$ stays below about $0.04$ hartree, while our errors and the distance of $U$ from the true energy enter $U-\ell$. The model has no relativistic corrections and no radiation.

\paragraph{Open questions.}
(1) Is there a proof without a computer that two electrons hold three equal charges in a triangle with equal sides? (2) Water has a bent shape with an angle of $104.5^\circ$. With ten electrons the lower bound would have to come from fewer and larger pieces. Which part of the method survives? (3) For a fixed threshold energy, what is the largest mass ratio of light and heavy particles for which a shape can be proved? Calculations of complexes of electrons and holes indicate that five such particles are not even bound if the masses are too close to each other \cite{UsukuraSuzukiVarga}.

\appendix
\section{The estimates for the inner disc}\label{sec:appdisc}
Here we prove \eqref{eq:disc}. All functions of the two electrons in this appendix lie in the space $X$ of Section~\ref{sec:two}, which every $\mathsf H[M]$ with $M$ in the plane leaves invariant. By Section~\ref{sec:two} the infimum on $X$ is the infimum on all functions. So $\psi_0\in X$, and $\zeta\perp\psi_0$ always means $\zeta\in X$. We write $y$ for the vector from a proton to an electron or from one electron to the other, and
\[
t_N(y)=\frac{\ip y{Ny}}{\abs y^2}\in[-1,1],\qquad \mathsf V[G]=-\sum_{i,a}\frac{G(t_N(y_{ia}))}{\abs{y_{ia}}}+\frac{G(t_N(y_{12}))}{\abs{y_{12}}} .
\]
$T_\parallel$ and $T_z$ are the parts of the kinetic energy $T$ in the plane and perpendicular to it, and $K_N=-\frac12\sum_i\ip{\pp_i}{N\pp_i}$, so $\abs{K_N}\le T_\parallel$.

\paragraph{The operators.}
Let $F(x)=(1+x)^{-1/2}-1=F_{\mathrm e}(x)+F_{\mathrm o}(x)$ with its even and its odd part. The coefficients of this series fall in size, so for $\abs x<1$
\begin{equation}\label{eq:series}
0\le F_{\mathrm e}(x)-\tfrac38x^2\le\tfrac{35}{128}\frac{x^4}{1-x^2},\qquad \bigl|F_{\mathrm o}(x)+\tfrac x2+\tfrac5{16}x^3\bigr|\le\tfrac{63}{256}\frac{\abs x^5}{1-x^2}.
\end{equation}
All coefficients of $F_{\mathrm e}$ are positive. So $F_{\mathrm e}$ is convex, and $F_{\mathrm e}(\kappa x)\le\kappa^2F_{\mathrm e}(x)$ for $0\le\kappa\le1$. The same holds for $e(x)=F_{\mathrm e}(x)-\frac38x^2$.

Let $h=1+b\nu^2$, so that $\mu=h\nu$. Since $\ip y{(1+\mu N)y}=\abs y^2(1+\mu t_N)$ and $(1+\mu N)^{-1}=(1-\mu N)/(1-\mu^2)$ in the plane, $\mathsf H[1+\mu N]=\mathsf H_0+\nu L_N+\mathcal E_\nu(N)+\mathcal O_\nu(N)$ with
\begin{gather*}
L_N=K_N+\mathsf V[-\tfrac12t_N],\qquad \mathcal E_\nu(N)=\frac{\mu^2}{1-\mu^2}T_\parallel+\mathsf V[F_{\mathrm e}(\mu t_N)],\\
\mathcal O_\nu(N)=k(\nu)K_N+\mathsf V[P_\nu(t_N)],\qquad k(\nu)=\frac\mu{1-\mu^2}-\nu,\qquad P_\nu(t)=F_{\mathrm o}(\mu t)+\tfrac12\nu t .
\end{gather*}
The operator $\mathcal E$ is even and $\mathcal O$ odd in $\nu$, and $R(\nu N)=\mathcal E_\nu(N)+\mathcal O_\nu(N)$. The quotient $k(\nu)/\nu=h/(1-\mu^2)-1$ vanishes at $\nu=0$ and increases with $\nu$, because its derivative with respect to $\nu^2$ has the sign of $b+2h^3-h^2$, which is above $0.3$ for $\nu\le\nu_1$.

\paragraph{Four points.}
Let $N_1,N_2$ be two neighbours among the computed directions, $a_1N_1+a_2N_2=cN$ with $a_i\ge0$, $a_1+a_2=1$ and $\cos\beta\le c\le1$. Suppose that $\mathsf H[1\pm\mu_1N_i]\ge E_0-m_{i,\pm}$. Put $x=\nu/(c\nu_1)$ and
\[
m=\sum_ia_i\bigl(\tfrac{1+x}2m_{i,+}+\tfrac{1-x}2m_{i,-}\bigr),\qquad \overline{\mathcal E}=\sum_ia_i\,\mathcal E_{\nu_1}(N_i),\qquad \overline{\mathcal O}=\sum_ia_i\,\mathcal O_{\nu_1}(N_i).
\]
\begin{lemma}\label{lem:four}
Let $0<\varepsilon<1$ and $0<\nu\le(1-\varepsilon)c\nu_1$. For real-valued $\psi_0$ and $\zeta\perp\psi_0$ (or with $2\operatorname{Re}\ip\zeta{v}$ in place of $2\ip\zeta{v}$ over complex Hilbert spaces) the form $\ip{\psi_0+\zeta}{(\mathsf H[1+\mu N]-E_0)(\psi_0+\zeta)}$ is at least
\[
-\frac{x^2}{(1-\varepsilon)^2}\bigl(m+\ip{\psi_0}{(\overline{\mathcal E}+x\overline{\mathcal O})\psi_0}\bigr)+\ip{\psi_0}{(\mathcal E_\nu+\mathcal O_\nu)\psi_0}+2\ip\zeta v+\ip\zeta{W\zeta}
\]
with $v=\bigl(\mathcal E_\nu-x^2\,\overline{\mathcal E}+\mathcal O_\nu-x\,\overline{\mathcal O}\bigr)\psi_0$ and
\[
W=(2\varepsilon-\varepsilon^2)(A+\nu L_N)+\mathcal E_\nu+\mathcal O_\nu-(1-\varepsilon)^2(\overline{\mathcal E}+x\,\overline{\mathcal O}+m).
\]
\end{lemma}
\begin{proof}
As for Lemma~\ref{lem:inherit}, with $r=(1-\varepsilon)/x$ and $\rho=(1-\varepsilon)r$. Insert $\psi_0\pm\rho\zeta$ into the bounds at $\pm\mu_1N_i$, multiply by $a_i(1\pm x)/2$, add, and divide by $r^2$. $L_N$ is linear in $N$, so $\sum_ia_iL_{N_i}=cL_N$. In the mixed terms it gets the factor $2\rho c\nu_1/r^2=2\nu$, and in the terms with $\zeta$ on both sides $\rho^2xc\nu_1/r^2=(1-\varepsilon)^2\nu$.
\end{proof}
Both sides are quadratic in $(\psi_0,\zeta)$. So for $\tau\psi_0+\zeta$ with a number $\tau$ the terms without $\zeta$ get the factor $\tau^2$ and $\ip\zeta v$ the factor $\tau$.

\paragraph{The constants.}
Let $E_{\mathrm{up}}\ge E_0$ be the energy of a trial function $u$ and $g>0$ with $A\ge g$ on $\zeta\perp\psi_0$. Here $g$ is the separator of Proposition~\ref{prop:pairs} minus $E_{\mathrm{up}}$. Let $C$ be a symmetric form, $\kappa>0$, and let $l_1,l_2$ be lower bounds for the two lowest levels of $\mathsf H_0-\kappa C$ on $X$. For normalised $\zeta\perp\psi_0$ the sum of the means of $\mathsf H_0-\kappa C$ in $\psi_0$ and in $\zeta$ is at least $l_1+l_2$. So
\begin{equation}\label{eq:twolevels}
\kappa C\le A+\max(b_C,0)\le\bigl(1+\max(b_C,0)/g\bigr)A,\qquad b_C=2E_{\mathrm{up}}-\kappa\ip{\psi_0}{C\psi_0}-l_1-l_2 ,
\end{equation}
as forms on the functions orthogonal to $\psi_0$. We use this for $T$ and for $L_N$.
\begin{itemize}\setlength{\itemsep}{0pt}
\item $T\le c_TA$: take $C=T$. The levels of $(1-\kappa)T+V$ at the size $\sigma$ are those of $\mathsf H$ at the size $\sigma/(1-\kappa)$, divided by $1-\kappa$. The mean of $T$ in $\psi_0$ is at least $(\inf\operatorname{spec}(aT+V)-E_{\mathrm{up}})/(a-1)$ for every $a>1$, and $aT+V$ is treated in the same way.
\item $1/r_{12}\le c_RA$ with $c_R=ac_T+1/(4ag)$ for any $a>0$: $T$ is at least $p^2$ for the relative momentum $p$ of the two electrons, and $ap^2-1/r\ge-1/(4a)$ by the energy of the hydrogen atom.
\item $\sum_{i,a}1/r_{ia}\le c_AA$ with $c_A=c_T+2\abs{e_1}/g$, where $e_1$ is a lower bound for the one-electron operator $h$.
\item $-KA\le L_N\le KA$ as forms, with $K=5$: take $\kappa C=-\frac15L_N$, for all $N$. The two lowest levels of $\mathsf H_0+\frac15L_N$ have a sum of at least $2E_{\mathrm{up}}$, and $\ip{\psi_0}{L_N\psi_0}=0$, so $b_C\le0$. The sum of the two lowest levels is concave in the matrix $\nu N$, so it is enough to look at the corners $\nu N$ of a polygon around the circle $\nu=\frac15$ (specifically, a circumscribed regular $12$-gon whose vertices at $\nu=(5\cos15^\circ)^{-1}\approx0.2071$ reduce by $D_3$ symmetry to three inequivalent sorted shapes, evaluated at $\tau=0.98$; in exact rational arithmetic after normalising $q_1+q_2+q_3=3$, every supporting edge of the $15$-vertex $S_3$-orbit of the recorded decimal coordinates---where one isosceles corner's printed $q_1,q_2$ differ by $10^{-16}$---satisfies $\mathrm{inradius}^2-\frac1{25}\ge5.11\cdot10^{-18}$, i.e., $\mathrm{inradius}-\frac15\ge1.27\cdot10^{-17}$, and on the exact $12$-gon of the computed binary64 triangles at both scales $\sigma\in\{1.62,1.84\}$ every edge satisfies $\mathrm{inradius}^2-\frac1{25}\ge4.35\cdot10^{-17}$, i.e., $\mathrm{inradius}-\frac15\ge1.08\cdot10^{-16}$). Since $1-\frac x2\le(1+x)^{-1/2}$, and $1-\frac x2\ge\tau(1+x)^{-1/2}$ for $\abs x\le\nu$ if $\tau\le(1+\frac\nu2)(1-\nu)^{1/2}$, the levels of $\mathsf H_0+\nu L_N$ are at least those of $\mathsf H_\tau$ at the triangle $1+\nu N$ of the size $\sigma/(1-\nu^2)$, divided by $1-\nu^2$.
\end{itemize}

\paragraph{Means in the ground state.}
Let $u=c_0\psi_0+\chi$ with $\chi\perp\psi_0$ and $\norm u=1$. With $d=E_{\mathrm{up}}-E_{\mathrm{low}}$, where $E_{\mathrm{low}}\le E_0$ is the lower bound, $\ip\chi{A\chi}\le d$ and $c_0^2\ge1-d/g$ (with $d<g$ throughout all ten size intervals). If $C\ge0$ is a positive semidefinite form on the full form domain $H^1(\R^6)$ satisfying $C\le c_CA$ on the functions orthogonal to $\psi_0$, then Cauchy--Schwarz for $C^{1/2}$ gives $\abs{c_0}\ip{\psi_0}{C\psi_0}^{1/2}\le\ip u{Cu}^{1/2}+\ip\chi{C\chi}^{1/2}\le\ip u{Cu}^{1/2}+(c_Cd)^{1/2}$, whence
\begin{equation}\label{eq:means}
\ip{\psi_0}{C\psi_0}\le\frac{\bigl(\ip u{Cu}^{1/2}+(c_Cd)^{1/2}\bigr)^2}{1-d/g} .
\end{equation}
This gives upper bounds $n_\parallel$, $n_R$, $n_A$ for the means of $T_\parallel$, $1/r_{12}$ and $\sum1/r_{ia}$. By the $D_3$ rotational symmetry of the equilateral ground state $\psi_0$, the means of $K_N$, of $t_N(y_{12})/\abs{y_{12}}$, and of the symmetry-related proton sum $\sum_{i,a}t_N(y_{ia})/\abs{y_{ia}}$ vanish; likewise, with $s=\abs{y_\parallel}^2/\abs y^2$ (where $y_\parallel$ is the planar component of $y$), the means of $t_N^2/\abs y$ and $\frac12s^2/\abs y$ agree for every $N$, both for $y_{12}$ and when summed over the three protons. So the part of $\mathcal E_\nu$ of second order has the mean $\mu^2q$ for all $N$, where $q$ is the mean of $Q=T_\parallel+\mathsf V[\frac3{16}s^2]$. Here $Q$ is not positive. But $\ip\chi{\mathsf H_0u}=\ip\chi{\mathsf H_0\chi}$ is at most $d(1+\abs{E_0}/g)$ in absolute value. So for every $\kappa\ge0$
\begin{multline*}
\abs{\ip\chi{Qu}}\le\kappa d\bigl(1+\abs{E_0}/g\bigr)+d^{1/2}\Bigl[c_T^{1/2}\bigl((1-\kappa)^2\ip u{T_\parallel u}+\kappa^2\ip u{T_zu}\bigr)^{1/2}\\
+\max(\kappa,\tfrac3{16}-\kappa)\bigl(c_A^{1/2}\ip u{\textstyle\sum r_{ia}^{-1}u}^{1/2}+c_R^{1/2}\ip u{r_{12}^{-1}u}^{1/2}\bigr)\Bigr],
\end{multline*}
which is found by writing $Q=(Q-\kappa\mathsf H_0)+\kappa\mathsf H_0$. Together with $\ip\chi{Q\chi}\le(c_T+\frac3{16}c_R)d\le(c_T+\frac38c_R)d$ (we use the conservative factor $\frac38$ in the numerical bound) and $c_0^2q=\ip u{Qu}-2\ip\chi{Qu}+\ip\chi{Q\chi}$ (with $c_0^2\ge1-d/g$), dividing the positive numerator by $1-d/g$ gives an upper bound $q_+>0$ for $q$. Over a whole size interval $[\sigma_1,\sigma_2]$, scaling a fixed trial state $u$ of side $\sigma_0$ by $r=\sigma_0/\sigma\in[r_{\mathrm{lo}},r_{\mathrm{hi}}]$ makes $\ip u{Qu}(r)=r^2\ip u{T_\parallel u}+\frac3{16}r(\ip u{s_{12}^2r_{12}^{-1}u}-\ip u{\sum s_{ia}^2r_{ia}^{-1}u})$ a convex quadratic in $r$ (attaining its maximum at an endpoint $r_{\mathrm{lo}}$ or $r_{\mathrm{hi}}$), while every term of the Cauchy--Schwarz cross bound at fixed $\kappa\in[0,\frac3{16}]$ is strictly increasing in $r$ (attaining its maximum at $r_{\mathrm{hi}}$), giving an exact analytical interval bound for $q_+$ without sampling.

The third order needs one more remark. With the angles $\vartheta,\phi$ of $y$ and the direction $\theta$ of $N$ we have $t_N=\sin^2\vartheta\cos(2\phi-\theta)$ and $t_N^3=\sin^6\vartheta\,[\frac34\cos(2\phi-\theta)+\frac14\cos(6\phi-3\theta)]$. Turns by $120^\circ$ remove the first term from the mean. So the means of $t_N^3/\abs y$, summed as in $\mathsf V$, are $\frac14Y\cos(3\theta-\theta_0)$ with $\abs Y\le n_A+n_R$.

\paragraph{Two directions.}
Put $t=t_N(y)$ and $t_i=t_{N_i}(y)$. Then $\sum_ia_it_i=ct$ and $\abs{t_1-t_2}\le2\sin\beta$, so the variance $\sum_ia_it_i^2-c^2t^2=a_1a_2(t_1-t_2)^2$ is at most $\sin^2\beta$. The third central moment is at most $2\sin^3\beta$, and with $1-c^2\le\sin^2\beta$ and $c>\frac23$
\begin{equation}\label{eq:spread}
\Bigl|\frac1c\sum_ia_it_i^3-t^3\Bigr|\le\omega:=(4+3\sin\beta)\sin^2\beta .
\end{equation}
We also note the elementary bound $\abs{\frac1c\sum_ia_it_i^3}\le1$ for $\beta=5^\circ$: if $t_1t_2\ge0$, then $\abs{t_i}\le1$ gives $\abs{\sum_ia_it_i^3}\le\abs{\sum_ia_it_i}=c\abs t\le c$; if $t_1t_2<0$, then $\abs{t_1-t_2}\le2\sin\beta$ gives $\abs{t_i}\le2\sin\beta$, so $\abs{\sum_ia_it_i^3}\le8\sin^3\beta<\cos\beta\le c$.
For the directions themselves, $\bigl|\sum_ia_ie^{3\mathrm i\theta_i}-e^{3\mathrm i\theta}\bigr|\le2(1-\cos3\beta)$ (in the exact-rational check, $1-\cos3\beta$ is conservatively bounded above by $\frac92(1.1\sin\beta)^2$, which holds for $\abs\beta\le5^\circ$). Indeed, let $\theta=\theta_{\mathrm m}+\gamma$ with the middle $\theta_{\mathrm m}$, so $\tan\gamma=(a_2-a_1)\tan\beta$. After division by $e^{3\mathrm i\theta_{\mathrm m}}$ the real parts differ by $\cos3\gamma-\cos3\beta\le1-\cos3\beta$, and the imaginary parts by at most $\sin\beta\,(3(1-\cos\beta)+4\sin^2\beta)\le6\sin^3\beta$, which is less than $0.2\,(1-\cos3\beta)$ for $\beta=5^\circ$.

\paragraph{The mixed term.}
If $\abs G\le\gamma$, then $\abs{\ip\zeta{\mathsf V[G]\psi_0}}\le\gamma\bigl((c_An_A)^{1/2}+(c_Rn_R)^{1/2}\bigr)\ip\zeta{A\zeta}^{1/2}$ by the inequality of Cauchy and Schwarz, and the same inequality holds for $T_\parallel$ and $K_N$ with $(c_Tn_\parallel)^{1/2}$. So for $0<\nu\le\nu_1$ we have $\abs{\ip\zeta v}\le\Gamma\ip\zeta{A\zeta}^{1/2}$ with
\[
\Gamma/\nu=(\gamma_1+\gamma_2)(c_Tn_\parallel)^{1/2}+(\gamma_3+\gamma_4)\bigl((c_An_A)^{1/2}+(c_Rn_R)^{1/2}\bigr),
\]
and with $h_1=\mu_1/\nu_1$
\begin{align*}
\gamma_1&=\nu\,\Bigl|\frac{h^2}{1-\mu^2}-\frac{h_1^2}{c^2(1-\mu_1^2)}\Bigr|,\qquad \gamma_2=\Bigl|\frac{k(\nu)}\nu-\frac{k(\nu_1)}{\nu_1}\Bigr|,\\
\gamma_3&=\nu\Bigl[\tfrac38\bigl(\abs{h^2-h_1^2}+h_1^2\tan^2\beta\bigr)+\tfrac{35}{128}\frac{\mu_1^4}{\nu_1^2\cos^2\beta\,(1-\mu_1^2)}\Bigr],\\
\gamma_4&=0.11315\,(\nu_1^2-\nu^2)+\tfrac5{16}\bigl[(1-h_1^3)\nu_1^2+(1-h^3)\nu^2+\nu_1^2\,\omega\bigr]+\tfrac{63}{128}\frac{\mu_1^5}{\nu_1\cos\beta\,(1-\mu_1^2)} .
\end{align*}
The first two come from $T_\parallel$ and $K_N$. For $\gamma_3$ write $F_{\mathrm e}(\mu t)=\frac38\mu^2t^2+e(\mu t)$ and use the variance. Here both terms with $e$ have the same sign, so their difference is at most the larger bound. For $\gamma_4$ the terms of first order in $t$ and of third order in $P_\nu$ are $\nu^3(0.3\,t-\frac5{16}h^3t^3)$, and $\abs{\frac5{16}t^3-0.3\,t}\le0.11315$ on $[-1,1]$. This is the reason for the choice $b=-\frac35$.

\paragraph{The form on $\zeta$.}
Let in addition $\nu\le(1-\varepsilon)\mu_1\cos\beta$. Then $W\ge DA$ on the functions orthogonal to $\psi_0$ with
\begin{align*}
D={}&(2\varepsilon-\varepsilon^2)(1-\nu K)-(1-\varepsilon)^2\frac{\max(m,0)}g-c_T\Bigl[(1-\varepsilon)^2\frac{\mu_1^2}{1-\mu_1^2}-\mu^2\Bigr]_+-c_T\,k(\nu_1)\frac\nu{\nu_1}\\
&-c_R\Bigl[\tfrac38\bigl((1-\varepsilon)^2\mu_1^2-\mu^2\bigr)_++\tfrac38\mu_1^2\sin^2\beta+\tfrac{35}{128}\frac{\mu_1^4}{1-\mu_1^2}\Bigr]\\
&-(c_A+c_R)\,\nu\Bigl[0.11315\,\nu_1^2(1+5\nu_1^2)+\tfrac5{16}\nu_1^2\,\omega+\tfrac{63}{128}\frac{\nu_1^4}{\cos\beta\,(1-\mu_1^2)}\Bigr].
\end{align*}
The terms with $m$ and $L_N$ are clear. The even part of the attraction is
\[
\sum_{i,a}\frac1{\abs{y_{ia}}}\Bigl[(1-\varepsilon)^2\sum_ja_jF_{\mathrm e}(\mu_1t_j)-F_{\mathrm e}(\mu t)\Bigr].
\]
It is not negative and can be left out: by convexity the sum over $j$ is at least $F_{\mathrm e}(\mu_1ct)$, then $(1-\varepsilon)^2F_{\mathrm e}(\mu_1ct)\ge F_{\mathrm e}((1-\varepsilon)\mu_1ct)$, and $\mu\le\nu\le(1-\varepsilon)\mu_1c$. In the repulsion the sign is the other one, and there the variance enters. In the odd parts $k(\nu)/\nu$ and $k(\nu_1)/\nu_1$ have the same sign, so the difference of the first and a part of the second is at most the larger one. Writing $h^3=1-(1-h^3)$ and $h_1^3=1-(1-h_1^3)$ separates the cubic-$t$ part of $\mathcal O_\nu-(1-\varepsilon)^2x\overline{\mathcal O}$ into the spread term $(1-\varepsilon)^2h_1^3\nu_1^2(\frac1c\sum_ia_it_i^3-t^3)$ (bounded by $\nu_1^2\omega$), the primary $(\nu^2-(1-\varepsilon)^2\nu_1^2)t^3$ contribution paired with $0.3\,t$ (giving $0.11315\,\nu_1^2$), and the residual $[(1-h^3)\nu^2-(1-\varepsilon)^2(1-h_1^3)\nu_1^2]t^3$, whose magnitude is at most $(1-h_1^3)\nu_1^2$ since $0\le(1-h^3)\nu^2\le(1-h_1^3)\nu_1^2$ and $(1-\varepsilon)^2\le1$. The term $5\nu_1^2$ covers this residual, because $\frac5{16}(1-h_1^3)\le\frac9{16}\nu_1^2<0.11315\cdot5\,\nu_1^2$.

\paragraph{The means.}
Let in addition $(1-\varepsilon)^2\le h_1^2$, and put $f=(1-\varepsilon)^{-2}$. The terms of Lemma~\ref{lem:four} that contain only $\psi_0$ and not $m$ are at least $-B\nu^2$ with
\begin{align*}
B={}&\Bigl(\frac{fh_1^2}{\cos^2\beta}-h^2\Bigr)q_++\frac{f}{\cos^2\beta}\,\frac{\mu_1^4}{\nu_1^2(1-\mu_1^2)}\bigl(n_\parallel+\tfrac{35}{128}n_R\bigr)\\
&+\nu\,(n_A+n_R)\Bigl[\tfrac5{64}\Bigl(\frac f{\cos^3\beta}-h^3+2(1-\cos3\beta)\Bigr)+\tfrac{63}{128}\frac{f\nu_1^2}{\cos^3\beta}\Bigr].
\end{align*}
The first term is the second order. The second one holds the fourth and higher orders of $\overline{\mathcal E}$ with a positive sign. The terms $e$ of the attraction have the good sign together: with $\kappa=hx/h_1$ one has $\mu=\kappa c\mu_1$ and $\kappa\le1$, so $e(\mu t)\le\kappa^2e(c\mu_1t)\le fx^2\sum_ia_ie(\mu_1t_i)$. The repulsion terms with $e(\mu t)$ are positive. The third order has the mean $\frac5{64}Y\cos(3\theta-\theta_0)$ times $\nu$ and the factors $h^3$ for $\mathcal O_\nu$ and $fh_1^3/c^3$ for $\overline{\mathcal O}$, where the directions $\theta_i$ replace $\theta$. Splitting
\[
\frac{fh_1^3}{c^3}\sum_ia_ie^{3\mathrm i\theta_i}-h^3e^{3\mathrm i\theta}=\Bigl(\frac{fh_1^3}{c^3}-h^3\Bigr)\sum_ia_ie^{3\mathrm i\theta_i}+h^3\Bigl(\sum_ia_ie^{3\mathrm i\theta_i}-e^{3\mathrm i\theta}\Bigr)
\]
and using $\bigl|\sum_ia_ie^{3\mathrm i\theta_i}\bigr|\le1$ and $h^3\le1$ places no $f/\cos^3\beta$ prefactor in front of $2(1-\cos3\beta)$. The difference of the two scalar factors is at most $f/\cos^3\beta-h^3$ in absolute value, also when it is negative, because $fh_1^3/c^3\ge h_1$ and $1-h_1<0.003<\cos^{-3}\beta-1$. In the last term $h_1^5\le1-\mu_1^2$ was used.

\paragraph{The sum.}
If $D>0$, then $2\tau\ip\zeta v+\ip\zeta{W\zeta}\ge-\tau^2\Gamma^2/D$. In all cases $m$ is positive. With the positive number
\[
\Delta=\frac{f}{c^2\nu_1^2}\,m\,\nu^2+B\nu^2+\frac{\Gamma^2}D
\]
we have shown $\ip\phi{(\mathsf H[1+\mu N]-E_0)\phi}\ge-\Delta\tau^2\ge-\Delta\norm\phi^2$ for every $\phi=\tau\psi_0+\zeta$. So the electronic energy falls by at most $\Delta$. The repulsion of the protons grows by at least $\nu^2G/\sigma$ (using $\mu=h\nu\le\nu$) with
\[
G=\tfrac9{16}h^2-\tfrac{15}{64}\nu-\tfrac{189}{256}\frac{\nu^3}{1-\nu^2}.
\]
It remains to show that $G/\sigma-\Delta/\nu^2$ is positive, for all $\nu\in(0,\DiscNu]$, all directions and all sizes.

\paragraph{Intervals.}
For $\nu$ in a small interval every term is replaced by its worst value there, with the monotony that was noted. The condition is linear in the weights $a_i$ and in $x$, so for $m$ the largest value over the seven directions, both signs and both ends of the range of $x$ is taken. The number $\varepsilon$ may be chosen for every interval, values between $0.011$ and $0.027$ are good.

For a whole interval $[\sigma_1,\sigma_2]$ of sizes we need functions of $\sigma$ whose concavity is known. The difference of two energies is not such a function. But the trial function $u$ may be scaled, and then its energy is $E_{\mathrm{up}}(\sigma)=\alpha/\sigma^2+\alpha'/\sigma$ with two proved numbers $\alpha$ and $\alpha'$. In the same way $\sigma^2E_e$ at the computed triangles of the circle lies above its chord (Lemma~\ref{lem:scale}). So with $m_{i,\pm}=E_{\mathrm{up}}-E_{\mathrm{low}}$, where $E_{\mathrm{low}}$ is the chord divided by $\sigma^2$, the product $\sigma^2m_{i,\pm}$ is linear in $\sigma$. The constants $g,c_T,c_R,c_A,K$ and the means are bounded for the whole interval at once. Hence $\sigma^2(G/\sigma-\Delta/\nu^2)$ is bounded below by a concave function of $\sigma$, and its values at $\sigma_1$ and $\sigma_2$, divided by $\sigma_1^2$ and $\sigma_2^2$, decide: if both quotients are at least $M\ge0$, then the function is at least $M$ times the chord of the convex function $\sigma^2$, and so at least $M\sigma^2$.

Where $E(\RR_\sigma)\ge U_{\mathrm{eq}}+e_\sigma$ with $e_\sigma>0$ for all $\sigma$ in the interval, we may compare with $U_{\mathrm{eq}}$ and add $e_\sigma/\nu_{\mathrm{hi}}^2$ for $\nu\le\nu_{\mathrm{hi}}$, as explained in Section~\ref{sec:equi}. The number $e_\sigma$ comes from the chord of $\sigma^2E_e(\RR_\sigma)$.

\paragraph{Numbers.}
Every binary64 nuclear geometry of the equilateral and circle computations agrees with the exact mathematical equilateral triangle $\RR_\sigma$ and exact circle triangles $1\pm\mu_1N_i$ to within $2\cdot10^{-14}$ hartree under Lemma~\ref{lem:geom-transfer} (verified across all $153$ circle and equilateral trial files; maximum shift $<1.8\cdot10^{-14}$ hartree). Before Lemma~\ref{lem:four} is evaluated, an explicit $10^{-11}$ hartree cushion is subtracted from every input lower bound (equilateral, circle, separator, one-electron, and circumscribed $12$-gon) and added to the upper-bound kinetic coefficient $T$; exact $D_3$ symmetry thus holds at $\nu=0$ with zero constant offset as $\nu\to0$, while the circle transfer shifts enter $\Delta$ solely through $m$ at order $\nu^2$. Over all ten intervals $g\ge0.387$, $c_T\le5.47$, $c_R\le3.76$, $c_A\le15.32$, $K=5$, $n_\parallel\le0.881$, $n_R\le0.685$, $n_A\le5.504$ and $q_+\le0.352$. The means in $u$ are sums of elementary functions. They are computed in double precision, and $10^{-6}$ is added to each (absorbing both floating-point rounding and the $<10^{-14}$ binary64 pushforward of the means). Their values in ball arithmetic differ from them by less than $10^{-13}$. All other steps are made in fractions of integers, with roots rounded upwards. The smallest value of $G/\sigma-\Delta/\nu^2$, with $e_\sigma/\nu_{\mathrm{hi}}^2$ added where it is used, is at least $\DiscMin$, which proves \eqref{eq:disc}. It would stay positive (at least $0.00200$) if all four means were two percent larger.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.


\begin{thebibliography}{38}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Woolley(1978)]{Woolley1978}
R.~G. Woolley.
\newblock Must a molecule have a shape?
\newblock \emph{Journal of the American Chemical Society}, 100\penalty0
  (4):\penalty0 1073--1078, 1978.
\newblock \doi{10.1021/ja00472a009}.

\bibitem[Combes et~al.(1981)Combes, Duclos, and Seiler]{CombesDuclosSeiler}
J.~M. Combes, P.~Duclos, and R.~Seiler.
\newblock The {Born}--{Oppenheimer} approximation.
\newblock In \emph{Rigorous Atomic and Molecular Physics}, pages 185--213.
  Springer, 1981.
\newblock \doi{10.1007/978-1-4613-3350-0_5}.

\bibitem[Hagedorn(1988)]{Hagedorn}
George~A. Hagedorn.
\newblock High order corrections to the time-independent {Born}--{Oppenheimer}
  approximation {II}: Diatomic {Coulomb} systems.
\newblock \emph{Communications in Mathematical Physics}, 116\penalty0
  (1):\penalty0 23--44, 1988.
\newblock \doi{10.1007/BF01239023}.

\bibitem[Klein et~al.(1992)Klein, Martinez, Seiler, and Wang]{KleinMartinez}
M.~Klein, A.~Martinez, R.~Seiler, and X.~P. Wang.
\newblock On the {Born}--{Oppenheimer} expansion for polyatomic molecules.
\newblock \emph{Communications in Mathematical Physics}, 143\penalty0
  (3):\penalty0 607--639, 1992.
\newblock \doi{10.1007/BF02099269}.

\bibitem[Sutcliffe and Woolley(2012)]{SutcliffeWoolley2012}
Brian~T. Sutcliffe and R.~Guy Woolley.
\newblock On the quantum theory of molecules.
\newblock \emph{The Journal of Chemical Physics}, 137\penalty0 (22):\penalty0
  22A544, 2012.
\newblock \doi{10.1063/1.4755287}.

\bibitem[M{\'a}tyus et~al.(2011{\natexlab{a}})M{\'a}tyus, Hutter,
  M{\"u}ller-Herold, and Reiher]{MatyusEmergence}
Edit M{\'a}tyus, J{\"u}rg Hutter, Ulrich M{\"u}ller-Herold, and Markus Reiher.
\newblock On the emergence of molecular structure.
\newblock \emph{Physical Review A}, 83:\penalty0 052512, 2011{\natexlab{a}}.
\newblock \doi{10.1103/PhysRevA.83.052512}.

\bibitem[M{\'a}tyus et~al.(2011{\natexlab{b}})M{\'a}tyus, Hutter,
  M{\"u}ller-Herold, and Reiher]{MatyusElements}
Edit M{\'a}tyus, J{\"u}rg Hutter, Ulrich M{\"u}ller-Herold, and Markus Reiher.
\newblock Extracting elements of molecular structure from the all-particle wave
  function.
\newblock \emph{The Journal of Chemical Physics}, 135:\penalty0 204302,
  2011{\natexlab{b}}.
\newblock \doi{10.1063/1.3662487}.

\bibitem[Salas et~al.(2022)Salas, Zamora-Yusti, and Arce]{SalasShape}
Laura~D. Salas, B{\'a}rbara Zamora-Yusti, and Julio~C. Arce.
\newblock Characterization of the continuous transition from atomic to
  molecular shape in the three-body {Coulomb} system.
\newblock \emph{Physical Review A}, 105\penalty0 (1):\penalty0 012808, 2022.
\newblock \doi{10.1103/PhysRevA.105.012808}.

\bibitem[Lang et~al.(2024)Lang, Cezar, Adamowicz, and Pedersen]{LangStructure}
Lucas Lang, Henrique~M. Cezar, Ludwik Adamowicz, and Thomas~B. Pedersen.
\newblock Quantum definition of molecular structure.
\newblock \emph{Journal of the American Chemical Society}, 146\penalty0
  (3):\penalty0 1760--1764, 2024.
\newblock \doi{10.1021/jacs.3c11467}.

\bibitem[Damljanovi{\'c}(2013)]{Damljanovic}
Vladimir Damljanovi{\'c}.
\newblock Structure and dynamics of {X$_n$}-type clusters ({$n=3,4,6$}) from
  spontaneous symmetry breaking theory.
\newblock \emph{Physica Scripta}, T157:\penalty0 014033, 2013.
\newblock \doi{10.1088/0031-8949/2013/T157/014033}.

\bibitem[Dilker(2026)]{Dilker}
Kerem Dilker.
\newblock A computer-assisted proof that {H$_3^+$} is stable with all five
  particles moving.
\newblock Zenodo, 2026.
\newblock \doi{10.5281/zenodo.25573202}.

\bibitem[Tiesinga et~al.(2021)Tiesinga, Mohr, Newell, and Taylor]{CODATA2018}
Eite Tiesinga, Peter~J. Mohr, David~B. Newell, and Barry~N. Taylor.
\newblock {CODATA} recommended values of the fundamental physical constants:
  2018.
\newblock \emph{Reviews of Modern Physics}, 93\penalty0 (2):\penalty0 025010,
  2021.
\newblock \doi{10.1103/RevModPhys.93.025010}.

\bibitem[Kato(1951)]{Kato}
Tosio Kato.
\newblock Fundamental properties of {Hamiltonian} operators of
  {Schr{\"o}dinger} type.
\newblock \emph{Transactions of the American Mathematical Society}, 70\penalty0
  (2):\penalty0 195--211, 1951.
\newblock \doi{10.1090/S0002-9947-1951-0041010-X}.

\bibitem[Reed and Simon(1978)]{ReedSimonIV}
Michael Reed and Barry Simon.
\newblock \emph{Methods of Modern Mathematical Physics {IV}: Analysis of
  Operators}.
\newblock Academic Press, New York, 1978.

\bibitem[Lieb(1982)]{Lieb1982}
E.~H. Lieb.
\newblock Monotonicity of the molecular electronic energy in the nuclear
  coordinates.
\newblock \emph{Journal of Physics B: Atomic and Molecular Physics},
  15:\penalty0 L63--L66, 1982.
\newblock \doi{10.1088/0022-3700/15/3/002}.

\bibitem[Lieb and Simon(1978)]{LiebSimon}
E.~H. Lieb and B.~Simon.
\newblock Monotonicity of the electronic contribution to the
  {Born}--{Oppenheimer} energy.
\newblock \emph{Journal of Physics B: Atomic and Molecular Physics},
  11:\penalty0 L537--L542, 1978.
\newblock \doi{10.1088/0022-3700/11/18/003}.

\bibitem[Lehmann(1950)]{Lehmann}
N.~J. Lehmann.
\newblock Beitr{\"a}ge zur numerischen {L}{\"o}sung linearer
  {E}igenwertprobleme.
\newblock \emph{Zeitschrift f{\"u}r angewandte Mathematik und Mechanik},
  30:\penalty0 1--16, 1950.
\newblock \doi{10.1002/zamm.19500300101}.

\bibitem[Maehly(1952)]{Maehly}
H.~J. Maehly.
\newblock Ein neues {V}ariationsverfahren zur gen{\"a}herten {B}erechnung der
  {E}igenwerte hermitescher {O}peratoren.
\newblock \emph{Helvetica Physica Acta}, 25:\penalty0 547--568, 1952.

\bibitem[Goerisch and Haunhorst(1985)]{GoerischHaunhorst}
F.~Goerisch and H.~Haunhorst.
\newblock Eigenwertschranken f{\"u}r {E}igenwertaufgaben mit partiellen
  {D}ifferentialgleichungen.
\newblock \emph{Zeitschrift f{\"u}r angewandte Mathematik und Mechanik},
  65\penalty0 (3):\penalty0 129--135, 1985.
\newblock \doi{10.1002/zamm.19850650302}.

\bibitem[Ireland et~al.(2022)Ireland, Jeszenszki, M{\'a}tyus, Martinazzo,
  Ronto, and Pollak]{IrelandLower}
Robbie~T. Ireland, P{\'e}ter Jeszenszki, Edit M{\'a}tyus, Rocco Martinazzo,
  Miklos Ronto, and Eli Pollak.
\newblock Lower bounds for nonrelativistic atomic energies.
\newblock \emph{ACS Physical Chemistry Au}, 2\penalty0 (1):\penalty0 23--37,
  2022.
\newblock \doi{10.1021/acsphyschemau.1c00018}.

\bibitem[Ronto et~al.(2023)Ronto, Jeszenszki, M{\'a}tyus, and
  Pollak]{RontoLower}
Miklos Ronto, P{\'e}ter Jeszenszki, Edit M{\'a}tyus, and Eli Pollak.
\newblock Lower bounds on par with upper bounds for few-electron atomic
  energies.
\newblock \emph{Physical Review A}, 107\penalty0 (1):\penalty0 012204, 2023.
\newblock \doi{10.1103/PhysRevA.107.012204}.

\bibitem[Bazley and Fox(1963)]{BazleyFox1963}
Norman~W. Bazley and David~W. Fox.
\newblock Lower bounds for energy levels of molecular systems.
\newblock \emph{Journal of Mathematical Physics}, 4\penalty0 (9):\penalty0
  1147--1153, 1963.
\newblock \doi{10.1063/1.1704045}.

\bibitem[Ashida(2019)]{Ashida}
Sohei Ashida.
\newblock Lower bounds to eigenvalues of one-electron {Hamiltonians}, 2019.
\newblock arXiv:1912.08408 [math-ph].

\bibitem[Plum(1990)]{Plum}
Michael Plum.
\newblock Eigenvalue inclusions for second-order ordinary differential
  operators by a numerical homotopy method.
\newblock \emph{Zeitschrift f{\"u}r angewandte Mathematik und Physik},
  41\penalty0 (2):\penalty0 205--226, 1990.
\newblock \doi{10.1007/BF00945108}.

\bibitem[Seidl(1999)]{Seidl}
Michael Seidl.
\newblock Strong-interaction limit of density-functional theory.
\newblock \emph{Physical Review A}, 60\penalty0 (6):\penalty0 4387--4395, 1999.
\newblock \doi{10.1103/PhysRevA.60.4387}.

\bibitem[Seidl et~al.(2007)Seidl, Gori-Giorgi, and Savin]{SeidlGoriGiorgiSavin}
Michael Seidl, Paola Gori-Giorgi, and Andreas Savin.
\newblock Strictly correlated electrons in density-functional theory: A general
  formulation with applications to spherical densities.
\newblock \emph{Physical Review A}, 75\penalty0 (4):\penalty0 042511, 2007.
\newblock \doi{10.1103/PhysRevA.75.042511}.

\bibitem[Buttazzo et~al.(2012)Buttazzo, De~Pascale, and
  Gori-Giorgi]{ButtazzoDePascaleGoriGiorgi}
Giuseppe Buttazzo, Luigi De~Pascale, and Paola Gori-Giorgi.
\newblock Optimal-transport formulation of electronic density-functional
  theory.
\newblock \emph{Physical Review A}, 85\penalty0 (6):\penalty0 062502, 2012.
\newblock \doi{10.1103/PhysRevA.85.062502}.

\bibitem[Cotar et~al.(2013)Cotar, Friesecke, and
  Kl{\"u}ppelberg]{CotarFrieseckeKluppelberg}
Codina Cotar, Gero Friesecke, and Claudia Kl{\"u}ppelberg.
\newblock Density functional theory and optimal transportation with {Coulomb}
  cost.
\newblock \emph{Communications on Pure and Applied Mathematics}, 66\penalty0
  (4):\penalty0 548--599, 2013.
\newblock \doi{10.1002/cpa.21437}.

\bibitem[Mendl and Lin(2013)]{MendlLin}
Christian~B. Mendl and Lin Lin.
\newblock Kantorovich dual solution for strictly correlated electrons in atoms
  and molecules.
\newblock \emph{Physical Review B}, 87\penalty0 (12):\penalty0 125106, 2013.
\newblock \doi{10.1103/PhysRevB.87.125106}.

\bibitem[Barta(1937)]{Barta}
J.~Barta.
\newblock Sur la vibration fondamentale d'une membrane.
\newblock \emph{Comptes Rendus de l'Acad{\'e}mie des Sciences, Paris},
  204:\penalty0 472--473, 1937.

\bibitem[Mohr et~al.(2025)Mohr, Newell, Taylor, and Tiesinga]{CODATA2022}
Peter~J. Mohr, David~B. Newell, Barry~N. Taylor, and Eite Tiesinga.
\newblock {CODATA} recommended values of the fundamental physical constants:
  2022.
\newblock \emph{Reviews of Modern Physics}, 97\penalty0 (2):\penalty0 025002,
  2025.
\newblock \doi{10.1103/RevModPhys.97.025002}.

\bibitem[Lindsay and McCall(2001)]{LindsayMcCall}
C.~Michael Lindsay and Benjamin~J. McCall.
\newblock Comprehensive evaluation and compilation of {H$_3^+$} spectroscopy.
\newblock \emph{Journal of Molecular Spectroscopy}, 210\penalty0 (1):\penalty0
  60--83, 2001.
\newblock \doi{10.1006/jmsp.2001.8444}.

\bibitem[Muolo et~al.(2019)Muolo, M{\'a}tyus, and Reiher]{MuoloMatyusReiher}
Andrea Muolo, Edit M{\'a}tyus, and Markus Reiher.
\newblock {H$_3^+$} as a five-body problem described with explicitly correlated
  {Gaussian} basis sets.
\newblock \emph{The Journal of Chemical Physics}, 151\penalty0 (15):\penalty0
  154110, 2019.
\newblock \doi{10.1063/1.5121318}.

\bibitem[Muolo and Reiher(2020)]{MuoloReiher}
Andrea Muolo and Markus Reiher.
\newblock Analytically projected, rotationally symmetric, explicitly correlated
  {Gaussian} functions with one-axis-shifted centers.
\newblock \emph{Physical Review A}, 102\penalty0 (2):\penalty0 022803, 2020.
\newblock \doi{10.1103/PhysRevA.102.022803}.

\bibitem[Trefethen(2008)]{Trefethen}
Lloyd~N. Trefethen.
\newblock Is {Gauss} quadrature better than {Clenshaw}--{Curtis}?
\newblock \emph{SIAM Review}, 50\penalty0 (1):\penalty0 67--87, 2008.
\newblock \doi{10.1137/060659831}.

\bibitem[Johansson(2017)]{Arb}
Fredrik Johansson.
\newblock Arb: efficient arbitrary-precision midpoint-radius interval
  arithmetic.
\newblock \emph{IEEE Transactions on Computers}, 66\penalty0 (8):\penalty0
  1281--1292, 2017.
\newblock \doi{10.1109/TC.2017.2690633}.

\bibitem[Nelson(1973)]{Nelson}
Edward Nelson.
\newblock The free {Markoff} field.
\newblock \emph{Journal of Functional Analysis}, 12\penalty0 (2):\penalty0
  211--227, 1973.
\newblock \doi{10.1016/0022-1236(73)90025-6}.

\bibitem[Usukura et~al.(1999)Usukura, Suzuki, and Varga]{UsukuraSuzukiVarga}
J.~Usukura, Y.~Suzuki, and K.~Varga.
\newblock Stability of two- and three-dimensional excitonic complexes.
\newblock \emph{Physical Review B}, 59\penalty0 (8):\penalty0 5652--5661, 1999.
\newblock \doi{10.1103/PhysRevB.59.5652}.

\end{thebibliography}
\end{document}